\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=24.8mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace,etoolbox}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Cubic scaling of near-optimal tours and regular factors in mean field and high dimensions},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{6\baselineskip}}{}{}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\T}{\mathcal T}

\newcommand{\F}{\mathcal F}

\newcommand{\Zc}{\mathcal Z}

\newcommand{\law}{\mathcal L}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\ord}{\operatorname{ord}}
\let\hex\relax
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\excess}{\mathcal E}
\newcommand{\gain}{\mathcal G}

\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries
Cubic scaling of near-optimal tours and regular factors\\
in mean field and high dimensions\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 29 December 2026
\end{center}

\noindent\textbf{Abstract.}
We prove the Aldous--Percus cubic law for symmetric random-link
tours and perfect matchings in every positive pseudo-dimension.
More generally, for each fixed degree, the minimum excess cost per
vertex of replacing at least \(\delta\) edges per vertex converges
almost surely and uniformly to a strictly convex curve. Complete
and balanced complete bipartite graphs give the same curve, with
or without a connectivity requirement in degrees at least two.
We determine its cubic coefficient from the crossing rates on
both sides of an order statistic, obtaining \(1.77724281180331\)
for tours in pseudo-dimension one. For any finite list of distinct quotas, every nonempty
pattern of edge choices occurs with positive limiting frequency,
subject only to disjointness at the two endpoints of the full curve.
We determine the inverse price response, sharp asymptotics for
the surviving overlap at high price and the expansion of the cubic coefficient
at large pseudo-dimension or large degree. For a uniform Euclidean sample in a cube or flat
torus we prove convergence of the whole curve in a joint limit of
sample size and dimension, allowing every finite limiting ratio of
the distance power to the dimension. For exact degrees and tours this extends
the one-sample comparison to ratios at least one. Short augmentations at several scales and
the transport of free ends along a grid complete a connected
factor even when all edges of the reference solution are forbidden.
In the independent model, belief propagation from zero recovers
the reference neighbors with vanishing mean weighted error.

\section{The excess cost at a prescribed distance}

Aldous and Percus \cite[pp.~11211--11213]{AP} proposed measuring the geometry of
near-optimal solutions by the price of replacing a prescribed number of edges.
They predicted a cubic law for mean-field tours and matchings, independent of
the pseudo-dimension. Aldous and Bandyopadhyay \cite[\S\S7.6--7.6.1]{AB} formulated
the matching question with a quota in expectation. They emphasized
the need to show that the recursive laws are unique and that the
tree determines their messages.
Aldous, Bordenave and Lelarge \cite[p.~2383, item~(i)]{ABL} listed
the nonrigorous mean-field prediction for these two problems among
the examples motivating their study of scaling exponents.

Recent proofs of the cubic law treat matching in pseudo-dimension
one \cite{DA,KenA,KenE} and tours with independent directed costs
\cite{Ken}. For undirected tours the cost limit and stability
without a replacement constraint are known in all positive
pseudo-dimensions \cite{Vine,Light}. Here we determine the limiting cost at
every prescribed distance, including the cost of replacing all
edges. The proof works at every fixed regular degree on complete
graphs and on balanced complete bipartite graphs.

In the symmetric traveling salesman problem a tour uses two edges at
every city. The local calculation therefore tracks a second order
statistic. Suppose the first three scores are \(0.99,1,1.5\).
If the first rises to \(1.08\) and all others stay fixed, the new
second score is \(1.08\) even though the point originally at
rank two has not moved. Crossings by a lower score and by an upper
score both enter the leading coefficient.

Fix an integer \(b\ge1\). Let the graph be \(K_n\) or \(K_{n,n}\),
and put \(N=n\) or \(2n\) respectively. Assume \(bN\) is even.
A solution is a spanning simple graph of constant degree \(b\),
with \(m=bN/2\) edges. When \(b\ge2\) one may require all solutions
to be connected. Thus \(b=1\) gives perfect matching, \(b=2\)
gives cycle covers, and connectivity at \(b=2\) gives a single
Hamilton cycle. The two orientations of an edge share one length.
Each undirected edge has an independent copy of a nonnegative length \(L\), with
\begin{equation}\label{eq:law}
 F(t)=\Prob(L\le t)\sim a_0 t^d\quad(t\downarrow0),\qquad a_0,d>0 .
\end{equation}
Use scaled lengths \(w_e=(a_0n)^{1/d}L_e\), and write \(w(P)=\sum_{e\in P}w_e\).
The normalization gives limiting mean \(t^d\) for the number of incident
edges of length at most \(t\), as in the Poisson tree of
\cite[p.~11212]{AP}. With lengths \(n^{1/d}L\), multiply all
costs and the cubic coefficient below by \(a_0^{-1/d}\).
For instance, the density convention \(p(l)\sim l^{d-1}\) on
p.~11211 of \cite{AP}, read as asymptotic equivalence, gives
\(a_0=1/d\).

Let \(O\) be any minimizing solution. Put
\begin{equation}\label{eq:quota}
 \excess_n(\delta)=\min_{P:\,|P\setminus O|\ge\delta N}
          \frac{w(P)-w(O)}{N},\qquad 0\le\delta\le b/2 .
\end{equation}
Here and below the minimum runs over solutions of the stated problem.
We take \(n\) large enough that a disjoint solution exists.
On a tour \(\delta\) is the fraction of edges to be replaced. On a matching
that fraction is \(2\delta\). In general the fraction is \(2\delta/b\).

\begin{theorem}\label{thm:main}
For each fixed \(b\ge1\) and \(d>0\) there is a finite, continuous,
convex, nondecreasing function
\(\excess_{b,d}\) on \([0,b/2]\) such that, under any coupling across sizes,
\[
 \sup_{0\le\delta\le b/2}|\excess_n(\delta)-\excess_{b,d}(\delta)|
                   \longrightarrow 0 \quad\text{almost surely}.
\]
This holds simultaneously for all choices of the optimum.
The infimum of expected excess under an expected distance constraint
has the same limit locally uniformly on \([0,b/2)\), without a
moment assumption. If \(\E L^\eta<\infty\) for some \(\eta>0\),
the expected-constraint limit is uniform on the closed interval
and the displayed convergence holds in every finite \(L^p\),
\(p\ge1\). If no such moment exists, the expected excess at
complete disagreement is infinite at every sufficiently large
finite size.
The limit is the same on both graph sequences, with or without
the connectivity requirement when \(b\ge2\). The optimal cost
\(w(O)/N\) itself converges to the tree cost \(C(a)\) of
\eqref{eq:optconstant} almost surely, and also in every finite
\(L^p\) under the stated moment condition. At the origin,
\[
 \excess_{b,d}(\delta)\sim\kappa_{b,d}\delta^3\qquad(\delta\downarrow0),
 \qquad 0<\kappa_{b,d}<\infty .
\]
The constants are given in \eqref{eq:constant}. In particular
\[
  \begin{aligned}
   1.77724281180331264288 &<\kappa_{2,1}<1.77724281180331264289,\\
   2.13132494161927686053 &<\kappa_{1,1}<2.13132494161927686054.
  \end{aligned}
\]
\end{theorem}

There is a different law at the other endpoint. Write \(D=b/2\).

\begin{theorem}\label{thm:shape}
The function \(\excess_{b,d}\) is strictly convex on \([0,D]\)
and continuously differentiable on \((0,D)\). As \(u\downarrow0\),
\begin{equation}\label{eq:far}
 \excess_{b,d}(D)-\excess_{b,d}(D-u)
   \sim 2^{(1-1/d)_+}\,u\big(\log(1/u)\big)^{1/d}.
\end{equation}
For each quota there is a unique invariant optimizer on the limiting
tree, determined by the edge lengths. In the finite models, almost
surely, for any choice of the reference optimum and any quotas \(\delta_n\)
in \([0,D]\), two solutions meeting the same quota \(\delta_n\)
whose costs are within \(o(N)\) of its constrained minimum
differ on \(o(N)\) edges.
\end{theorem}

In \eqref{eq:far} a small allowance of shared edges saves much more
per edge than a small replacement quota costs. Keeping a reference
edge despite a large surcharge requires unusually high values of the
two messages on its sides. For \(d>1\) the cheapest way to produce a
large sum splits it equally between the two sides. For \(0<d<1\)
one large summand suffices. Theorem~\ref{thm:retention} gives
the next terms. At \(d=1\) the gain in \eqref{eq:far}
per allowed shared edge has a second term
\((4b-3)\log\log(1/u)\). In particular the multiplier is five
for tours and one for matching.

For a finite solution define
\(d_n(P)=|P\setminus O|/N\) and \(e_n(P)=(w(P)-w(O))/N\).
At price \(\lambda\ge0\) maximize \(\lambda d_n(P)-e_n(P)\).
Let \(\mathcal D_n(\lambda)\) be the set of distances of all
maximizers. For \(0<\delta<D\) define the price interval
\[
 \Lambda_n(\delta)=\{\lambda\ge0:
       \min\mathcal D_n(\lambda)\le\delta\le
       \max\mathcal D_n(\lambda)\}.
\]
A finite penalty can skip a quota by a jump. The interval definition
uses both extremal maximizers at the jump.

\begin{theorem}\label{thm:inverse}
The inverse \(d_*(\lambda)\) of \(\excess_{b,d}'\) is a continuous
strictly increasing map from \((0,\infty)\) onto \((0,D)\), extended
by \(d_*(0)=0,\ d_*(\infty)=D\). Almost surely,
\[
 \sup_{\lambda\ge0}\ \max_{u\in\mathcal D_n(\lambda)}
       |u-d_*(\lambda)|\longrightarrow0 .
\]
Every \(\Lambda_n(\delta)\) is nonempty, and all its elements
converge to \(\excess_{b,d}'(\delta)\), uniformly on compact
subintervals of \((0,D)\). These statements are simultaneous in
the choice of \(O\). Moreover,
\[
 \excess_{b,d}'(\delta)\sim3\kappa_{b,d}\delta^2
      \quad(\delta\downarrow0).
\]
Along any sequence \(\delta_n\downarrow0\) for which
\(\|\excess_n-\excess_{b,d}\|_\infty=o(\delta_n^3)\),
all \(\lambda_n\in\Lambda_n(\delta_n)\) satisfy
\(\lambda_n\sim3\kappa_{b,d}\delta_n^2\).
\end{theorem}

The last statement is a deterministic error criterion. The almost
sure convergence in Theorem~\ref{thm:main} supplies no rate for it.

For the expected constraint we take a measurable choice of \(O\)
and minimize the expectation of \((w(P)-w(O))/N\) over measurable
competitors with \(\E |P\setminus O|\ge\delta N\). The conclusion
holds with or without auxiliary randomization.
Excess here is the expectation of the samplewise difference, so
it is defined even if both total costs have infinite expectation.
Kenter \cite[Theorem~19.1]{KenE} also obtains moment-free
mean-quota asymptotics in shrinking matching windows under
additional regularity at zero.

The order of limits matters. For continuous edge laws and fixed \(n\), the
first positive quota already costs a strictly positive amount almost surely.
Theorem~\ref{thm:main} takes the large-graph limit first. For
Euclidean samples, Theorem~\ref{thm:geo} in Section~\ref{sec:geo}
treats a joint limit of sample size and dimension. At ordinary
Euclidean distance, with \(v_h\) the unit ball volume, the excess
per vertex is multiplied by \(h(Nv_h)^{1/h}\). The resulting limiting
curve has cubic coefficient \(2/(3bJ^2)\). Our geometric theorem also covers powered distances, including
ratios of power to dimension at or above one for which the
completion estimate discussed in \cite[\S11]{High} no longer
vanishes.
The conjecture for each fixed Euclidean dimension \(h\ge2\)
remains open here.

\subsection{Previous results and method}

Aldous \cite{Aldous} proved the assignment limit and a positive cost gap at
fixed positive distance. Wästlund \cite{W10,W12}, Parisi and Wästlund
\cite{PW} and Larsson \cite{Lar} developed the first-order theory of tours
and matchings. The penalty recursions originate in \cite{AP,PPR}.
D'Ambrosio \cite[Theorems A and B]{DA} proved the cubic law and computed its
coefficient for exponential matching and assignment in pseudo-dimension one.
Kenter \cite[Theorem~1.1]{KenA} obtained the equivalent in the
simultaneous regime \(\sqrt n\ll k\ll n\) for \(k\) changed matches
in the exponential assignment problem. His extended edition
\cite[Theorems~17.1 and~19.1]{KenE} treats continuous input laws
with \(F(t)\sim at\) for both types of matching. For
\(F(t)=at+O(t^{1+\eta})\), \(\eta>0\), it also gives a simultaneous
window for both models, down to changed fractions
\((\log m)^{-\alpha}\) with \(0<\alpha<1/3\) and \(m\) pairs.
For square assignment under the same hypothesis,
\cite[Corollary~19.2]{KenE} gives the relative equivalent uniformly
in probability on \([x_n,c_n]\) for
\(0<x_n\le c_n\to0\) and
\(n^{-\theta}(\log n)^{2+2\theta}=o(x_n^2)\),
where \(\theta=\min(\eta,1)\). The corresponding statement for
the mean quota requires no moment condition.
Kenter \cite[Theorem~1.1]{Ken} obtained the cubic law above the
scale \(\sqrt{\log n/n}\) in changed fraction for the asymmetric
traveling salesman problem with independent directed exponential
costs. In that model the degree constraints
are those of an assignment. On a symmetric tour each vertex instead has two incident undirected edges. Light
\cite[Lemma 2.1, Proposition 3.1 and Lemma 4.1]{Light} gave a tour completion
estimate and identified the unperturbed local optimizers in all positive
pseudo-dimensions in work on Gaussian fluctuations. Vine \cite[Theorems~1--3 and Corollary~4]{Vine} proved
the unperturbed tour and cycle-cover cost limits in \(L^p\) under
a finite \(p\)-th moment, the uncharged recursive law and endogeny
for all degrees and positive pseudo-dimensions, and stability
of almost optimal partial factors on regular graphs of large degree.
Vine \cite[\S1.4]{Vine} also reports independent work by
A.~Vázquez Velasco on the uncharged recursion and unconstrained
tour and factor limits. These recent works are preprints.
Unconstrained stability controls solutions with vanishing excess.
At a fixed positive distance we need the minimum excess, its
variation with distance and the solutions at that new minimum.

Our main additions to the cubic law are symmetric Hamilton cycles
in every positive pseudo-dimension and matching beyond
pseudo-dimension one. A common degree-\(b\) argument also gives all
higher regular factors and their connected versions. We allow atoms
in the length law. Our limits in the independent model take graph
size first. The simultaneous windows above are finer in this
respect.
For strict convexity and rigidity we extend the branch insertion method
of \cite[Theorem~18.1 and Corollaries~18.2--18.3]{KenE} from the
pseudo-dimension-one matching problem. In addition to identifying
the solution at a single price, we obtain the joint support at
every finite collection of positive prices. This determines which
patterns of exit and return occur at positive density.
We retain the same order
condition as in \cite[Lemma~9.1]{KenE} at price zero. Without it
an additional family of fixed laws appears, classified in
Proposition~\ref{prop:field}. A further identification is needed
for the message on a retained edge at degree at least two. The large-price
calculation gives the first corrections at the opposite end of
the curve by preserving the reference test in a rare event.
Above pseudo-dimension one, even a vanishing error in the mean
message can change the leading probability by an unbounded factor.
We prove an exponential rate by inverting the equation for the
conditional tails, then compute the prefactor of the surviving
overlap.

D'Ambrosio \cite[\S\S12--13]{DA} uses a separate cubic lower bound
from finite exponential assignments to set the perturbation scale.
Kenter \cite[\S10]{KenA} obtains the scale directly from the matching
recursion, normalizing by the larger of the square root of the price
and a mean positive message change. We also work within the tree
problem. Write \(q\) for the expected number of new incident edges
in a penalized tree optimizer. Using the original slack as in
\cite[Lemma~18]{DA} and \cite[Lemma~10.1]{KenA}, we control message
changes on the scale \(s=q+\sqrt{\lambda}\). If \(q/\sqrt{\lambda}\)
were unbounded, the derivative term in the limiting equation would vanish.
The product of two reflected tail integrals would then be constant. A
weighted third-moment estimate forces this constant to be zero, which
contradicts the definition of \(q\).

For \(b\ge2\) there is a second source of change. Conditional on
the old \(b\)-th score, a lower point may cross a test level at the
same order of probability as a point above it moves below. We compute both
rates, including when the length intensity is singular at zero. The
resulting differential equation, after rescaling, is the one found for
matching in \cite[eq.~(40)]{DA} and \cite[eq.~(10.3)]{KenA}.
We integrate the conditional estimates in the type variable to handle
both nonconstant rates, even for a singular length intensity.

Two finite constructions are useful beyond the computation of the
coefficient. A nearly full regular subgraph of a locally acyclic
graph can be split into a partial matching and paths on copies of
the vertices, as appropriate to the parity of the degree. A single
tour on these copies enforces connectivity. For Euclidean samples
we control the cost of this last step by combining a Fourier estimate
with short exchanges and a grid construction. In the independent
model, Section~\ref{sec:bp} gives a direct local recovery of the
reference optimum. It extends the iteration argument for random
assignment \cite{SS} to all degrees and positive pseudo-dimensions.
The tree iteration converges up to alternating additive shifts,
which have no effect on the neighbor choices.

\subsection{The coefficient}

Write \(g(t)=dt^{d-1}\) for \(t>0\) and \(g(t)=0\) for \(t\le0\).
At points \(\xi_i\) of a Poisson process of intensity \(g(t)\dd t\),
attach independent copies \(X_i\) of a random variable \(X\), independently
of the process. Use the law \(\mu\) of the unperturbed message
\begin{equation}\label{eq:X}
 X\ \stackrel{\mathrm{law}}=\ \ord_b\{\xi_i-X_i\},
\end{equation}
where \(\ord_b\) denotes the \(b\)-th smallest entry.
Section~\ref{sec:tree} supplies this law. Define
\begin{align}
 G(x)&=\E\pos{x+X}^{d}, & r(x)&=\int g(x+y)\mu(\dd y), \notag\\
 \Zc&=\int r(x)\mu(\dd x), & \pi(\dd x)&=\Zc^{-1}r(x)\mu(\dd x),\label{eq:z}\\
 \beta&=\int r(x)\left(1+\frac{b-1}{G(x)}\right)\pi(\dd x). \notag
\end{align}
Consider the following system for \(v\ge0\).
\begin{align}
 P'&=-h,&Q'&=k,&h'&=P-(P+Q)h,& k'&=(P+Q)k-Q. \label{eq:ode}
\end{align}
All four start at the same positive value, with \(h\) nonincreasing,
\(k\) nondecreasing, \(P(\infty)=h(\infty)=0\) and \(k(\infty)=1\).
There is exactly one such positive solution. With
\(J=\int_0^\infty P(v)Q(v)\dd v\), our formula is
\begin{equation}\label{eq:constant}
 \boxed{\displaystyle \kappa_{b,d}=\frac{\beta}{3\Zc^2J^2}} .
\end{equation}
The numerator contains the combined rates from the two sides of the old
score. The factor \(\Zc\) converts the change of a message to the mean
number of edges entering the solution. The proof gives existence and
uniqueness for \eqref{eq:ode} as part of the limiting argument.

There is a simple high-dimensional limit of the coefficient.
Write \(\Psi=(\log\Gamma)'\), \(\Psi_1=\Psi'\), and set
\[
  L_b=2\Psi(b+1)-\log b,\qquad v_b=\Psi_1(b+1).
\]

\begin{theorem}\label{thm:high}
For each fixed \(b\ge1\), \(d\kappa_{b,d}\) admits an asymptotic expansion to
every fixed order in \(1/d\). Its first three terms are
\begin{equation}\label{eq:high}
 d\kappa_{b,d}
 =\frac{2}{3bJ^2}
 \left[
 1+\frac{L_b-1/b}{d}
 +\frac{L_b^2/2-L_b/b+v_b/b}{d^2}+O_b(d^{-3})
 \right].
\end{equation}
The coefficients at every order are computable from moments of
the logarithm of a gamma random variable and the same \(J\).
\end{theorem}

In the normalization of \eqref{eq:quota}, the first correction
has opposite signs for matching and tours.
For \(b=1\) its numerator is \(1-2\gamma_{\rm E}<0\), where
\(\gamma_{\rm E}\) is Euler's constant. For \(b=2\) the numerator
is \(5/2-2\gamma_{\rm E}-\log 2>0\).
Here the dimension tends to infinity after the graph and small-quota
limits. D'Achille, Goldman, Grotto, Mattesini and Trevisan
\cite[Theorems~1.4, 1.5 and 7.5]{High} studied high-dimensional
expansions of the unperturbed costs. At the end of their discussion
they point to the relevance of the Aldous--Percus question.
Theorem~\ref{thm:high} concerns the cubic cost of forcing edge changes
in the independent model. We prove it by normalizing the rows of a
kernel on a fixed gamma probability space.

In the other direction, keep \(d\) fixed and let \(b\) increase.
Theorem~\ref{thm:degree} shows that
\[
  \frac32 dJ^2 b^{1-1/d}\kappa_{b,d}
   =1+\frac{(1-d)(d^2-2d+3)}{6d^4b^2}+O_d(b^{-3}) .
\]
The order \(1/b\) cancels. At \(d=1\) we obtain the first
exponentially small correction as well.

\subsection{Joint behavior at several quotas}

As the replacement quota increases, an edge discarded at one
quota can return at a later one. This happens on a positive fraction
of the edges. In fact we can specify an entire finite sequence of
decisions, subject only to the prohibition on sharing with the
reference at complete disagreement.

For fixed \(0=\delta_0<\delta_1<\dots<\delta_k<\delta_{k+1}=D\)
let \(P_0=O\), and for each other quota let \(P_i\) satisfy its
constraint with cost within \(o(N)\) of its minimum. For a nonzero
binary word \(\sigma=(\sigma_0,\ldots,\sigma_{k+1})\) and an open
interval \(I\subset(0,\infty)\), possibly the whole half-line, put
\[
 F_n(\sigma,I)=\frac1N\#\{e:w_e\in I,\ 
            (\ind_{\{e\in P_i\}})_{i=0}^{k+1}=\sigma\}.
\]

\begin{theorem}\label{thm:patterns}
Almost surely \(F_n(\sigma,I)\) converges to a deterministic
limit independent of all the choices. For every nonempty \(I\)
this limit is positive exactly when \(\sigma_0\sigma_{k+1}=0\).
In particular the normalized symmetric differences
\(|P_i\triangle P_j|/N\) converge to a continuous metric
\(\mathfrak d(\delta_i,\delta_j)\) on the quota interval.
It satisfies \(\mathfrak d(0,x)=2x\) and all triangle inequalities
at three distinct quotas are strict.
\end{theorem}

For example at two interior quotas both patterns \(1010\) and
\(0100\), read in order from zero to \(D\), occur with positive
limiting frequency. More generally the proof in
Section~\ref{sec:prices} identifies the full joint support of the
messages at finitely many prices.

\section{The reference optimizer on the Poisson tree}\label{sec:tree}

The Poisson weighted infinite tree has at each vertex an independent
process of lengths with intensity \(g(t)\dd t\) leading to its children.
Write \(o\) for the root. All functions of rooted trees forget vertex names.
A marking is invariant if, for every nonnegative measurable function of the
marked tree with a directed edge specified,
\begin{equation}\label{eq:exchange}
 \E\sum_{v\sim o} f(\T,o,v)=\E\sum_{v\sim o} f(\T,v,o).
\end{equation}
The measure on directed edges in this identity for the unmarked tree
is obtained by joining two independent trees at their roots with length
\(t\), integrated against \(g(t)\dd t\). This follows by singling out a
point of the Poisson process. We call it the edge measure. A property
holding at the root almost surely then holds at every vertex, by
\eqref{eq:exchange} and induction on distance. The same identity holds
for finite graphs rooted at a uniform vertex.

For the unperturbed recursion, Khandwawala \cite[Theorem~1]{Khan}
proved uniqueness of the fixed law in pseudo-dimension one for general
degree. Salez \cite{Salez} treated matching in pseudo-dimension
greater than one. The determination of the messages by the tree
is called endogeny. See \cite{AB} for the general theory and
\cite{Mur} for the degree problem. The unperturbed fixed-law and
endogeny conclusions in this section are already in
\cite[Theorem~2]{Vine}, as is uniqueness of the optimal invariant
factor \cite[Proposition~8.1]{Vine}. Our proof of
endogeny uses the same Poisson comparison as
\cite[Lemma~7.1 and \S7]{Vine}, differentiating in the mismatch
intensity instead of the shared intensity.
We include the details needed from the unperturbed tree theory of
\cite[\S\S3--4]{Light}, both to fix the coupling and to record the
density bounds for the perturbation. Set
\[
 p_j(z)=e^{-z}\sum_{i=0}^{j-1}\frac{z^i}{i!},\qquad
 \psi_j(z)=-p_j'(z)=e^{-z}\frac{z^{j-1}}{(j-1)!}.
\]

\begin{lemma}\label{lem:tail}
For \(0<M\le\infty\), let \(U\) be real with \(|U|\le M\)
and \(\E U_+^d<\infty\), and put \(B(x)=\E\pos{x+U}^d\).
Suppose that on \((-M,M)\)
\[
 p_b(B(x))\le\Prob(U>x)\le p_{2b}(B(x)).
\]
Then \(\Prob(|U|>t)\le C\exp(-ct^d)\) for \(t\ge0\), with constants
depending only on \(b,d\).
\end{lemma}
\begin{proof}
Write \(m_0=B(0)\) and \(p=\Prob(U>0)\). To bound \(m_0\) we may
suppose \(m_0\ge1\). Set \(R^d=m_0/(2p)\), so \(R<M\).
At least \(3p/4\) of the mass lies in \(0<U\le 8^{1/d}R\), by Markov's
inequality. For \(t\ge R\), the difference \((t+u)^d-u^d\) on this
interval is at least \(c_dt^d\), by compactness after division by \(t^d\).
Thus \(B(t)\ge m_0+cpt^d\). The part of the layer integral of
\(\E U_+^d\) below \(R\) is at most \(m_0/2\). Consequently
\[
 \frac{m_0}{2}\le \frac{1}{cp}\int_{m_0+cm_0/2}^{\infty}p_{2b}(v)\dd v .
\]
Since \(p\ge p_b(m_0)\ge e^{-m_0}\), the right side tends to zero if
\(m_0\to\infty\). This bounds \(m_0\) and bounds \(p\) away from zero.
Now \(B(t)\ge pt^d\) for \(t>0\), giving the upper tail bound.
For the other tail use \(1-p_b(B(-t))\le B(-t)\le
\E[U_+^d\ind_{\{U>t\}}]\) and the upper tail.
\end{proof}

\begin{lemma}\label{lem:base}
There is a measurable function of the tree satisfying \eqref{eq:X}
recursively, with all positive moments finite. Its law has positive
continuous density
\[
 f(x)=\psi_b(G(x))r(x),\qquad G'(x)=r(x)>0 .
\]
As \(x\to+\infty\),
\begin{align}
 G(x)&\sim x^d,\qquad r(x)\sim d x^{d-1},&
 \log f(x)&=-(1+o(1))x^d,\label{eq:density1}\\
 \log G(-x),\ \log r(-x)&=-(1+o(1))x^d,&
 \log f(-x)&=-(b+o(1))x^d .\label{eq:density2}
\end{align}
In particular \(\Zc,\beta\) in \eqref{eq:z} are finite and positive.
\end{lemma}
\begin{proof}
First restrict messages to \([-M,M]\) and clip the output to this
interval. The output survival at interior \(x\) is \(p_b(B(x))\), by
Poisson counting. It is continuous in the input law for weak convergence,
since \((x+u)_+^d\) is bounded and continuous on the interval.
The compact convex fixed point theorem gives a fixed law.
Lemma~\ref{lem:tail} gives tightness and uniform integrability of every
power. Along a subsequence as \(M\to\infty\), passage to the limit gives
\(\Prob(X>x)=p_b(G(x))\) first at continuity points and hence everywhere.
This tail is positive for all real \(x\), so \(G\) is strictly increasing.
Tonelli's theorem applied to the derivative of the power shows that
\(G\) is locally absolutely continuous with derivative \(r\) almost
everywhere. This gives the asserted density almost everywhere.

For \(d\ge1\) the moment bounds and absence of atoms give continuity of
\(r\), with at most polynomial growth. For \(0<d<1\) decompose \(g\)
into its restrictions to \((0,1)\) and \([1,\infty)\). The second
contributes a bounded function. The first is in \(L^p\) for
\(1<p<1/(1-d)\). Starting from \(f\in L^1\), Young's convolution
inequality improves the reciprocal integrability exponent by \(1-1/p\)
at every step, using \(f=\psi_b(G)r\) and \(\psi_b\le1\).
Indeed the sum of a bounded function and an \(L^q\) function, if in
\(L^1\), belongs to \(L^q\), by splitting at twice the bound.
One may take \(1-1/p=1/j<d\) for an integer \(j\ge2\) and reach
\(L^\infty\) in \(j\) steps. Translation continuity of the first kernel
in \(L^1\) and dominated convergence for the second give continuity of
\(r\). We take the continuous versions throughout.

Dominated convergence gives \(G(x)\sim x^d\). The density formula
therefore yields \(f(x)\le C_\eps e^{-(1-\eps)x^d}\) as \(x\to\infty\).
The original two-sided tail bound also gives exponential decay in \(x^d\)
of \(G(-x)\). To see the corresponding bound for \(r(-x)\), integrate
\(g(y-x)f(y)\) over \(y>x\), using this upper bound on \(f(y)\).
For every \(0<\eps<1/2\) the integral is bounded by
\(C_\eps e^{-(1-2\eps)x^d}\int_0^\infty g(t)e^{-\eps t^d}\dd t\).
Thus \(f(-x)\) has a stretched exponential bound too.
In \(r(x)\) the contribution of \(|y|>x/2\) is now exponentially small,
using local integrability of \(g\) at zero. The remaining integral gives
\(r(x)\sim d x^{d-1}\) by dominated convergence after division.
This proves \eqref{eq:density1}. Applying the same upper estimate to
\(G(-x)\) and restricting both integrals to \(x+1<y<x+2\) for lower
bounds proves the first two logarithmic estimates in \eqref{eq:density2}.
The last follows from \(f=\psi_b(G)r\).

For measurability, take independent boundary messages with law \(\mu\)
at generation \(j\) and recurse towards the root. The finite-level laws
are consistent by \eqref{eq:X}. In the resulting process take two
conditionally independent copies given all lengths. Pairs of messages
from different child subtrees are independent and identically distributed
before conditioning, by disintegration of the product law. Put
\[
 e(x)=\Prob(X>x,\widetilde X\le x),\qquad
 z(x)=\int_{\R} g(x+y)e(y)\dd y .
\]
The counts of points with score at most \(x\) in both copies, the first
alone, and the second alone are independent Poisson variables of means
\(G-z,z,z\). Fix \(x\) and temporarily vary the mismatch intensity \(w\)
from zero to \(z(x)\), holding \(G=G(x)\) fixed. Write
\(N_1=C+U,\ N_2=C+V\) with independent Poisson variables of
means \(G-w,w,w\) for \(C,U,V\), respectively. Then
\[
 \frac{\mathrm d}{\mathrm dw}
   \Prob(N_1<b,\ N_2\ge b)
       =\Prob(N_1=N_2=b-1).
\]
Indeed the derivative in a Poisson mean is the expected change
on adding one point, by differentiation of the series. Here the
changes from adding one point separately to the two counts are
added and the change from adding it to both is subtracted.
Applied to \(\ind_{\{N_1<b\}}\ind_{\{N_2\ge b\}}\), this leaves
exactly the simultaneous boundary event. The derivative is at
most \(\psi_b(G)\), strictly smaller for \(w>0\), since the
independent second count increment can then take arbitrarily
large values. The disagreement probability is zero at \(w=0\).
It follows that \(e(x)\le\psi_b(G(x))z(x)\), strictly if \(z(x)>0\).
But
\[
 \int r(x)\psi_b(G(x))z(x)\dd x
    =\int e(y)r(y)\dd y\le\int p_b(G(y))r(y)\dd y=b .
\]
Hence \(e=0\) almost everywhere. The conditional copies agree almost
surely by integration, so the root message is a function of the lengths.
The recursion holds at every vertex simultaneously.
\end{proof}

For each edge \(uv\) let \(X_{u\to v}\) be the message from the component
of \(u\) with this edge deleted. The edge measure ensures the recursion
at both ends simultaneously. Define the reference factor
\[
 a_{uv}=\ind_{\{\xi_{uv}<X_{u\to v}+X_{v\to u}\}}.
\]
An edge is selected exactly when its score \(\xi_{uv}-X_{v\to u}\)
belongs to the \(b\) smallest at \(u\). In particular the degree is \(b\).
The expected incident length is finite by the edge measure and
Lemma~\ref{lem:base}.

We shall use the following comparison for general symmetric edge costs
\(c_{uv}\). Suppose an invariant field of directed messages satisfies
\begin{equation}\label{eq:directed}
 m_{u\to v}=\ord_b\{c_{uw}-m_{w\to u}: w\sim u,\ w\ne v\}.
\end{equation}
Assume that the expected incident sum of the negative parts of
the costs is finite and that the scores
\(R_u(v)=c_{uv}-m_{v\to u}\) have finite counts below every threshold and the scores \(\ell_u,h_u\) of ranks \(b,b+1\)
are integrable and distinct. Write \(M\) for the indicator of
\(c_{uv}<m_{u\to v}+m_{v\to u}\).
For any jointly invariant symmetric marking \(p\in[0,1]\) with sums \(b\)
and integrable incident cost, exchange gives
\begin{equation}\label{eq:slack}
 \E\sum_{v\sim o}(p_{ov}-M_{ov})c_{ov}
 =\E\sum_{v\sim o}(p_{ov}-M_{ov})
       \big(R_o(v)+m_{o\to v}-\ell_o-h_o\big)\ge0 .
\end{equation}
Indeed \(m_{o\to v}\) is \(h_o\) on selected edges and \(\ell_o\)
elsewhere. Thus its outgoing absolute sum with weights \(p\) or \(M\)
is integrable, and the incoming sum has the same expectation.
On a selected edge \(c_{ov}\le |\ell_o|+|m_{v\to o}|\), so \(M\)
has integrable incident cost as well. Exchange replaces the incoming messages
by outgoing ones in expectation. We may then subtract \(\ell_o+h_o\)
since the degrees agree. The multiplier of \(p_{ov}-M_{ov}\)
is \(R_o(v)-\ell_o\le0\) on a selected edge and
\(R_o(v)-h_o\ge0\) on every other edge.

We will also use the comparison on a symmetric set of allowed edges.
In that case all ranks, sums and messages refer to allowed edges, and
the competitors are supported on them.

\begin{lemma}[Insertion at a gap]\label{lem:insert}
In the comparison \eqref{eq:slack}, suppose the scores at a vertex
are almost surely all distinct. Suppose the marked tree is constructed
from a Poisson process of root branches, each with a length and an
independent mark giving the whole descendant tree and all its inward
messages. The remaining marks are recomputed from these branches.
Let \(j\) be the neighbor at rank \(b+1\) at the root.
Suppose almost surely a set of new branches of positive intensity
has the following properties after insertion and recomputation.
The edge to \(j\) loses rank \(b+1\) at the root, and all local rankings
in the component of \(j\) beyond that edge remain unchanged, including
the rank at \(j\) of its edge to the root. Then equality in
\eqref{eq:slack} forces \(p=M\) almost surely.
\end{lemma}
\begin{proof}
We adapt \cite[\S18]{KenE}. Keep edges of rank \(b\) at both ends
and edges of rank \(b+1\) at both ends. This graph has degree at most
two. It has no one-sided infinite path component. Indeed, on such
components, by exchange the probabilities that the root lies at
distances \(l\) and \(l+1\) from the endpoint are equal, using the
edges between these levels. These events are disjoint as \(l\)
varies and hence null. Exchange then excludes such vertices anywhere.

If with positive probability the root were on a doubly infinite path
of this graph, its edge to \(j\) would belong to that path. Perform
one insertion as in the hypothesis. On the far side the path stays
intact, while \(j\) becomes an endpoint, a contradiction to the
preceding exclusion. To justify this use of null events, insert a
single independent marked point with length in \((0,R)\), sampled
from the intensity there divided by \(R^d\). The law after insertion
is absolutely continuous relative to the original one by the Poisson
summation formula. Before recomputing marks the density is the new
count in \((0,R)\) divided by \(R^d\), and measurable recomputation
preserves absolute continuity. Some integer \(R\) gives positive
probability of the desired insertion on the path event, by exhaustion.

Finally, equality in \eqref{eq:slack} allows removal only from rank
\(b\) and addition only to rank \(b+1\). Selection in \(M\) agrees
at both ends. Thus every edge of nonzero difference belongs to the
graph just considered, and the degree constraint forces degree two
at each affected vertex in the difference graph. This would give
a doubly infinite path, which has been excluded.
\end{proof}

\begin{lemma}\label{lem:unique}
Among invariant fractional degree-\(b\) markings the reference factor
\(a\) uniquely minimizes the mean incident length, up to null events.
The real-valued fixed law of \eqref{eq:X} is unique.
\end{lemma}
\begin{proof}
Apply \eqref{eq:slack} to \(c=\xi\), \(m=X\). The ranks are
integrable by the Poisson count with mean \(G\). Insert a point with
score strictly between \(\ell_o\) and \(h_o\). This has positive
intensity, and the outgoing message to the old neighbor of rank
\(b+1\) stays \(\ell_o\). The recursions inside the far component
are unchanged. Lemma~\ref{lem:insert} proves the claim for markings.

For any other real-valued solution one necessarily has
\(\E X_+^d<\infty\), since otherwise infinitely many scores lie
below each finite threshold. Lemma~\ref{lem:tail} with \(M=\infty\)
and the density and conditional-copy arguments of Lemma~\ref{lem:base}
apply to it as well. Hence it too gives a factor on the same length
tree. The two comparisons imply equality of the factors. Write their
messages on one half-tree as \(X,\widetilde X\). Integrating the edge
test over lengths gives
\[
 (X_1+X_2)_+=(\widetilde X_1+\widetilde X_2)_+
\]
almost surely for independent copies of this pair. Restrict first to
\(X_1,X_2>0\). The independent identically distributed differences
sum to zero, so each vanishes. Since \(X\) has unbounded positive
support, testing an unrestricted first copy against arbitrarily large
positive second copies gives \(X=\widetilde X\) almost surely.
\end{proof}

\section{The limiting constrained problem}\label{sec:finite}

Let \(\F_b\) be the set of measurable symmetric functions \(p\) of the
whole length tree with an edge distinguished, with \(0\le p\le1\),
\(\sum_{v\sim o}p_{ov}=b\) almost surely and finite mean incident cost.
Put
\[
 C(p)=\tfrac12\E\sum_{v\sim o}\xi_{ov}p_{ov},\qquad
 D(p)=\tfrac12\E\sum_{v\sim o}(1-a_{ov})p_{ov}.
\]
In particular the edge test and the edge measure give
\begin{equation}\label{eq:optconstant}
 C(a)=\frac{d}{2(d+1)}\,\E(X+X')_+^{d+1},
\end{equation}
where a prime denotes an independent copy.

An invariant random marking with these degree and cost conditions gives
a member of \(\F_b\) by conditioning on the unmarked tree under the
edge measure. Symmetry follows by exchange. Testing the root sum
against any bounded unmarked root function verifies the degree
condition. Both \(C,D\) are preserved since \(a\) is a function of the
lengths. All conditional expectations can first be taken on bounded
edge-length ranges and then chosen consistently by restriction.

We will show that the limiting excess is
\begin{equation}\label{eq:var}
 \excess_{b,d}(\delta)=
       \inf_{p\in\F_b:\,D(p)\ge\delta}\{C(p)-C(a)\}.
\end{equation}
Conditioning produces fractions and loses connectivity. We need to
recover a connected factor and keep the distance constraint even
at \(\delta=b/2\).

\subsection{From a partial factor to a matching and one tour}

By a factor of degree \(b\) we mean a spanning simple graph of
constant degree \(b\). The partial graphs below have maximum degree
\(b\). We use the following deterministic reduction. A family of
graphs with \(N\to\infty\) is locally acyclic here if, for every
fixed \(j\), only \(o(N)\) vertices belong to cycles of length at
most \(j\). This use requires only cycle counts.

\begin{lemma}\label{lem:copies}
Suppose \(H\) is locally acyclic, has maximum degree \(b\) and
\(bN/2-o(N)\) edges, and \(bN\) is even. By discarding \(o(N)\)
edges we can partition the remaining edges as follows.
\begin{enumerate}
\item For odd \(b\) one part is a matching missing \(o(N)\)
vertices.
\item When \(l=\lfloor b/2\rfloor\ge1\), the remaining part lifts
to a path forest on \(l\) copies of each vertex with \(o(N)\)
paths, including isolated copies. Its projection to the original
vertices is simple.
\end{enumerate}
On a bipartite graph all copies have the side of their base vertex.
\end{lemma}
\begin{proof}
For odd \(b\) apply the Tutte--Berge formula. For a set \(S\)
of vertices, consider the odd components of \(H-S\).
Those containing a vertex of degree below \(b\) in \(H\) number
\(o(N)\). Those containing a cycle also number \(o(N)\), uniformly
in \(S\). Indeed short cycles use \(o(N)\) vertices and disjoint cycles
of length above \(j\) number at most \(N/j\). For \(b\ge3\), every
remaining component is a tree on \(s\) vertices with
\(bs-2(s-1)\ge b\) edges to \(S\). For \(b=1\) each remaining
odd component is a singleton with one edge to \(S\). Thus the
number of odd components exceeds \(|S|\) by at most \(o(N)\),
since at most \(b|S|\) edges leave \(S\). This proves the matching
assertion. Discard all edges incident to the unmatched vertices.
After the matching is set aside the maximum degree is now \(2l\).

For \(l>0\) distribute the incident edges at each vertex arbitrarily
among \(l\) copies with capacity two each, joining the indicated
copies at their two ends. There are \(lN-o(N)\) edges. Each cycle
on the copies projects to a closed trail with distinct edges, hence
contains a simple cycle in projection. Short lifted cycles number
\(o(N)\) since they project to edge-disjoint trails and the base
degrees are bounded. Long ones are bounded in number by their
total length divided by the length threshold. Break each cycle by
removing one edge to obtain the required forest.
\end{proof}

Completing the forest to a single tour with simple projection
gives a connected \(2l\)-factor. For odd degree we do this first,
forbidding the matching as well as the specified forbidden edges.
Then complete the matching, forbidding the projected tour as well
as the specified edges. Both forbidden degrees are bounded. In this
way even a problem without a connectivity constraint will have a
connected recovery sequence for \(b\ge2\). The prohibition on
additions leaves any retained edges of the initial graph unrestricted.

\subsection{Completion with forbidden edges}

We give the independent-edge estimate for matchings on the base
points and tours on \(l\ge1\) copies. For matching set \(l=1\) and require \(N\) even.
The base graph is \(K_n\) or \(K_{n,n}\). Two copies can be linked
only when their base vertices form an edge in this graph. We require
that no two links project to the same edge, even during the construction.
Each link uses the length of its projection. In particular the random
variables belong to the base graph throughout.

For a matching the deficit \(k\) is \(N/2\) minus the number of edges.
For a tour a partial solution is a spanning forest of \(k\ge1\)
paths on the copies. Set \(\ell(k)=\log(2e\,l n/k)\) and
\(\gamma=1+1/d\). D'Ambrosio \cite[Lemma~6]{DA} gave a matching
completion bound for exponential input with a forbidden matching.
We adapt the two-round argument of \cite[Lemma~2.1]{Light} to
bounded forbidden degree, bipartite tours and simple projection.
The forbidden graph may be determined by the entire sample.

\begin{lemma}\label{lem:completion}
Fix \(l\), a bound \(\Delta\) on the forbidden degree and
\(D_0,K_0>0\). There exist \(K\ge K_0\) and \(C<\infty\) such that,
with probability at least \(1-n^{-D_0}\) for all sufficiently large
\(n\), the following holds simultaneously. Every partial solution
\(H\) of cost at most \(Kn/2\) can be completed, allowing edge
changes, to a full solution \(P\) with simple projection, for any
forbidden base graph \(B\) of maximum degree \(\Delta\). All
additions avoid \(B\), and
\[
 w(P)\le w(H)+Ck\ell(k)^\gamma .
\]
The extra cost is zero for a complete matching. The empty
configuration gives a solution of cost at most \(Kn/2\) avoiding \(B\).
\end{lemma}
\begin{proof}
For each edge take two independent exponentials \(E_{e,1},E_{e,2}\)
of mean \(2n\), all independent, and write
\(t_e=(\min_i E_{e,i})^{1/d}\).
Realize the lengths as
\[
 w_e=w_n(t_e),\qquad
 w_n(t)=(a_0n)^{1/d}F^{-1}(1-\exp(-t^d/n)).
\]
By \eqref{eq:law}, \(w_n(t)/t\to1\) uniformly on
\(0<t\le C_0(\log n)^r\) for any fixed \(C_0,r>0\), by bracketing
the distribution function between \((a_0\pm\eps)x^d\) near zero.
For any given joint law across sizes, one can enlarge the space by
sampling the exponential arrays conditionally on the lengths at each
size. Their within-size laws are then the independent laws just specified.
No independence across sizes is used.
Use the two graphs \(G_i(k)=\{e:E_{e,i}\le A\ell(k)\}\) with \(A\)
a large fixed constant. Their edges cost at most
\(2(A\ell(k))^{1/d}\) for large \(n\).

Set \(R_k=\lceil6\ell(k)\rceil\) and
\(\alpha=1/(100(1+4l))\). With probability at least
\(1-O(n^{-D_0-1})\), simultaneously for all \(1\le k\le2l n\),
the first graph has at most \(C_1An\ell(k)\) edges, and whenever
\(S\subset U\) (allowing equality) are base sets,
\[
 \frac{k}{4l}\le |S|=j\le\alpha n,\qquad |U|\le(1+4l)j,
\]
the number of edges from \(S\) to \(U^c\) exceeds
\((10R_k+C_2)j\). Here \(C_2\) is any fixed sufficiently large
constant in terms of \(l,\Delta\). The latter count has mean at
least \(Aj\ell(k)/4\), also on \(K_{n,n}\) since every point of
\(S\) then has at least \(n-|U|\) potential neighbors outside \(U\).
For large \(A\) the lower-tail failure probability is at most
\(\exp(-Aj\ell(k)/32)\). There are at most
\(\exp(C_3j\log(eN/j))\) such pairs, with
\(\log(eN/j)\le C_4\ell(k)\) and \(j\ell(k)\ge c_l\log n\).
The claims follow by binomial tail bounds and summation, increasing
\(A\) in terms of the fixed constants.

We describe one step reducing \(k\) by one, starting from a fixed
unweighted \(H\). New links must avoid the projections of \(H\)
and the current configuration, and also \(B\). For matching, move
an unmatched vertex \(u\) by a first-graph edge \(uv\). A link to
an unmatched vertex ends the step. Otherwise replace its edge
\(vw\) by \(uv\), leaving \(w\) unmatched. For tours move a path
endpoint \(u\) on the copies. A link to an endpoint of another
path joins the paths and finishes the step. If \(k=1\), joining
the two ends closes the tour. For \(k>1\) ignore the opposite end
of the same path. If \(v\) is interior to the same path, add \(uv\)
and cut the edge \(vw\) towards \(u\), making \(w\) the new
endpoint. If \(v\) is interior to a different path, add \(uv\)
and cut either incident edge \(vw\), moving to \(w\) on the
separated piece. This also works when \(u\) starts as a singleton.
In a bipartite graph all moves keep the moving endpoint on its
starting side.

The first search starts with at least \(k/2\) choices of the moving
endpoint, on the left in the bipartite case. In fact a bipartite
path forest has \(k\) missing incidences on each side since the
two sides have the same total capacity and the same used degree.
A singleton accounts for two incidences. In the second search
hold a previously achieved endpoint \(x\) fixed. In a forest with
\(k>1\) start outside its path. When entering its path at an interior
vertex, cut on the side away from \(x\), so the moving endpoint
stays outside that path. When \(k=1\) start at the opposite end.
In matching start at a different unmatched vertex. In the bipartite
case the second search starts on the right. Before restrictions on
base points there are at least \((k-1)/2\) possible starts if
\(k>1\), since at most one right incidence belongs to the path of
a left endpoint, and in the ordinary case there are \(k-1\)
other paths. For matching there are at least \(k\) choices.

We also keep the projected neighborhood of \(x\) fixed in the second
search. If \(k>8l\), discard starting copies with the base point of
\(x\), losing at most \(l\) choices. For \(k\le8l\), use only first
search outputs \(x\) off the base points of all the original free
ends in \(H\). This excludes \(O_l(1)\) points. After any sequence
of moves the list of free incidences is the starting list with the
moving incidence replaced by the final one since a move fills one
and frees one. Thus every other starting end for the second search has
a different base point from \(x\) in this case. In all cases there
are at least \(k/4\) starting copies for the second search. During
it exclude as destinations \(v\) the base point of \(x\) and all
its neighbors in the projection at the start of this search.
By induction no moved endpoint can then be a copy of that point,
and no projected edge incident to it changes. This costs at most
\(2l+1\) additional exclusions per move.

For either search let \(H_0\) be its initial configuration and \(S_i\)
all copies reachable as moving endpoints in at most \(i\) moves.
Write \(\operatorname{pr}\) for projection to the base points. If
the step has not finished, \(|S_{i+1}|\ge2|S_i|\) for \(i<R_k\)
and \(|\operatorname{pr} S_i|\le\alpha n\). Otherwise take
\[
 S=\operatorname{pr} S_i,\qquad
 U=S\cup\operatorname{pr}\big(N_{H_0}(S_{i+1})\big).
\]
Then \(|U|\le(1+4l)|S|\) and \(|S|\ge k/(4l)\).
Fix one reachable copy per point of \(S\) and one witness for it.
Exclude the at most \(3i\) points touched by its moves, the moving
base point itself, the forbidden and projected neighbors specified
above, and the opposite endpoint when required. These cost at
most \(3i+C_2\) exclusions per point. Expansion leaves a first-graph
link to a base point outside \(U\) satisfying all restrictions.
Choose a copy \(v\) there. Unless the step ends, the edge \(vw\)
removed is in \(H_0\) since \(v\) was untouched. Then \(w\in S_{i+1}\),
a contradiction.

It follows that each search produces more than \(\alpha n\)
distinct base positions within \(R_k\) moves unless the step
has already succeeded. Take one witness for each retained first
position \(x\), and carry out the second search from that witness.
Each resulting pair \(xy\) would finish the step in its own
configuration. After dropping pairs at the same base point,
pairs in the original projection, pairs in the fixed projected
neighborhood of \(x\), and duplicates, at least \(c_0 n^2\)
distinct candidate base edges remain. The fixed neighborhood
ensures that only \(O_l(1)\) second positions for each first
position were lost to current adjacency. So far only \(H\), the
first graph off its projection and the forbidden subset of that
first graph off the projection have been used.

Fix a deterministic candidate \(H\), and condition on
\[
 \mathcal G_H=\sigma\big((E_{e,1})_e,(E_{e,2})_{e\in\operatorname{pr} H}\big).
\]
This reveals the cost of \(H\) but leaves the second layer off
its projection independent. On the first-graph size event the
forbidden subset has at most
\[
 \sum_{i\le \Delta n}\binom{\lceil C_1An\ell(k)\rceil}{i}
 \le \exp(C_5 n\log(eA\ell(k)))
\]
possibilities. Use a deterministic ordering for all witness choices.
For each possibility giving the indicated number of pairs the
conditional probability that at most \(\Delta n\) of them belong to
the second graph is at most \(\exp(-c_1 A n\ell(k))\) by the binomial
lower tail. More than \(\Delta n\) leave a choice outside every
\(B\). Even if \(B\) is selected using the second layer, failure
forces this event for some enumerated first-layer subset.
Consequently the probability of failure for this \(H\) with
\(w(H)\le Kn\), on the stated first-graph events, is at most
\[
 \Prob(w(H)\le Kn)
 \exp\{C_5 n\log(eA\ell(k))-c_1 A n\ell(k)\}.
\]

A step uses at most \(2R_k+1\) new edges at total cost at most
\(C_6 A^{1/d}\ell(k)^\gamma\). By grouping in successive halves,
\(\sum_{i=1}^k\ell(i)^\gamma\le C_7 k\ell(k)^\gamma\).
In particular the sum up to \(2l n\) is at most \(2lC_7 n\).
Choose \(K=8l C_6C_7 A^{1/d}\), increasing \(A\) to ensure
\(K\ge K_0\). The expected number of possible \(H\) of cost at most
\(Kn\) is at most \(\exp(C_8 n(1+\log A))\). Indeed
\(\Prob(w_e\le x)\le C x^d/n\) for every \(x>0\), and hence
\(\E e^{-w_e/K}\le C'K^d/n\). Distinct projected edges have
independent costs, and there are at most \(l^{2j}\) lifts of any
\(j\) of them. Sum the bound
\(e^n(C'K^d/n)^j\binom{n^2}{j}l^{2j}\) over \(j\le2l n\).
Replacing the binomial by \(n^{2j}/j!\) gives increasing terms up
to \(2l n\) for large \(A\), with the claimed bound by Stirling's
formula. Thus the exponential failure estimate absorbs both counts
uniformly in \(k\) for sufficiently large \(A\).
Starting at cost at most \(Kn/2\), the increase over all steps is
at most \(Kn/4\), keeping every intermediate configuration within
the budget. The sum from the actual starting deficit gives the
claim. This proof permits the starting graph itself to contain
edges of \(B\), since only additions are restricted.
\end{proof}

\subsection{Empirical limits and rounding}

We give details of the almost sure passage to the tree. Use \(t_e\)
as the label in bounded neighborhoods, retaining edges with \(t_e\le R\)
for a fixed cutoff \(R\) and exploring to a fixed graph radius. At a
uniform vertex the unmarked neighborhood converges to the corresponding
one on the Poisson tree. Indeed a newly explored vertex has \(n-O(1)\)
eligible neighbors in a bounded exploration, each with probability
\(1-e^{-R^d/n}\), and conditional label density proportional to
\(g(t)e^{-t^d/n}\) on \((0,R)\). The explored size has uniformly bounded
moments by comparison with a finite-depth binomial branching process.
Stopping after a fixed number of vertices bounds the chance of any
collision by \(O(1/n)\), and the stopping bound can then be removed.
In the bipartite case forget the side labels.

The empirical averages of bounded local tests converge almost surely
for any fixed countable list of tests with null discontinuity sets.
Here is one concentration argument. At each vertex keep at most
\(\lceil\log^2 n\rceil\) shortest eligible edges and retain an edge only
if kept at both ends. The probability that this changes the graph is
summable by the binomial tail bound. A single input change now alters
at most five retained edges, so its effect on an average of radius-\(r\)
tests bounded by one is at most \(c_n=C_r(1+\log^2 n)^{r+1}/n\).
In the exposure martingale each difference is bounded by \(c_n\) and
has conditional variance at most \(c_n^2 R^d/n\), by comparison with the
value when the edge is absent. The martingale Bernstein inequality gives
a summable bound for every fixed positive deviation, since the summed
conditional variance is at most \(n c_n^2 R^d\).
The empirical mean cutoff degree also converges almost surely by the
binomial bound on the total edge count. Together with convergence of
the degree frequencies this implies uniform integrability of the cutoff
degrees under the empirical laws.

Work on the probability-one event given by countable determining tests
at integer cutoffs and radii, and Lemma~\ref{lem:completion} for a
countable set of increasing budgets. Any sequence of binary edge markings
has a subsequential empirical limit on these neighborhoods. To see this,
truncate neighborhood sizes, use compactness of the label intervals
and finiteness of the remaining shapes and marks, then take a diagonal
subsequence. The unmarked limit has no cutoff or ordering ties.
Uniform integrability of the cutoff degrees passes \eqref{eq:exchange}
first to bounded continuous local tests restricted to an edge cutoff,
then to all nonnegative tests by determination of measures.
If solutions have bounded normalized cost, their degree remains \(b\)
in the limit. The mean number of selected edges lost beyond \(R\) is
at most twice the normalized cost divided by \(w_n(R)\), and \(w_n(R)\to R\).
The limiting incident cost divided by two is at most the lower limit of
the normalized costs, by truncation. Joint disagreement fractions pass
to the limit by the same tail argument. These compactness statements
are deterministic on the stated event and also apply to arbitrary
choices of solutions on each observed graph.

We next convert a fractional marked neighborhood rule to an integral
solution. For fixed cutoff \(R\), write \(G_R\) for the finite graph of
labels \(t_e\le R\). The proportion of vertices of \(G_R\) on cycles of
length at most \(l\) tends to zero for each fixed \(l\), by local
convergence to a tree.

\begin{lemma}\label{lem:round}
Let \(0\le x_e\le1\) on \(G_R\) have all degree sums at most \(b\).
For any distinguished edge set \(B\), there is a subgraph \(H\)
of \(G_R\) of maximum degree \(b\) satisfying, uniformly over \(x,B\),
\[
 |H|\ge\sum_e x_e-o(n),\quad
 |H\cap B|\le\sum_{e\in B}x_e+o(n),\quad
 w(H)\le\sum_e w_ex_e+o(n).
\]
\end{lemma}
\begin{proof}
Minimize cost over fractional degree bounds and edge boxes with the
two sums \(\sum_e x_e,\sum_{e\in B}x_e\) fixed. Choose an extreme
minimizer. In its graph of strictly fractional edges, let \(t\) count
the incident vertices with tight degree bound and \(f\) the edges.
Then \(f\le t+2\), since otherwise a nonzero perturbation in the kernel
of those rows and the two sums is possible in both directions. Each
tight vertex in this graph has degree at least two by integrality of
the bound. Hence
\[
 \sum_{\text{tight }v}(\deg_f(v)-2)+
 \sum_{\text{loose }v}\deg_f(v)=2f-2t\le4 .
\]
Delete fractional edges incident to loose vertices or vertices of
fractional degree above two, losing at most twelve edges. Indeed
\(j\le3(j-2)\) for each such degree \(j\ge3\). On each remaining
path or cycle the fractions alternate between \(p\) and \(1-p\) for
some \(p\), since at an internal vertex the two original fractional
entries sum to one.

Delete one edge per cycle and split paths into blocks of at most
\(\lceil\sqrt n\rceil\) edges by deleting separators. This loses
\(o(n)\) edges uniformly, since any disjoint collection of cycles
has cardinality \(o(n)\), by the short-cycle observation and then
\(l\to\infty\). On each block independently choose one of the two
alternating classes with probabilities giving exactly those fractions.
Keep all integral edges of the minimizer. At a surviving fractional
vertex at most one rounded edge is used, and the original residual
capacity is at least one. Each of the three displayed statistics has
variance \(O_R(n^{3/2})\), by summing squared block lengths and using
\(w_n(R)=O_R(1)\). Thus a simultaneous error \(o(n)\) is attainable,
for example with tolerance \(n^{7/8}\). The output has maximum
degree \(b\), and all its short cycles belong to \(G_R\).
\end{proof}

\begin{proposition}\label{prop:transfer}
The convergence assertions of Theorem~\ref{thm:main} hold with
\eqref{eq:var} as the limit.
\end{proposition}
\begin{proof}
We detail the recovery of feasible finite solutions. For a fixed
\(p\in\F_b\), approximate it under the edge measure by symmetric local
functions \(p_i\in[0,1]\), vanishing beyond a fixed cutoff \(R_i\), with
\begin{equation}\label{eq:approx}
 \E\sum_{v\sim o}(1+\xi_{ov})|p_i(ov)-p(ov)|\longrightarrow0 .
\end{equation}
First truncate the integrable tail. On the finite edge measure at each
cutoff use conditional expectations on finite partitions of the two
rooted neighborhoods and the distinguished edge length. Increasing
radii, cutoffs and rational interval partitions generate the full
information, and their boundaries are null. Symmetrize under reversal.
This construction uses just a countable family of cells, so local
averages converge on the preceding event. It remains valid jointly
with converging binary markings, using uniform integrability of
cutoff degrees.

For fixed \(i\) apply the rule to the finite graph. Put
\(s_u=\sum_v p_i(uv)\) and divide each entry by
\(\max(1,s_u/b,s_v/b)\). This enforces the degree bounds
and loses mass at most \(\sum_u(s_u-b)_+\), by charging each
decrease to a maximizing endpoint. By \eqref{eq:approx} and local
convergence, both the normalized loss and the normalized deficiency
from \(m\) tend to zero in the iterated limit, first \(n\to\infty\)
and then \(i\to\infty\). For each fixed \(i\) the initial cost divided
by \(N\) converges to \(C(p_i)\), by bounded-cutoff convergence of
\(w_n(t)\) to \(t\). Thus Lemma~\ref{lem:round} gives partial factors missing
\(o(n)\) edges and of cost at most \(N(C(p)+o(1))\), in this
iterated sense. Lemma~\ref{lem:copies} and then
Lemma~\ref{lem:completion} give full solutions with additional
cost \(o(n)\), since \(k\ell(k)^\gamma/n\to0\) as \(k/n\to0\).
For the copies lemma the short-cycle estimates are first used at
fixed \(i\), with an arbitrary fixed cycle threshold. The count of
long disjoint cycles divided by \(N\) is bounded by a constant
over that threshold, independently of the cutoff. The unmatched
and deleted fractions thus vanish in the iterated limit.
Choose all budgets large in terms of \(C(p)\) and the fixed degree,
using \(N\le2n\), since the two original parts have nonnegative costs
bounded by the original total cost. All added edges can be required
to avoid an arbitrary additional graph of fixed bounded degree.

Apply this construction first to \(p=a\) without forbidden edges.
Compactness and Lemma~\ref{lem:unique} give the matching lower bound,
so \(w(O)/N\to C(a)\), and every marked subsequential limit of \(O\)
is the factor \(a\). In particular this identification holds jointly
with other markings. Starting
with the empty graph, construct the tour on copies when \(b\ge2\),
and the matching when \(b\) is odd, forbidding \(O\) throughout
and forbidding the tour in the matching step. This gives disjoint
solutions of bounded normalized cost. Taking a joint
limit and projecting onto the lengths proves finiteness in
\eqref{eq:var} even at \(b/2\).

For an arbitrary feasible \(p\) in \eqref{eq:var}, repeat the construction
with \(B=O\). The initial normalized overlap with \(O\) converges at
fixed \(i\) to \(\tfrac12\E\sum_v a_{ov}p_i(ov)\), and its limit as
\(i\to\infty\) is \(b/2-D(p)\). Delete any excess old edges of the
rounded configuration beyond \(m-\lceil\delta N\rceil\). This costs
only \(o(n)\) additional deletions in the iterated limit. Complete
with forbidden graph \(O\). The result has the required distance
and gives the upper bound in \eqref{eq:var}. For the reverse bound
take a joint empirical limit of \(O\) and constrained minimizers,
and project the latter onto the unmarked tree. This gives a member
of \(\F_b\) with the required distance and at most the limiting cost.

The function in \eqref{eq:var} is convex by mixing rules, nondecreasing,
and zero at zero. It is lower semicontinuous. Indeed, for a sequence
with bounded costs take a weak-star limit in \(L^\infty\) of the edge
measure, using separability of \(L^1\) and a subsequence. Symmetry and
the box constraints persist. The mass beyond length \(R\) is at most
a constant times \(1/R\), so testing with bounded root functions
at finite cutoffs and then removing the cutoff preserves degrees and
distance. The cost is lower semicontinuous by truncation.
Thus the function is continuous also at the endpoints by convexity
along a chord. Pointwise convergence on a countable dense set including
the endpoints gives uniform convergence by monotonicity. All
subsequence arguments permitted arbitrary choices of \(O\), proving
the simultaneous claim.

For the moment assertion let \(T_n\) be the least unscaled cutoff
at which every vertex has degree at least \(3n/4\) (on each side
for the bipartite graph). Even after deletion of \(O\) and any fixed number of additional
bounded-degree graphs the minimum degree exceeds \(n/2\) for large
\(n\). Thus we can take \(\lfloor b/2\rfloor\) successive edge-disjoint
Hamilton cycles and, for odd degree, a perfect matching by taking
alternate edges of one more cycle. For ordinary graphs use Dirac's
theorem. For balanced bipartite graphs, add missing edges until
complete and reverse this process. If a deleted edge breaks a cycle
into a spanning path \(x_1,y_1,\ldots,x_n,y_n\), some index \(i\)
has both \(x_1y_i\) and \(x_i y_n\) present since the endpoint
degree sum exceeds \(n\). Removing \(x_i y_i\) and using these two
edges closes a cycle. Thus the normalized costs needed here are
bounded by \(C n^{1/d}T_n\). If \(\E L^\eta<\infty\), then for large
\(n\) and all sufficiently large \(t\),
\[
 \Prob(T_n>t)\le 2n\,2^n\big(\E L^\eta/t^\eta\big)^{n/5}.
\]
This follows by choosing the missing edges at a deficient vertex.
It gives a uniform bound on every fixed moment of \(T_n\) for all
sufficiently large \(n\). On the good event of
Lemma~\ref{lem:completion} normalized costs are bounded by a constant.
On its complement Hölder's inequality and an arbitrarily large
\(D_0\) give a vanishing contribution in any fixed \(L^p\).
Finally, for a random competitor of expected distance at least
\(\delta\), its expected excess is bounded below by
\(\excess_{b,d}(\delta)-\E\|\excess_n-\excess_{b,d}\|_\infty\)
by Jensen's inequality. The samplewise constrained minimizer gives the
opposite bound with a plus sign. Finite choices can be made measurably.

Without any moment we still have the lower bound with the error
\(\E\sup_x(\excess_{b,d}(x)-\excess_n(x))_+\), which tends
to zero by bounded convergence, being bounded by \(\excess_{b,d}(D)\).
For the upper bound take a deterministic \(\epsilon_n\downarrow0\)
so slowly that the event of uniform error at most \(\epsilon_n\)
for all reference optima has probability \(p_n\to1\).
On this event use a minimizer at quota \(\delta/p_n\), and
otherwise keep \(O\). For \(\delta\) in any compact subinterval
of \([0,D)\) this is feasible for large \(n\), and the expected
excess is at most
\(p_n(\excess_{b,d}(\delta/p_n)+\epsilon_n)\).
Uniform continuity gives the claim.

At \(\delta=D\) the expected constraint requires disjointness
almost surely. Suppose \(L\) has no finite positive moment.
Then the minimum of any fixed number \(j\ge1\) of independent
copies has infinite mean. Otherwise Markov's inequality would give
\(\Prob(L>t)=O(t^{-1/j})\), implying a finite smaller moment.
Fix any solution \(P_0\) and condition on its unscaled lengths
being at most \(C\) each, for \(C\) with \(F(C)>0\).
The minimum \(T\) over the other edges still has infinite mean.
When \(T>mC\), \(P_0\) is the unique optimum and every different
solution costs at least \(T-mC\) extra in unscaled units.
This proves the assertion at the endpoint. In fact the same
argument gives \(\E\excess_n(\delta)=\infty\) at every positive
samplewise quota in this case.
\end{proof}

\section{Penalized factors and the two thresholds}\label{sec:penalty}

For \(\lambda>0\) put
\begin{equation}\label{eq:gain}
 \gain(\lambda)=\sup_{p\in\F_b}\{\lambda D(p)-C(p)+C(a)\}
   =\sup_{0\le\delta\le b/2}\{\lambda\delta-\excess_{b,d}(\delta)\}.
\end{equation}
We extend this function by \(\gain(0)=0\).
An optimizer minimizes the cost with \(\lambda\) added to each
reference edge. To construct one, write \(S_i=\xi_i-X_i\), let
\(j\) index the \(b\)-th smallest \(S_i\), and split the others into
\(L=\{i:S_i<S_j\}\) and \(U=\{i:S_i>S_j\}\).
For any distinguished set \(D\) of children define
\[
 T(D)=\ord_b\big(\{\xi_i+\lambda-Z_i:i\in D\}
                \cup\{\xi_i-Y_i:i\notin D\}\big),
\]
where the entries are counted with multiplicity.
Take independent coupled triples at the children and seek the recursion
\begin{equation}\label{eq:triple}
 X=S_j,\qquad Y=T(L\cup\{j\}),\qquad Z=T(L).
\end{equation}
The two choices of \(D\) reflect whether the deleted parent edge is
absent from or present in the original factor. In the latter case
exactly \(b-1\) old child edges are charged. The surcharge has a plus sign. On a reference edge the inclusion
test is \(\xi+\lambda<Z+Z'\), as on p.~11212 of \cite{AP}.
Thus its score is \(\xi+\lambda-Z\), as in
\cite[eqs.~(19)--(22)]{PPR} and \cite[eq.~(41)]{DA}.
The displayed recursion for \(Y\) on the same page of \cite{AP}
and equation (96) of \cite{AB} print \(\xi-(Z+\lambda)\)
for this candidate, which would discount the edge.

\begin{lemma}\label{lem:triple}
There is a solution of \eqref{eq:triple} with \(X\) of law \(\mu\)
and \(Z\le Y\). Its three coordinates have two-sided tails bounded by
\(C e^{-ct^d}\), uniformly in \(\lambda\).
\end{lemma}
\begin{proof}
Cap \(Y,Z\) above at \(M\), leaving \(X\) unchanged. The recursion
maps the compact convex set of laws with the prescribed \(X\)
marginal and \(-M\le Z\le Y\le M\) into itself. Indeed all scores
are at least \(-M\), and charging the distinguished point raises
its score by \(\lambda+Y_j-Z_j\). This map
is weakly continuous. Indeed, lengths exceeding \(2M\) can be
ignored for the capped statistics except for the original ranks.
The probability that a reference point of rank at most \(b\) comes
from length above \(R\) is at most
\[
 p_b(G(R/2))+\int_R^\infty g(t)\Prob(X\ge t-R/2)\dd t=o(1).
\]
On a finite length interval continuity follows by conditioning on the
count and using absence of original score ties, with a fixed default
when the count is too small. A fixed law follows by the compact
convex fixed point theorem.

Put \(B(x)=\E\pos{x+Y}^d\). At most \(b\) of the scores
\(\xi_i-Y_i\) are raised. For \(-M<x<M\) the tails of both capped
outputs lie between \(p_b(B(x))\) and \(p_{2b}(B(x))\).
Lemma~\ref{lem:tail} applies to \(Y\), and its proof bounds the tails
of \(Z\) as well. Let \(M\to\infty\) along a weakly converging
subsequence. At any fixed score ceiling \(s_0\), the probability of
an omitted candidate from \(t>R\) below the ceiling is bounded by
\(\int_R^\infty g(t)\Prob(Y\ge t-s_0)\dd t\), uniformly small.
Truncation in length and then removal of the score ceiling justify
the recursion for the limit. All tail constants are independent of
the surcharge.
\end{proof}

As for the original process, independent boundary triples with this law
give consistent inward messages. Compute reverse messages outwards,
omitting the receiving neighbor. Under the edge measure the two halves
carry independent inward fields, by Poisson summation with the whole
descendant field as mark. In detail, after selecting a root branch,
the remaining process of marked branches has its original law
and is independent of the selected branch. On either half-tree the
message toward the joining edge depends only on that half. The other
outward messages follow by induction on depth, using the joining
edge at the initial step. Interchanging the halves therefore
interchanges the two marked orientations, proving
\eqref{eq:exchange}. The \(X\) field is the original measurable field by the conditional-copy proof
of Lemma~\ref{lem:base}. Put
\[
 c_{uv}=\xi_{uv}+\lambda a_{uv},\qquad
 m_{u\to v}=
 \begin{cases}
 Z_{u\to v},&a_{uv}=1,\\
 Y_{u\to v},&a_{uv}=0 .
 \end{cases}
\]
Deleting an old edge leaves the first \(b-1\) reference children
among the other neighbors. Deleting any other edge leaves the first
\(b\). Thus \eqref{eq:directed} holds. The ranks \(b,b+1\) of
the new scores are bounded between ranks \(b,2b+1\) of
\(\xi_i-Y_i\), so they are integrable by the Poisson count and the
tail bounds. A tie across the cutoff would require
\(c_{uv}=m_{u\to v}+m_{v\to u}\) on an edge. Given the two halves
this restricts the continuous length to at most two values.
Consequently
\[
 B_{uv}=\ind_{\{c_{uv}<m_{u\to v}+m_{v\to u}\}}
\]
is an invariant degree-\(b\) factor. Its cost is integrable by the
edge measure since the test implies \(\xi_{uv}<Y_{u\to v}+Y_{v\to u}\).
Projection gives a feasible fractional marking, and
\eqref{eq:slack} against any member of \(\F_b\) proves optimality at
this surcharge.

Put
\begin{equation}\label{eq:qe}
 q=\E\sum_{v\sim o}(1-a_{ov})B_{ov},\qquad
 e=\E\sum_{v\sim o}\xi_{ov}(B_{ov}-a_{ov}).
\end{equation}
These are incident sums, so
\begin{equation}\label{eq:dual}
 2\gain(\lambda)=\lambda q-e,\qquad
  q/2\in\partial\gain(\lambda),\qquad 0\le e\le\lambda q .
\end{equation}
Here \(\partial\) denotes the set of supporting slopes. As
\(\lambda\downarrow0\), \(q\to0\). Indeed the projections have
costs tending to \(C(a)\), and the weak-star compactness argument
of Proposition~\ref{prop:transfer} and Lemma~\ref{lem:unique} force
all their limit points to be \(a\). This argument needs no uniqueness
of the penalized recursion.

Set \(A=Y-X\), \(W=X-Z\), so \(A+W\ge0\). Use primes for an
independent copy. Under the edge measure an edge newly selected has
\(X+X'<\xi<Y+Y'\). Equivalently,
\begin{equation}\label{eq:q}
 q=\E\int_0^{(A+A')_+}g(X+X'+z)\dd z .
\end{equation}
The convention \(g(t)=0\) for \(t\le0\) incorporates the boundary
at zero.

\section{A scale chosen from the disagreement}\label{sec:scale}

The estimates below extend the close-competitor argument of
\cite[Lemma~18]{DA} and \cite[Lemma~10.1]{KenA}. For a large negative
type we need to find a sufficiently large positive type at the
other end of the edge. The weight below accounts for its probability.
We derive the needed tightness before knowing the size of \(q\).
Throughout this section and the next put
\[
 s=q+\sqrt{\lambda},\qquad \tau=\lambda/s .
\]
Both tend to zero and \(0<\tau\le s\). In particular \(e\le s^3\).

\subsection{The conditional rank kernel}

Let \(\rho\) denote the law of \((X,A,W)\), with coordinates
\((y,a',w')\) in integrals. Given \(X=x\) in \eqref{eq:triple},
the child at rank \(b\) has type \(X_j\) with transition kernel
\begin{equation}\label{eq:kernel}
 K(x,\dd y)=\frac{g(x+y)}{r(x)}\mu(\dd y).
\end{equation}
Conditional on its type, its other marks have the ordinary conditional
law. The points above the distinguished score are an independent
Poisson process with intensity
\[
     g(x+y+z)\dd z\,\rho(\dd y,\dd a',\dd w'),\qquad z>0 ,
\]
where \(z\) is the upward gap. There are also \(b-1\) lower points.
Before sorting them they are conditionally independent of one
another and of the other two groups, each with probability measure
\[
     G(x)^{-1}g(x+y-z)\dd z\,\rho(\dd y,\dd a',\dd w'),\qquad z>0 ,
\]
where \(z\) is the downward gap. These facts follow by changing
from lengths to original scores and conditioning on the point at
rank \(b\) and the count below it. The kernel \(K\) is reversible
for \(\pi\), since the two-type measure in \eqref{eq:z} and
\eqref{eq:kernel} is symmetric. We use a subscript \(\pi\) on a
probability or expectation to change only the type marginal from
\(\mu\) to \(\pi\).

\begin{lemma}\label{lem:slack}
Fix \(\epsilon=1/10\) and let
\[
 \omega(y)=
 \begin{cases}
 (1+y)^{d-1},& y\ge0,\\
 \exp(-(1+\epsilon)|y|^d),& y<0 .
 \end{cases}
\]
For all sufficiently small \(\lambda\),
\begin{equation}\label{eq:third}
 \E\big[\omega(X)\min(A_+,1)^3\big]\le C s^3 .
\end{equation}
\end{lemma}
\begin{proof}
In one half-tree let \(\eta>0\) be the gap from its \(b\)-th to its
\((b+1)\)-st original score. Insert an edge of length
\(\xi=x+y+z>0\), \(z>0\), where \(x,y\) are the original half-tree
messages. This edge is outside the original factor. Its score at
the first endpoint is \(x+z\), and the two cutoff scores there
are \(x\) and \(x+\min(\eta,z)\). If the edge is newly selected,
its summand on the right of \eqref{eq:slack} for the original costs
and competitor \(B\) is exactly
\begin{equation}\label{eq:gapslack}
 (z-\eta)_+ .
\end{equation}
All other terms in that identity are nonnegative. The choice of a
short \(\eta\) will produce a lower bound on \(e\).

Fix the second half with \(X'=y\) and \(A'=t>0\). Put \(u=\min(t,1)\).
Assume \(u\ge M s\) for a sufficiently large constant \(M\).
For two independent halves both satisfying \(1\le X\le2\) and
\(A>u/4\), we obtain a lower bound \(cu\) for the integral in
\eqref{eq:q} by integrating up to \(u/2\), where the length stays in a fixed compact
subinterval of \((0,\infty)\). Therefore
\[
 \Prob(1\le X\le2,\ A>u/4)^2\le C q/u\le C/M .
\]
Increasing \(M\) gives a set of marks
\(D=\{1\le X\le2,\ A\le u/4\}\) of probability bounded away from
zero, uniformly in \(u\).

Use \(x\in I_y=[1+(-y)_+,2+(-y)_+]\) for the first half.
Given \(X=x\), the distinguished child belongs to \(D\) with
probability at least \(c>0\) by \eqref{eq:kernel} and
\(r(x)\asymp(1+x)^{d-1}\) for \(x\ge1\).
Then \(W_j\ge-A_j\ge-u/4\).
In the upper Poisson process require a point in \(D\) of gap below
\(u/4\), and exclude every point with \(A_i-z_i>u/4\).
These restrictions concern disjoint sets, since a point of \(D\)
has \(A_i\le u/4\). They are also independent of the distinguished
child given \(X=x\). The first set has mean
at least \(cu(1+x)^{d-1}\). The excluded mean is at most
\[
 \E\int_0^{A_+}g(x+X+z)\dd z\le C(1+x)^{(d-1)_+}.
\]
For \(d<1\) the integral over any interval of length \(a\) is at
most \(a^d\). For \(d\ge1\) the bound follows from the uniform moments
of \(X,A\). On the indicated event the distinguished point and all
higher points have new \(Y\)-scores at least \(x-u/4\). As there are
only \(b-1\) lower points, \(A\ge-u/4\). Also \(\eta\le u/4\).
The conditional probability of these two conclusions is at least
\[
 c u(1+x)^{\min(d-1,0)}
                   \exp\{-C(1+x)^{(d-1)_+}\}.
\]
The lower points are unrestricted in this estimate.

Now \(u/2<z<3u/4\) ensures \(z<A+A'\), and
\eqref{eq:gapslack} is at least \(u/4\).
On this range \(g(x+y+z)\ge c(1+y_+)^{d-1}\) for \(x\in I_y\).
Integrating in \(z\) and then \(x\) gives at least \(c u^3\omega(y)\)
in the expected incident excess conditional on the second half in
the edge integral. Indeed for \(y<0\) the mass of \(I_y\) is
\(\exp(-(1+o(1))|y|^d)\) as \(y\to-\infty\), by
\eqref{eq:density1}, and the other losses in \(x\) are
\(\exp(-o(|y|^d))\). Bounded \(y\) are covered by positivity and
continuity. Integrate over the second half and use \(e\le s^3\).
The omitted range \(u<Ms\) costs at most \(M^3s^3\E\omega(X)\).
\end{proof}

\begin{lemma}\label{lem:mom}
For every fixed \(m_1\ge0\), uniformly as \(\lambda\downarrow0\),
\begin{align}
 \E_\pi(A_+/s)^{5/2}&\le C,\label{eq:pimom}\\
 \E\big[(1+|X|)^{m_1}(A_+/s)^{6/5}\big]&\le C_{m_1}.\label{eq:mumom}
\end{align}
The laws of \(A/s,W/s\) are tight under both type marginals.
For \(b\ge2\), \eqref{eq:mumom} also holds with \(W_+\) in place of
\(A_+\).
\end{lemma}
\begin{proof}
For the first two inequalities write \(A_+=\min(A_+,1)\max(A_+,1)\).
For a weight \(w(X)\) and \(p<3\), Hölder's inequality gives
\[
 \E[w(X)(A_+/s)^p]\le
 C \left(\E\left[
 \left(\frac{w(X)}{\omega(X)^{p/3}}\right)^{3/(3-p)}
 \max(A_+,1)^{3p/(3-p)}\right]\right)^{(3-p)/3}.
\]
For \(w=r/\Zc,\ p=5/2\), the factor in \(X\) in parentheses
is bounded at the negative end up to a constant, since
\(1-(1+\epsilon)p/3>0\). For the polynomial weight and \(p=6/5\)
its negative-end growth after the outer exponent \(3/(3-p)\)
inside the expectation has rate \((1+\epsilon)p/(3-p)<1\)
in \(|X|^d\). In both cases it has a moment strictly larger than
one under \(\mu\), by \eqref{eq:density1}--\eqref{eq:density2}.
Another application of Hölder and Lemma~\ref{lem:triple} suffice.

Write \(z_i=S_i-X\) for \(i\in U\). At most \(b-1\) scores come
from \(L\), so the update for \(Z\) gives
\begin{equation}\label{eq:W}
 W\le \max\{A_j,\sup_{i\in U}(A_i-z_i)\}.
\end{equation}
Under \(\pi\) the distinguished child again has type law \(\pi\).
For \(b\ge2\) we also consider the parent measure
\((1+|x|)^{m_1}\mu(\dd x)\). The induced measure on the child
has density with respect to \(\mu(\dd y)\) given by
\[
 \int (1+|x|)^{m_1}\psi_b(G(x))g(x+y)\dd x,
\]
bounded by a polynomial in \(1+|y|\), since \(\psi_b(G(x))\)
decays at both ends and \(g\) is locally integrable with at most
polynomial growth away from zero.

For the upper points, either parent measure \(\nu\) just used has
bounded density with stretched exponential decay. For such a measure
\begin{equation}\label{eq:kernelbound}
 \int g(x+t)\nu(\dd x)\le C(1+|t|)^{(d-1)_+}
\end{equation}
by splitting at \(x+t=1\).
The expected sum of \(((A_i-z_i)_+/s)^{6/5}\) over the upper
points under that parent measure is bounded by
\[
 C\E\left[(A_+/s)^{6/5} A_+
                    (1+|X|+A_+)^{(d-1)_+}\right].
\]
This is bounded by the same Hölder estimate as above, which allows an
additional fixed polynomial in \(A_+\) since its unscaled moments are
uniformly bounded. Thus \(W_+/s\) is tight under \(\pi\), and the
asserted weighted bound under \(\mu\) holds when \(b\ge2\).
Finally \(A_-\le W_+\) and \(W_-\le A_+\). Tightness transfers from
\(\pi\) to \(\mu\) by the fixed integrable density \(\Zc/r\).
\end{proof}

\section{The two crossing rates and the limiting equation}\label{sec:ode}

We adapt the stationary projection of \cite[\S13.2]{DA} and
\cite[\S10.2]{KenA}, keeping all \(b-1\) lower competitors.
Let \(F_s(x,u)=\Prob(A/s>u\mid X=x)\) and
\(I_s(x,u)=\Prob(W/s\le u\mid X=x)\), using regular conditional laws.
We suppress \(x\) when treating these as functions of type, and let
\(K\) act on that variable. Introduce
\begin{align}
 U_s(x,u)&=\E\int_0^{(A-su)_+}g(x+X+z)\dd z,\label{eq:upper}\\
 L_s(x,u)&=\frac{b-1}{G(x)}
             \E\int_0^{(W+\lambda-su)_+}g(x+X-z)\dd z.\label{eq:lower}
\end{align}
The first is the mean number of high points crossing downwards relative
to score \(x-su\). The second is the expected number of low points
crossing upwards relative to \(x+su\), zero for \(b=1\).

\begin{lemma}\label{lem:rates}
On compact \(u\)-intervals the integrals of \(U_s,L_s\) against \(\pi\)
are \(O(s)\). Suppose along a sequence tending to zero the laws of
\((X,A/s)\) and \((X,W/s)\) converge under \(\mu\) to the same
product law \(\mu\otimes\law(V)\). If
\(R(u)=\E(V-u)_+\), then for each \(u_s\to u\), in \(L^1(\pi)\),
\begin{equation}\label{eq:rates}
 \frac{U_s(\cdot,u_s)}s\longrightarrow r R(u),\qquad
 \frac{L_s(\cdot,u_s)}s\longrightarrow\frac{(b-1)r}{G}R(u).
\end{equation}
Under this same hypothesis, with \(V'\) independent of \(V\),
\begin{equation}\label{eq:rateq}
 \frac q s\longrightarrow\Zc\,\E(V+V')_+ .
\end{equation}
\end{lemma}
\begin{proof}
Both \(\pi\) and, when \(b\ge2\), \(\pi(\dd x)/G(x)\) have bounded
densities with stretched exponential decay by Lemma~\ref{lem:base}.
For the second measure the density simplifies to
\(\Zc^{-1} e^{-G(x)}G(x)^{b-2}r(x)^2/(b-1)!\).
For either of these measures \(\nu\), the map
\[
 t\longmapsto g(\,\cdot+t)\quad\hbox{in }L^1(\nu)
\]
is continuous. On bounded intervals this follows from local \(L^1\)
translation continuity, and the tails are uniform for \(t\) in
compact sets by the density bound. The norm is bounded by
\eqref{eq:kernelbound}.

Divide \eqref{eq:upper} by \(s\) and change variables \(z=sv\).
For \(u_s\) bounded, the \(L^1(\pi)\) norm of the random integrand
after integration in \(v\) is bounded by
\[
 C(1+A_+/s)(1+|X|+A_+)^{(d-1)_+}.
\]
This is uniformly integrable by \eqref{eq:mumom}, the unscaled moment
bounds and Hölder. The same holds for \eqref{eq:lower} with \(W\)
under \(\pi/G\), using \(\lambda/s=\tau\to0\).
These estimates prove the first assertion. For convergence, truncate
the type and the scaled positive part to a compact set. On it, the
translated kernels converge uniformly in \(L^1(\nu)\) to the
unshifted ones, and the integrated expressions converge to continuous
\(L^1(\nu)\)-valued functions of the type and scaled mark.
Their expectations converge in that norm by weak convergence, for
example by coupling the two real coordinates to converge almost
surely. Removing the truncations proves \eqref{eq:rates}. Only positive
parts need truncation in the mark, because the integrals vanish below
a fixed negative level.

For \eqref{eq:rateq}, discard first the part of the integral in
\eqref{eq:q} where \(z>sM\), after division by \(s\).
It is bounded in expectation by twice
\[
 \E\left[\ind_{\{A_+>sM/2\}}\,\frac1s
                  \int_0^{2A_+} r(X+z)\dd z\right],
\]
by assigning the larger of the two positive parts and bounding the
upper limit by twice that part before averaging the other type.
This goes to zero uniformly as \(M\to\infty\), by
\eqref{eq:kernelbound} for \(\mu\) and the preceding uniform
integrability. On \(0\le z/s\le M\) replace \(g(X+X'+z)\) by
\(g(X+X')\) in mean absolute error \(o(1)\), since \(X+X'\) has a
bounded density with stretched exponential decay. The remaining
expectation is
\[
 \E\left[g(X+X')\min\{M,((A+A')/s)_+\}\right].
\]
Approximate \(g\) in \(L^1\) of the fixed sum law by bounded continuous
functions. Joint convergence of the independent copies now gives the
claimed limit after \(M\to\infty\).
\end{proof}

Define the probabilities that the distinguished point is above the
respective test levels by
\[
 T_s(u)=1-K I_s(u-\tau),\qquad B_s(u)=1-KF_s(u).
\]
The first uses a strict comparison and the second a weak one.
The upper and lower competitor scores have no atoms at a fixed level
conditional on \(X=x\), by their gap densities.
To see the difference in tie conventions, the event in \(F_s\)
is \(Y>x+su\) and that in \(I_s\) is \(Z\ge x-su\). At each test
level count upper crossings by \(N_+\), lower crossings by \(N_-\),
and failure of the distinguished child by \(D_0\in\{0,1\}\).
The number of failing candidates is
\(b-1-N_-+D_0+N_+\). Thus the test passes exactly when
\(D_0+N_+\le N_-\). This yields
\begin{align}
 F_s(u)&=T_s(u)+L_s(u)(1-T_s(u))-U_s(-u)T_s(u)+E_s(u),\label{eq:Fs}\\
 I_s(u)&=B_s(u)+L_s(-u)(1-B_s(u))-U_s(u)B_s(u)+E'_s(u).
 \label{eq:Is}
\end{align}
In each line \(T,L,U\) denote the corresponding distinguished
success probability, lower crossing mean and upper crossing mean.
The two crossing counts, independent of each other and of the
distinguished point, are binomial with \(b-1\) trials and mean \(L\),
and Poisson of mean \(U\), respectively. Use zero for the first
count if \(b=1\). For \(b=1,2\) the exact probability is
\[
 e^{-U}\{T+(1-T)L+TLU\}.
\]
In general, if \(L+U\le1\), the probability of two or more crossings
is at most \((L+U)^2/2\) by the second factorial moment. The
probabilities of exactly one lower and no upper crossing, and of
exactly one upper and no lower crossing, are \(L\) and \(U\) up to
\(O((L+U)^2)\) by that same moment. With no crossings the
distinguished point decides the test. One lower crossing saves a
failure and one upper crossing spoils a success. Thus in all degrees
the absolute error in the linear expansion is at most
\(C(L+U)\min(1,L+U)\), using the trivial bound for \(L+U>1\).

\begin{lemma}\label{lem:ident}
For any sequence \(\lambda\downarrow0\) one can pass to a subsequence
on which \(\lambda/s^2\to c\in[0,1]\) and the product limits of
Lemma~\ref{lem:rates} hold. The limit has \(\E V_+^{5/2}<\infty\).
Writing \(H(u)=\Prob(V>u)\), one has in distributions on \(\R\)
\begin{equation}\label{eq:H}
 cH'(u)=\beta\{(1-H(u))R(u)-H(u)R(-u)\}.
\end{equation}
\end{lemma}
\begin{proof}
Take a weakly converging subsequence of the joint law of
\((X,A/s,W/s)\) under \(\mu\) using Lemma~\ref{lem:mom}, and take a
limit of \(\lambda/s^2\). Initially the two limit marks can depend
on the type. At a common continuity level \(u\) of their marginal
laws, \(F_s(\cdot,u_s), I_s(\cdot,u_s)\) converge weak-star in
\(L^\infty(\mu)\) to the respective conditional probabilities
\(F(\cdot,u),I(\cdot,u)\) for any \(u_s\to u\).
Indeed the convergence follows first against bounded continuous
type functions and then against \(L^1(\mu)\) by approximation, as the
type law is fixed. Hence applying \(K\) gives pointwise convergence
by \eqref{eq:kernel}. The \(O(s)\) integral estimates and
\eqref{eq:Fs}--\eqref{eq:Is} show
\[
 F=1-KI,\qquad I=1-KF .
\]
The same weak-star convergence holds with \(\pi\) in place of
\(\mu\), since the measures are equivalent. We have \(F=K^2F\).
The kernel \(K^2(x,\cdot)\) has positive density relative to \(\mu\)
almost everywhere, since two types have a common interval of
admissible intermediate types. Stationarity gives
\(\int\pi(\dd x)K^2(x,\dd y)(F(x,u)-F(y,u))^2=0\).
Thus \(F\) is constant in type and \(I=1-F\). Taking a countable
dense collection of continuity levels proves the two product limits
with a common mark law. The same product convergence holds under
\(\pi\) by approximation of its density in \(L^1(\mu)\), so
\eqref{eq:pimom} gives the moment assertion.

Now \eqref{eq:rates} makes the errors in
\eqref{eq:Fs}--\eqref{eq:Is} \(o(s)\) in \(L^1(\pi)\), since
\((L+U)/s\) is uniformly integrable and \(L+U\to0\) in probability.
This is valid also at shifted levels converging to a finite limit.
Write \(\bar F_s(u)=\int F_s(x,u)\pi(\dd x)\).
Subtract the second expansion at \(u-\tau\) from the first at \(u\)
after removing their respective leading terms. By stationarity the
result integrated against \(\pi\) on the left is exactly
\[
 \bar F_s(u)-\bar F_s(u-\tau).
\]
At every common continuity level, \(T_s(u)\to H(u)\) and
\(B_s(u-\tau)\to1-H(u)\) pointwise in type. After division by \(s\),
the right side therefore tends to
\[
 \int \left(r(x)+\frac{(b-1)r(x)}{G(x)}\right)\pi(\dd x)
     \big\{(1-H(u))R(u)-H(u)R(-u)\big\}.
\]
The divided differences are bounded uniformly on compact intervals
by the first assertion of Lemma~\ref{lem:rates} and the error bound.
Integrate against a smooth compactly supported test function
\(\phi\). The left side becomes
\[
 \frac{\tau}{s}\int\bar F_s(u)
        \frac{\phi(u)-\phi(u+\tau)}{\tau}\dd u
       \longrightarrow -c\int H(u)\phi'(u)\dd u .
\]
Dominated convergence on the right proves \eqref{eq:H}.
\end{proof}

\section{The cubic equivalent}\label{sec:cubic}

We first exclude \(c=0\), the case that an a priori cubic estimate
would have eliminated. Since \(R'(u)=-H(u)\) almost everywhere,
\eqref{eq:H} with \(c=0\) implies
\[
 \frac{\mathrm d}{\mathrm du}(R(u)R(-u))
   =-H(u)R(-u)+R(u)H(-u)=0
\]
provided \(H(-u)=1-H(u)\) where the product is positive.
Indeed, the equation at \(u\) and \(-u\) gives
\[
 H(u)=\frac{R(u)}{R(u)+R(-u)},\qquad
 H(-u)=\frac{R(-u)}{R(u)+R(-u)}
\]
almost everywhere that the denominator is positive. At the remaining
points both terms in the product derivative vanish as well.
The product is locally absolutely continuous and hence constant.
But \(R(u)=O(u^{-3/2})\) for positive \(u\to\infty\) and
\(R(-u)\le u+R(0)\). Thus \(R(0)=0\), so \(V\le0\) almost surely.
Equation~\eqref{eq:rateq} now gives \(q/s\to0\), whereas
\(q/s=1-\sqrt{\lambda/s^2}\to1\). This contradiction proves \(c>0\).

The distributional equation now gives a locally absolutely continuous
version of \(H\), which coincides everywhere with the right-continuous
survival function. Its right side is continuous, so \(H\) is \(C^1\).
Put \(t=\sqrt{c/\beta}\). For \(v\ge0\) set
\[
 P(v)=R(tv)/t,\quad Q(v)=R(-tv)/t,\quad
 h(v)=H(tv),\quad k(v)=H(-tv).
\]
These functions solve \eqref{eq:ode}, with \(P(0)=Q(0)\),
\(h(0)=k(0)\). Differentiation gives \((hk-PQ)'=0\).
The same product decay as above and \(h(\infty)=0\) imply \(hk=PQ\),
so all four initial values agree. If \(P\) vanished at a finite
point, \(h\) would vanish there by continuity and the tail integral.
The equations preserve \(P=h=0\) in both directions, forcing zero
initial values for every coordinate and contradicting \(k(\infty)=1\).
Hence \(Q\ge P>0\) and \(h,k>0\).

For clarity we give the selection argument common to
\cite[\S13.3]{DA} and \cite[\S10.3]{KenA}.
For any positive solution of \eqref{eq:ode} starting with equal data,
\(hk=PQ\). With \(z=k/Q\) the system reduces to
\begin{equation}\label{eq:coop}
 P'=-P/z,\qquad Q'=zQ,\qquad
 z'=z(P+Q)-1-z^2,\qquad (P,Q,z)(0)=(b_0,b_0,1).
\end{equation}
All off-diagonal derivatives are nonnegative throughout the positive
region. The solution is ordered coordinatewise by \(b_0\) there.
For instance, subtract two solutions and use the Jacobian averaged
on the segment between them. On any compact common interval, adding
a fixed multiple of the identity makes its entries nonnegative,
corresponding to multiplication of the difference by an exponential.
Iteration of the linear integral equation preserves its initial order.
Thus if \(b_2>b_1\), the ratio \(Q_2/Q_1\) remains at least
\(b_2/b_1>1\), since its logarithmic derivative is \(z_2-z_1\).
This contradicts \(Q_i(v)/v\to1\) for two admissible solutions.
The solution is unique, and \(0<J<\infty\) since \(PQ=hk\le h=-P'\).

For independent copies \(V,V'\), the length of the interval
\((-V',V)\), counted as zero when empty, gives
\[
 \E(V+V')_+=\int_{\R} H(u)H(-u)\dd u
           =2\sqrt{c/\beta}\,J .
\]
Equations~\eqref{eq:rateq} and \(\lambda/s^2\to c\) imply
\begin{equation}\label{eq:slope}
 \frac{q}{2\sqrt\lambda}\longrightarrow D_*=\frac{\Zc J}{\sqrt\beta}.
\end{equation}
Every subsequence has a further subsequence with this same limit.
The conclusion holds for any selection of the coupled laws constructed
above.

The convex function \(\gain\) is \(b/2\)-Lipschitz. At its
differentiability points the derivative is \(q/2\) by \eqref{eq:dual}.
Integration of \eqref{eq:slope} gives
\(\gain(\lambda)\sim(2D_*/3)\lambda^{3/2}\).
By convexity, continuity and monotonicity of \(\excess_{b,d}\),
for \(0<\delta<b/2\) there is a supporting line of nonnegative slope.
Consequently
\[
 \excess_{b,d}(\delta)=\sup_{\lambda\ge0}\{\lambda\delta-\gain(\lambda)\}.
\]
For any sufficiently small \(\lambda_0>0\), slopes
\(\lambda\ge\lambda_0\) do not improve on zero once
\(\delta<\gain(\lambda_0)/\lambda_0\). On the remaining interval
bound \(\gain\) between \((2/3)(D_*\pm\eps)\lambda^{3/2}\).
For small \(\delta\) the two comparison maxima occur at
\(\lambda=(\delta/(D_*\pm\eps))^2\), with values
\(\delta^3/(3(D_*\pm\eps)^2)\).
Letting \(\eps\downarrow0\) proves \eqref{eq:constant}.

\section{Optimal factors for all quotas}\label{sec:prices}

We prove the uniqueness, differentiability and stability assertions
of Theorem~\ref{thm:shape}. For \(b=1,d=1\) these correspond to
\cite[Theorem~18.1 and Corollaries~18.2--18.3]{KenE}.
We include price zero, with \(Y=Z=X\), and price infinity, which
forbids all reference edges. In \eqref{eq:triple} the latter means
\[
 T(D)=\ord_b\{\xi_i-Y_i:i\notin D\}.
\]
This convention never removes more than \(b\) candidates.

\begin{proposition}\label{prop:field}
At each price in \([0,\infty]\) the recursion \eqref{eq:triple} has
a unique real-valued fixed law with \(Z\le Y\). For every positive
price, including infinity, the order is automatic. At price zero
the other real-valued fixed laws are exactly \(Y=X-c,\ Z=X+c\)
with constant \(c>0\). For the ordered solution, in its recursive tree
process the messages are measurable functions of the lengths. The
corresponding factor is the unique invariant fractional minimizer
of the charged cost, with the indicated prohibition at infinity.
The laws vary weakly continuously with price.
\end{proposition}

\begin{proof}
\smallskip
\noindent\emph{The order of the two messages.}
It is useful here to consider even laws for which the order was
not imposed. The original \(X\)-marginal is fixed by
Lemma~\ref{lem:unique}. The conditional kernel \(K\) of the
distinguished child and its stationary measure \(\pi\) depend only
on this marginal. At finite price put \(D_0=(Z-Y)_+\).
The two statistics in \eqref{eq:triple} differ at just one entry.
An order statistic is nondecreasing and 1-Lipschitz in that entry.
Consequently
\[
 D_0\le(D_{0,j}-\lambda)_+ .
\]
Under the type tilt \(\pi\), \(D_0\) and \(D_{0,j}\) have the
same law. Apply a bounded strictly increasing function to this
inequality and take expectations. For \(\lambda>0\) it forces
\(D_0=0\). At infinity the order follows by deleting one more entry.
At zero it gives \(D_0=D_{0,j}\) almost surely. These conclusions
also hold without the tilt, by equivalence of the type measures.

Suppose now \(\lambda=0\) and \(\Prob(D_0>0)>0\). Put \(A=Y-X\)
and \(a_*=\operatorname{ess\,sup} A\). On \(D_{0,j}>0\), equality
in the Lipschitz bound forces
\begin{equation}\label{eq:wrongorder}
 Z=X-A_j,\qquad Y=X-A_j-D_{0,j}.
\end{equation}
Indeed as the entry varies, the order statistic is that entry
clipped between the other scores of ranks \(b-1,b\), with lower
endpoint \(-\infty\) for \(b=1\). An interval of positive length
keeps its full length only inside this clipping interval.

We claim \(A=a_*\) almost surely on \(D_0>0\). Otherwise for
some \(a\in\R,\epsilon>0\) there are bounded sets of child marks
of positive probability with \(D_0>0,A\le a\) and with
\(A>a+\epsilon\), respectively. Conditional on a sufficiently
large parent type \(X=x\), the rank-\(b\) child can have marks in
the first set, and at least \(b\) upper points can have marks in
the second set and gaps less than \(\epsilon/2\). This event has
positive probability by \eqref{eq:kernel} and the upper Poisson
intensity. All these upper scores are below \(x-A_j\), contradicting
\eqref{eq:wrongorder}. In particular \(a_*\) is finite. Whenever
\(D_0>0\), both \(A\) and \(A_j\) therefore equal \(a_*\), and
\eqref{eq:wrongorder} gives \(D_0=-2a_*>0\).
If \(D_{0,j}=0\), the distinguished charged score is at least
\(X-A_j\ge X-a_*\), and every upper score is also at least
\(X-a_*\). With only \(b-1\) lower points this would give
\(A\ge-a_*>a_*\), a contradiction. Thus \(D_0>0\) almost surely.
Writing \(c=-a_*\), we obtain \(Y=X-c,\ Z=X+c\).
Conversely these laws solve the zero-price recursion for every
\(c>0\). Indeed the first \(b\) scores move down by \(c\) in the \(Y\)
list, the others up by \(c\), and in the \(Z\) list just the first
\(b-1\) move down. This classifies the extra solutions.
We henceforth take \(Z\le Y\).

The same capped construction as in Lemma~\ref{lem:triple} works at
infinity, since it only uses the bound on the number of altered scores.
For any real-valued fixed law \(\E Y_+^d<\infty\), as otherwise
infinitely many unaltered scores would lie below every threshold.
For ordered laws Lemma~\ref{lem:tail} with \(M=\infty\) gives
the uniform tail bounds, and the \(X\)-law is fixed by
Lemma~\ref{lem:unique}.

At infinity, on the allowed edges the effective omitted-edge message
is \(Y\), since deleting an allowed edge leaves the same \(b\)
forbidden neighbors. On this subgraph the ordinary recursion
\eqref{eq:directed} holds, and the comparison and integrability
arguments of Section~\ref{sec:penalty} apply verbatim. At every
price the allowed scores at the root are almost surely all distinct.
Indeed on a bounded length interval condition on the count and all
branch marks. For each pair of points a tie would require their
length difference to lie in a finite set, even allowing both possible
reference statuses for each. Take a countable union of intervals.

\smallskip
\noindent\emph{Support for insertion.}
At any positive price, including infinity,
\begin{equation}\label{eq:support}
 \Prob(1<X<2,\ Y-X>a)>0\qquad\text{for every real }a .
\end{equation}
At infinity, condition on \(X=x\in(1,2)\) and exclude all upper
points with \(\xi_i-Y_i\le x+a\). The excluded intensity is finite
by the moment bound and the remaining scores are all above the test
level. For \(0<\lambda<\infty\) start with any sufficiently negative
\(a\) for which \eqref{eq:support} holds, and set \(\eta=\lambda/2\).
Condition on \(X=x\in(1,2)\). With positive probability the
distinguished child has \(1<X_j<2\), \(A_j>a\), by
\eqref{eq:kernel}. For \(b\ge2\) also require at least \(b-1\) upper
points with \(1<X_i<2\), \(A_i>a\) and gap less than \(\eta\).
These events are conditionally independent and the latter set has
positive intensity. Thus the \(Z\) update has
at least \(b\) candidates below \(x-a+\eta\), so \(W>a-\eta\).
Apply the conditional description once more at the next parent,
requiring \(1<X_j<2\), \(W_j>a-\eta\), and excluding all upper
points of new score at most \(x+a+\eta\). The latter condition has
positive probability by the finite intensity bound. The distinguished
charged score is \(x+\lambda+W_j>x+a+\eta\). At most \(b-1\) lower
points remain, proving \eqref{eq:support} with \(a+\eta\). Induction
gives the assertion.

\smallskip
\noindent\emph{Uniqueness of the factor.}
Write \(j_*\) for the neighbor of charged rank \(b+1\) at \(o\).
Insert a branch with length \(w\) and marks \(X',Y',Z'\) such that
\begin{equation}\label{eq:insert}
 w-X'>X_{o\to j_*},\qquad \ell_o<w-Y'<h_o ,
\end{equation}
where the two ranks on the right use the charged scores. At positive
price this has positive intensity by \eqref{eq:support}, choosing
\(1<X'<2\) and \(Y'-X'\) sufficiently large. The first inequality
preserves the original omitted-edge message to \(j_*\), hence all
reference statuses on its side as well as those at the root. Indeed
\(X_{o\to j_*}\) is at least the old full \(b\)-th score. The inserted
edge is allowed and uncharged. Its new rank is \(b+1\), leaving the
effective message to \(j_*\) equal to \(\ell_o\). Since the original
statuses and this message are unchanged, the effective recursion
preserves every ranking on that side. Lemma~\ref{lem:insert} applies.

More explicitly, the projection of the constructed factor onto the
lengths is optimal, so it agrees almost surely with that factor by
the equality case just proved. Every invariant minimizer has the same
projection, and the projection is binary, hence each agrees with it.
At price zero this conclusion follows directly from
Lemma~\ref{lem:unique}. In particular the factor is a function of the
lengths even before uniqueness of the messages is known.

\smallskip
\noindent\emph{Recovery of the two messages.}
Consider two constructions with a common optimizing factor on the
length tree, allowing their prices to differ. On an ordinary rooted
half-tree, couple their inward processes independently conditional
on its lengths. The \(X\) fields agree. The resulting pairs on child
branches are independent copies of this coupled process, independent
of the child lengths at the parent. Indeed in each construction the
joint law of the inward child processes and their length trees is
a product. Its disintegration given the length trees is the product
of the conditional laws, and the parent update is deterministic.
Under the edge measure use two independent copies of this coupled
half-tree and integrate over the joining length. Each individual
construction then has its original edge law, so the two tests agree
almost everywhere.

On nonreference edges this equality gives
\begin{equation}\label{eq:recoverY}
 \max\{Y_1+Y_2,(X_1+X_2)_+\}
  =\max\{\widetilde Y_1+\widetilde Y_2,(X_1+X_2)_+\}
\end{equation}
for almost every pair of coupled halves. Suppose the first price is
positive. Restrict both halves to the event \(1<X<2,\ Y>m\)
for an integer \(m>3\). It has positive probability by
\eqref{eq:support}. The first sum exceeds the common floor, so the
two sums agree and the independent, identically distributed differences
are zero, as in Lemma~\ref{lem:unique}. Now for almost every unrestricted
first copy we can take the second copy in this event with \(m\)
arbitrarily large. The same equality gives \(Y=\widetilde Y\).

For two finite prices \(\lambda,\widetilde\lambda\), we next show
\begin{equation}\label{eq:recoverZ}
 \lambda-Z=\widetilde\lambda-\widetilde Z .
\end{equation}
This step accounts for the dependence of the \(Z\) update on the
old lower points for \(b\ge2\). If equality failed with positive
probability, take a bounded set of paired marks of positive probability
on which it fails. Condition on the parent type \(X=x\) in an interval
\((R,R+1)\) with \(R\) large. By \eqref{eq:kernel} the distinguished
child has positive probability of carrying this set of marks, since
\(x+X_j>0\) there. Its two charged scores would be
\[
   x+X_j+(\lambda-Z_j),\qquad
   x+X_j+(\widetilde\lambda-\widetilde Z_j).
\]
They are distinct and both within a fixed constant \(C\) of \(x\).
Require all \(b-1\) lower points to have lengths in \((0,1)\)
and paired marks from a bounded set of positive probability. For
all sufficiently large \(R\) their old scores are below \(x\) and
their two charged scores are below \(x-C\). This has positive
conditional probability by the lower-point law in
Section~\ref{sec:scale}. Independently exclude all upper points with either new score at most
\(x+C\), a set of finite intensity. With positive probability the
distinguished child now determines both parent \(Y\) values and these
differ, a contradiction. This proves \eqref{eq:recoverZ}.
The entire list for the \(Z\) update is now identical in the two
constructions, giving \(Z=\widetilde Z\), then
\(\lambda=\widetilde\lambda\). For two infinite prices equality
of the \(Y\)'s already determines both \(Z\)'s.

If both prices are zero, comparison with the solution \(Y=Z=X\)
on reference and nonreference edges gives, on \(X_1+X_2>0\),
\[
 X_1+X_2\le Z_1+Z_2\le Y_1+Y_2\le X_1+X_2.
\]
Using the unbounded positive support of \(X\) as in
Lemma~\ref{lem:unique} proves \(Y=Z=X\). At every fixed price,
applying the argument to two conditionally independent copies proves
measurability of the messages. Applying it to two laws gives their
equality.

\smallskip
\noindent\emph{Continuity.}
For prices tending to any limit in \([0,\infty]\), take a weakly
converging subsequence using the uniform tails. The fixed point
equations pass to the limit by truncation as in Lemma~\ref{lem:triple}.
In detail, the first \(2b\) raw scores \(\xi_i-Y_i\) are uniformly
tight, by the tail bounds and the Poisson formula. They bound the
output from above even after \(b\) charges. The original ranks
and all candidates below any fixed ceiling therefore come from a
bounded length interval with probability arbitrarily close to one,
uniformly in price. On that interval the number of candidates is
finite almost surely. In a coupling realizing convergence of their
marks the original ranks stabilize, and each charged score tends to
infinity when the limiting price is infinite. This gives the stated
continuity by uniqueness.
\end{proof}

\begin{proof}[Proof of the shape and stability assertions of
Theorem~\ref{thm:shape}]
The quantity \(q\) is continuous at all finite prices by
\eqref{eq:q}, since the integrated power difference is continuous
in the four inputs and the uniform tails give uniform integrability.
We have \(q(0)=0\) and \(q(\lambda)\to b\) as
\(\lambda\to\infty\), since
\(\lambda D-\excess_{b,d}(D)\le\gain(\lambda)\le\lambda q/2\).
By \eqref{eq:dual} the continuous selection \(q/2\) of subgradients
is the derivative of \(\gain\), with right derivative at zero.
If two different finite prices had the same derivative then either
optimizer would be optimal at both, by equality of the supporting
lines on the intervening interval. Proposition~\ref{prop:field} and
the recovery argument \eqref{eq:recoverY}--\eqref{eq:recoverZ} exclude
this. Thus \(q/2\) increases strictly from zero to \(D\).

At \(0<\delta<D\), the unique supporting slope of
\(\excess_{b,d}\) is the finite price with \(q/2=\delta\), by
convex duality. Its continuous strict increase proves the stated
differentiability and strict convexity, including strict convexity
on the closed interval by continuity. The factor at that price
realizes the constrained optimum. Any other constrained optimizer
would have to give the same charged minimum. The two endpoints
correspond to the reference and forbidden-edge problems. This proves
uniqueness at every quota.

For stability, work on the probability-one event of
Proposition~\ref{prop:transfer}. If the assertion fails,
take a subsequence with
the two competitors differing on at least a fixed positive multiple
of \(N\) edges, and pass to a further subsequence on which
\(\delta_n\to\delta\) and the jointly marked empirical laws
converge. Uniform convergence and continuity give limiting normalized
cost \(C(a)+\excess_{b,d}(\delta)\) for each. Both limiting markings
are feasible and optimal by the lower bound and projection in that
proposition. They coincide by uniqueness. This contradicts convergence
of the disagreement fractions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:inverse}]
We have proved the homeomorphism assertion, with
\(d_*(\lambda)=q(\lambda)/2\). Equation~\eqref{eq:slope} and
strict monotonicity give
\(\excess_{b,d}'(\delta)\sim\delta^2/D_*^2=3\kappa_{b,d}\delta^2\).
Here we detail the passage from finite optimizers to prices.
Set \(\eta_n=\|\excess_n-\excess_{b,d}\|_\infty\) and
\[
 G_n(\lambda)=\max_P \big(\lambda d_n(P)-e_n(P)\big)
      =\sup_{0\le x\le D}\{\lambda x-\excess_n(x)\}.
\]
The equality follows by testing each competitor at its own distance
and each quota at its optimizer. Thus
\(\sup_{\lambda\ge0}|G_n(\lambda)-\gain(\lambda)|\le\eta_n\).
For \(u\in\mathcal D_n(\lambda)\), \(0<t<\lambda\), it follows that
\[
 \frac{\gain(\lambda)-\gain(\lambda-t)-2\eta_n}{t}
 \le u\le
 \frac{\gain(\lambda+t)-\gain(\lambda)+2\eta_n}{t}.
\]
Take \(n\to\infty\) and then \(t\downarrow0\). At zero use the
upper bound and \(u\ge0\). The distances are ordered for distinct
prices, by adding their two optimality inequalities. A finite mesh
in the continuous increasing function \(d_*\), followed by
\(d_*(\lambda)\uparrow D\) and \(u\le D\), proves the uniform
assertion. This argument differentiates only the limiting gain.

For the inverse consider
\[
 B_n(x)=\sup_{\lambda\ge0}\{\lambda x-G_n(\lambda)\}.
\]
At \(0<x<D\) the supremum is attained since a disjoint competitor
exists. For positive \(\lambda\) the optimizing condition is precisely
\(x\in[\min\mathcal D_n(\lambda),\max\mathcal D_n(\lambda)]\),
by the one-sided derivatives of a finite maximum of affine functions.
At \(\lambda=0\) the same criterion holds since the reference itself
is a maximizer of distance zero there. Thus \(\Lambda_n(x)\) is a
nonempty compact interval and every member is a supporting slope of
\(B_n\) at \(x\). Uniform convergence of the distances and continuity
of the limiting inverse give the stated compact-interior convergence.
Also \(|B_n(x)-\excess_{b,d}(x)|\le\eta_n\) by the dual formula
in Section~\ref{sec:cubic}. At \(x=\delta_n\) bracket every slope
by the secants to \((1\pm\epsilon)x\), \(0<\epsilon<1\).
After division by \(x^2\) the errors in the secants are at most
\(2\eta_n/(\epsilon x^3)\). The limiting cubic secants are
\(\kappa_{b,d}(3\pm3\epsilon+\epsilon^2)\). Let
\(\epsilon\downarrow0\) to conclude.
\end{proof}

\subsection{Joint support at several prices}

We now couple the fields at different prices by using the same
length tree. A price is kept fixed when taking the tree limit.
The following result concerns arbitrarily many such prices at once.
At one price the support property \eqref{eq:support} was enough
for uniqueness. To see an edge disappear and return we have to
separate prices on the same branches.

\begin{proposition}\label{prop:support}
Let \(I\) be a finite nonempty set of distinct prices in
\((0,\infty]\). Write \(A_\alpha=Y_\alpha-X\) and
\(W_\alpha=X-Z_\alpha\) for the ordered fields of
Proposition~\ref{prop:field}. The joint support of
\[
                  (X,(A_\alpha,W_\alpha)_{\alpha\in I})
\]
is the entire closed set given by
\(A_\alpha+W_\alpha\ge0\) for each \(\alpha\in I\), with no
restriction on \(X\).
\end{proposition}
\begin{proof}
The inequalities follow from the order of the messages.
We show that arbitrary neighborhoods in this set have positive
probability. Write \(x\) for the parent type, \(j\) for its
distinguished child and \(z>0\) for the gap of an upper point.
In all score lists subtract \(x\). The distinguished scores for
the \(Y_\alpha,Z_\alpha\) updates are respectively
\[
             \alpha+W_{\alpha,j},\qquad -A_{\alpha,j}.
\]
At infinity the first is absent. An upper point \(i\) has the same
score \(z-A_{\alpha,i}\) for both updates. At each finite price
we may require the \(b-1\) lower points to be below any prescribed
finite level in both new lists. At infinity these lower points
are absent.

We record why the events used in the proof have positive probability.
The inward marks of an entire branch at the prices in \(I\) are
functions of that branch. Thus the conditioning in
Section~\ref{sec:scale} applies to this joint mark. We can restrict
\(x\) to any bounded open interval and then work conditionally for
almost every \(x\) in it. We can give the distinguished child any
positive-probability set of marks on which \(x+X_j>0\).
For the lower points use lengths in \((1,2)\) and marks with \(X_i\)
and every \(Z_{\alpha,i}\) arbitrarily large. Such marks have positive
probability by requiring no original or raw score below a sufficiently
large threshold in the child's own process. This is a finite union
of sets of finite intensity, and charges only raise or remove scores.
The conditional lower-point law therefore gives the required event.
For upper points we can prescribe any finite number of marks from
positive-probability events and gaps in open intervals with
\(x+X_i+z>0\). We can also exclude every other upper point scoring
below a prescribed finite level at any of the listed prices. The
excluded intensity is finite by the moments of the \(Y_\alpha\).
These are ordinary Poisson events. More explicitly, in a finite
intensity region containing the desired boxes and the excluded set,
require exactly the desired total count and use the conditional
independent point laws for one point in each box. The boxes can be
taken bounded, and need not be disjoint.

\smallskip
\noindent\emph{Large simultaneous shifts.}
First take \(x\) in \((1,2)\). If all upper points have sufficiently
high scores and all lower points sufficiently low scores at the
finite prices, the update there is
\[
       (A_\alpha,W_\alpha)=(\alpha+W_{\alpha,j},A_{\alpha,j}).
\]
Two consecutive such updates add \(\alpha\) to each coordinate.
Begin with \(X\in(1,2)\) on an event of positive probability where
all finite-price coordinates are bounded in absolute value by \(C\).
For every integer \(n\ge1\), applying these updates \(2n\) times gives
an event of positive probability on which
\begin{equation}\label{eq:shifts}
   |A_\alpha-n\alpha|\le C,\qquad
   |W_\alpha-n\alpha|\le C \quad(\alpha\in I,\ \alpha<\infty).
\end{equation}
Each level requires just finite cutoffs depending on the preceding
bounds. At the final level \(X\) can lie in any prescribed bounded
open subinterval of \((0,\infty)\). If \(\infty\in I\), we can
simultaneously make \(A_\infty\) exceed any specified constant by
excluding low upper points at that price on the final step.

\smallskip
\noindent\emph{Separating one price.}
For any \(\alpha_0\in I\) we can make \(A_{\alpha_0}\) exceed any
given bound and all other \(A_\alpha\) by any given margin, with
\(1<X<2\). For \(\alpha_0=\infty\) use the preceding construction
with \(n=1\). For finite \(\alpha_0\) use a distinguished child as
in \eqref{eq:shifts}, and \(b\) upper points whose marks also
satisfy \eqref{eq:shifts}, all these children with types in
\((1,2)\). Take the \(b\) gaps between \((2n+1)\alpha_0\) and
\((2n+1)\alpha_0+1\). Keep the lower points below and all other
upper points above the relevant finite-price scores. Then
\[
 A_\alpha=
 \min\{(n+1)\alpha,(2n+1)\alpha_0-n\alpha\}+O(C+1)
                  \qquad(\alpha\in I,\ \alpha<\infty).
\]
The value at \(\alpha_0\) tends to infinity and exceeds each other
finite-price value by at least \(n|\alpha-\alpha_0|-O(C+1)\).
At infinity, if present, require each of the \(b\) chosen upper
marks to have \(A_{\infty,i}>(2n+1)\alpha_0+1\). Thus
\(A_\infty<0\) at the parent. The number \(b\) of points matters
here because the entire original list of \(b\) low points has been
removed. This proves the separation claim.

\smallskip
\noindent\emph{Prescribing the upper thresholds.}
Fix real targets \(a_\alpha\) and any tolerance \(\epsilon>0\).
For arbitrary parent \(x\) in a bounded open interval, we can
require \(|A_\alpha-a_\alpha|<\epsilon\) simultaneously, with
all finite-price \(W_\alpha\) as large as desired.
Choose the distinguished child from \eqref{eq:shifts} with
sufficiently large positive type, so the charged distinguished
scores are high and the raw distinguished scores low, at all
finite prices. Choose the lower points below even these raw scores.
For each finite price insert one upper point giving a score
within \(\epsilon\) of its target and very high scores at the other
prices. For infinity use \(b\) such points if that price is present.
Indeed by the separation claim a child can have \(A_{\alpha,i}\)
arbitrarily large relative to all other coordinates and in absolute
value. Restrict it further to an interval of width less than
\(\epsilon/2\) of positive probability, with midpoint \(v\).
Take \(z\) within \(\epsilon/4\) of \(v+a_\alpha\). Then the
gap is positive and as large as needed, \(z-A_{\alpha,i}\) is
near \(a_\alpha\), and the other scores are high. Exclude all
remaining low upper points. At finite prices
the lowest upper point supplies \(A_\alpha\) and the distinguished
raw point supplies \(-W_\alpha\). At infinity the \(b\)-th upper
score supplies \(A_\infty\). This proves the assertion.

\smallskip
\noindent\emph{Prescribing both thresholds.}
Take targets \((a_\alpha,w_\alpha)\) with
\(a_\alpha\ge-w_\alpha\). By the preceding step choose the
distinguished child with \(A_{\alpha,j}\) close to \(w_\alpha\)
at every price and \(W_{\alpha,j}\) sufficiently large at the
finite prices. Its type can be taken arbitrarily large. Choose
one upper point with scores near \(a_\alpha\) at all prices at
once. For this, fix a large gap \(z_0\), prescribe the child's
\(A_\alpha\) near \(z_0-a_\alpha\) and take the gap near \(z_0\).
If infinity is present choose \(b-1\) additional upper points
with scores very low at infinity and very high at every finite
price, in the same way. At finite prices use the original \(b-1\)
lower points for the very low scores. Exclude other low upper points.
At every price we now have \(b-1\) low scores. The next score for
\(Y_\alpha\) is near \(a_\alpha\), and that for \(Z_\alpha\) is
near \(\min\{a_\alpha,-w_\alpha\}=-w_\alpha\).
Taking the tolerances arbitrarily small proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:patterns}]
Write \(a_x\) for the unique invariant optimizer at quota \(x\)
in this proof. The associated prices at the listed quotas are
distinct, by Theorem~\ref{thm:inverse}. For a given word the limit is
\begin{equation}\label{eq:patterns}
 \frac12\E\sum_{v\sim o}
  \ind_{\{\xi_{ov}\in I,\ (a_{\delta_i}(ov))_{i=0}^{k+1}=\sigma\}}.
\end{equation}
Indeed mark the finite graph with the entire tuple of solutions.
As in the stability proof all its limit markings are determined
by the same length tree, hence so is their joint law. A nonzero
word involves at least one selected edge, so the selected tail
bound in Proposition~\ref{prop:transfer} permits unbounded intervals.
Finite endpoints are null for the limiting edge measure and the
scaled and latent lengths agree asymptotically on bounded ranges.

For positivity use two independent half-trees and integrate the
joining length \(t\) over a small subinterval of \(I\). If
\(\sigma_0=0\), take \(X_1+X_2<t\). Inclusion at each other
price \(\alpha\) is equivalent to
\[
           X_1+X_2+A_{\alpha,1}+A_{\alpha,2}>t.
\]
The joint support permits either strict sign at every one of
these tests simultaneously. If \(\sigma_0=1\), choose
\(X_1+X_2>t\). Inclusion at a positive finite price requires
\[
           X_1+X_2-W_{\alpha,1}-W_{\alpha,2}>t+\alpha .
\]
Again all strict signs are possible, while the edge is forbidden
at infinity. All choices can be made with strict margins on open
sets of marks and lengths. This proves the positivity criterion.

The limiting metric is \(\mathfrak d(x,y)=
\tfrac12\E\sum_{v\sim o}|a_x(ov)-a_y(ov)|\).
The quotas are attained with equality, so \(\mathfrak d(0,x)=2x\).
For three distinct quotas, a word selecting the edge just at the
middle argument of the proposed triangle inequality has positive
frequency. Thus the triangle inequality is strict. Finally, if
\(x_i\to x\), every subsequential joint local limit of \(a_{x_i},a_x\)
on the tree selects the same optimizer twice, by the degree and
cost truncations of Section~\ref{sec:finite}, continuity of the
minimum and uniqueness. This gives \(\mathfrak d(x_i,x)\to0\),
hence continuity in both variables.
\end{proof}

\section{The cost of complete disagreement}\label{sec:far}

We prove \eqref{eq:far} with lower order terms. At large price a
reference edge survives only if the two messages on its sides have
a large sum. The behavior at \(d=1\) is distinct even in the power
of the logarithmic correction. Put
\[
 m=2b-2,\qquad \mu_*=\E Y_\infty,\qquad
 u_\lambda=D-q(\lambda)/2 ,
\]
where \(Y_\infty\) is the message at infinite price. In this section
\(m\) counts possible low scores at a vertex, independently of the
size of any finite graph.

\begin{theorem}\label{thm:retention}
For \(0<d\le1\), set
\[
 (\gamma,A)=
 \begin{cases}
 (m+1-d,\ \Gamma(1+d)/(d^d m!)),&0<d<1,\\[2pt]
 (2m+1,\ e^{-2\mu_*}/(2(2m+1)!)),&d=1 .
 \end{cases}
\]
Then \(u_\lambda\sim A(\lambda^d)^\gamma e^{-\lambda^d}\).
For \(d>1\) put
\[
 P(t)=\sum_{j=0}^{\lfloor d\rfloor}\binom{d}{j}t^{d-j}\E Y_\infty^j,
 \qquad \nu=2dm+d(3/2-d),\qquad
 B=\frac{\Gamma(1+d)d^{1-d}}{2(m!)^2}
                         \sqrt{\frac{\pi}{d(d-1)}}.
\]
In this range
\begin{equation}\label{eq:sharp}
                   u_{2t}\sim B t^\nu e^{-2P(t)}\qquad(t\to\infty).
\end{equation}
Writing \(L=\log(1/u)\), as \(u\downarrow0\) we have
\begin{align}
 \frac{\excess_{b,d}(D)-\excess_{b,d}(D-u)}{u}
 &=L^{1/d}+\frac{L^{1/d-1}}{d}
       \left(\gamma\log L+1+\log A+o(1)\right)
                         &&(0<d\le1),\label{eq:farsmall}\\
 &=2^{1-1/d}L^{1/d}-2\mu_*+o(1)
                         &&(d>1).\label{eq:farbig}
\end{align}
More precisely for \(d>1\) let \(t_L\) be the unique large solution
of \(2P(t_L)-\nu\log t_L-\log B=L\). Then
\begin{equation}\label{eq:inversesharp}
 \frac{\excess_{b,d}(D)-\excess_{b,d}(D-u)}{u}
       =2t_L+\frac{1}{d t_L^{d-1}}+o(t_L^{1-d}) .
\end{equation}
\end{theorem}

For example at \(d=2\) the polynomial in the exponent is
\(P(t)=(t+\mu_*)^2+\operatorname{Var}(Y_\infty)\).
For a tour this gives
\[
 u_{2t}\sim \frac{\sqrt{\pi/2}}8\,t^7
      \exp\{-2(t+\mu_*)^2-2\operatorname{Var}(Y_\infty)\}.
\]
Even the variance of the infinite-price message thus affects the
leading constant.

The retained edge count per vertex \(u_\lambda\) is half the
expected number of retained incident edges. The two independent
halves and the test on reference edges give
\begin{equation}\label{eq:retain}
 2u_\lambda=\E\left[\min\{X+X',Z+Z'-\lambda\}_+^d\right].
\end{equation}
Here \(Z,Z'\) have the law at price \(\lambda\). Put
\(G_\lambda(t)=\E(t+Y)_+^d\). The number of raw scores
\(\xi_i-Y_i\le t\) is Poisson with this mean. Only \(b-1\)
can be raised in the update for \(Z\), so
\begin{equation}\label{eq:rawupper}
 \Prob(Z>t)\le p_{m+1}(G_\lambda(t)).
\end{equation}
We always use the uniform tail bounds and convergence in
Proposition~\ref{prop:field}, in particular \(\E Y\to\mu_*\).

\subsection{A large message with the reference test preserved}

For \(t\to\infty\), \((t-\lambda)_+=o(t)\) and any
\(0\le r_t=o(t)\), we claim
\begin{equation}\label{eq:rawtail}
 \Prob(Z>t,\ X>r_t)\sim\Prob(Z>t)
     \sim \frac{G_\lambda(t)^m}{m!}e^{-G_\lambda(t)} .
\end{equation}
The mean is asymptotic to \(t^d\) uniformly in price by the moment
bounds. It suffices to condition on exactly \(m\) raw points below
the threshold and prove that the two tests pass with probability
tending to one under this conditioning.

The \(m\) marks are independent with their law weighted by
\((t+Y)_+^d/G_\lambda(t)\), hence uniformly tight. Conditional on
a mark, its length has law \((t+Y)_+ V^{1/d}\) for \(V\) uniform on
\([0,1]\). Thus these \(m\) lengths divided by \(t\), and also their
original scores divided by \(t\), converge jointly to the same
\(m\) independent variables \(V_i^{1/d}\). The remaining points
are an independent Poisson process. For any fixed
\(0<\epsilon<1\), its expected count with original score below
\((1-\epsilon)t\) is at most
\[
 \E\big[((1-\epsilon)t+X)_+^d
            \ind_{\{X-Y>\epsilon t\}}\big]=o(1).
\]
Indeed for such a point \(\xi-Y>t\) and
\(\xi-X<(1-\epsilon)t\). Consequently \(X>r_t\) with probability
tending to one. Also all \(b-1\) lowest original points are among
the \(m\) raw points with probability tending to one. For the latter
conclusion let \(\epsilon\downarrow0\) after taking the limit,
using \(m\ge b-1\). For \(b=1\) this requirement is empty.
Charging these points raises each of their scores above \(t\)
with probability tending to one, since their rescaled lengths
have positive limits in law, \(Z_i/t\to0\) in probability under
the weighted mark law and \(\lambda/t\ge1-o(1)\).
At most \(m-(b-1)=b-1\) low scores remain. This proves
\eqref{eq:rawtail} by \eqref{eq:rawupper}.

\subsection{Splitting the large sum at pseudo-dimension one}

Let \(d=1\). Then \(G_\lambda(t)=t+\mu_*+o(1)\) as both \(t\)
and \(\lambda\) tend to infinity. By \eqref{eq:rawupper},
\(\Prob(Z>t)\le C(1+t)^m e^{-t}\) for \(t\ge0\), uniformly.
The integral of \(\Prob(Z>t)\Prob(Z'>\lambda-t)\) over the real
line equals \(\E(Z+Z'-\lambda)_+\). The parts outside
\([0,\lambda]\) contribute \(O((1+\lambda)^m e^{-\lambda})\).
Inside, set \(t=\lambda z\). Equation~\eqref{eq:rawtail} for
\(0<z<1\) and dominated convergence give
\[
 \E(Z+Z'-\lambda)_+
 \sim \frac{e^{-\lambda-2\mu_*}\lambda^{2m+1}}{(m!)^2}
        \int_0^1 z^m(1-z)^m\dd z
 =\frac{e^{-\lambda-2\mu_*}\lambda^{2m+1}}{(2m+1)!}.
\]
To include the other test in \eqref{eq:retain}, fix \(R>0\).
Restrict the integral to \(t\in[0,\lambda]\) with
\(t<Z\le t+R,\ X>R\) and
\(\lambda-t<Z'\le\lambda-t+R,\ X'>R\).
For each realization the retained length of integration is at most
the minimum in \eqref{eq:retain} taken with positive part, since on
these events \(Z+Z'-\lambda\le2R<X+X'\).
The same calculation using \eqref{eq:rawtail} at both ends of
each short interval gives the same equivalent multiplied by
\((1-e^{-R})^2\). Let \(R\to\infty\) to obtain the assertion
for \(u_\lambda\).

\subsection{One large summand below pseudo-dimension one}

Now \(G_\lambda(t)=t^d+o(1)\) uniformly as \(t\to\infty\).
For \(|Y|\le t/2\) the difference is bounded in mean by
\(C t^{d-1}\E|Y|\), and the tail is negligible. Put
\[
 H=\lambda^{1-d}/d,\qquad
 B(x)=x^{dm}e^{-x^d}/m!,\qquad x=\lambda+Hv .
\]
For every fixed \(v\ge0\) we claim
\begin{equation}\label{eq:bigjump}
 \Prob(Z+Z'>x,\ X+X'>Hv)\sim 2 B(\lambda)e^{-v}.
\end{equation}
For a lower bound restrict \(|Z'|+|X'|\le R\) and require
\(Z>x+R,\ X>Hv+R\), or interchange the halves.
These two events are disjoint for large \(\lambda\).
Equation~\eqref{eq:rawtail} applies since \(H=o(\lambda)\)
and \((x\pm R)^d=\lambda^d+v+o(1)\). Letting \(R\to\infty\)
gives the lower bound. For the upper bound, on
\(\min(Z,Z')\le R\) use \(2\Prob(Z>x-R)\).

Here are details controlling the contribution with both summands
large. For \(y\ge0\) use
\(\Prob(Z>y)\le C(1+y)^{dm}e^{-y^d}\), by
\eqref{eq:rawupper}. If the smaller summand is in
\([j,j+1)\) with \(R\le j\le x/2\) and \(R\) a positive integer,
the larger must exceed \(x-j-1\). Use
\[
 j^d+(x-j)^d-x^d\ge(2-2^d)j^d
\]
by monotonicity in \(x\ge2j\), and
\((x-j)^d-(x-j-1)^d\le1\) for \(x\ge2\).
The probability of the union of these cases is at most
\[
 C B(x)\sum_{j\ge R}(1+j)^{dm}e^{-(2-2^d)j^d}.
\]
The event that both exceed \(x/2\) has probability
\(O((1+x)^{2dm}e^{-2^{1-d}x^d})=o(B(x))\).
This proves \eqref{eq:bigjump}. The same bounds with \(R=1\)
give \(\Prob(Z+Z'>x)\le C B(x)\) uniformly for \(x\ge2\)
and every price. For \(\lambda\ge2,\ v\ge1\),
\(B(\lambda+Hv)/B(\lambda)\le C(1+v)^{dm}e^{-c v^d}\),
by considering \(Hv\le\lambda\) and \(Hv>\lambda\) separately.
The ratio is bounded for \(0\le v\le1\). Integrating
\eqref{eq:bigjump} against \(d H^d v^{d-1}\dd v\) is therefore
justified by dominated convergence. Equation~\eqref{eq:retain}
gives \(u_\lambda\sim B(\lambda)H^d\Gamma(1+d)\), as asserted.

\subsection{The conditional recursion at high price}

For the rest of this section let \(d>1\). To find the probability
of a retained edge to relative error \(o(1)\), we need an additive
error \(o(1)\) in \(G_\lambda(t)\) at \(t\) of order \(\lambda\).
Weak convergence of the messages alone would leave an error
\(o(t^{d-1})\). We first give a quantitative comparison with the
infinite-price equation.

\begin{lemma}\label{lem:resolvent}
Let \(F_\lambda(x,y)=\Prob(Y_\lambda>y\mid X=x)\) and
\(\omega(\dd x\dd y)=\mu(\dd x)\dd y\).
For every fixed \(k\ge0\) there are \(c,C>0\) such that
\begin{equation}\label{eq:conditionalrate}
 \int (1+|y|)^k|F_\lambda-F_\infty|\dd\omega
                   \le C e^{-c\lambda^d}.
\end{equation}
\end{lemma}
\begin{proof}
In the update for \(Y_\lambda\) keep only the upper points,
with their finite-price child marks. Write \(\overline Y_\lambda\)
for this larger output. Given \(X=x\), its survival at \(y\) is
\(p_b(H_\lambda(x,y))\) where
\[
 H_\lambda(x,y)=
 \E\Big[\big((y+Y_\lambda)_+^d-(x+X)_+^d\big)_+\Big].
\]
Indeed an upper point has length above \(x+X_i\). The mean
counts the upper points with length at most \(y+Y_{\lambda,i}\).
At infinity this is the actual recursion. Define
\[
 D_\lambda(x,y)=p_b(H_\lambda(x,y))-F_\lambda(x,y)\ge0 .
\]
The tail bound for the upper-only output is uniform, since it lies
between the \(b\)-th and \(2b\)-th raw scores. If the outputs differ
and \(\overline Y_\lambda\le \lambda/2\), there must be a point with
\(\xi_i+\lambda-Z_{\lambda,i}\le\lambda/2\). Its expected count, even
without any rank restriction, is
\(\E(Z_\lambda-\lambda/2)_+^d\le C e^{-c\lambda^d}\).
It follows that \(\Prob(\overline Y_\lambda\ne Y_\lambda)\)
satisfies the same bound. Thus
\begin{equation}\label{eq:smallsource}
 \int (1+|y|)^k D_\lambda\dd\omega
          \le C_k e^{-c_k\lambda^d}
\end{equation}
by integrating between the two outputs and using Cauchy--Schwarz.

Use the symmetric kernel on pairs of types and thresholds
\[
 K((x,y),(z,w))=g(y+w)\ind_{\{y+w>x+z\}},
 \qquad Kf(x,y)=\int K((x,y),(z,w)) f(z,w)\,\omega(\dd z\dd w).
\]
Here \(g\) vanishes for nonpositive arguments. Integrating the
conditional survival over the possible lengths, with \(w\) equal
to length minus \(y\), gives \(H_\lambda=K F_\lambda\).
Write \(e=F_\lambda-F_\infty\) in this proof and put
\[
 a_\lambda=\int_0^1
  \psi_b\big((1-s)H_\infty+sH_\lambda\big)\dd s,\qquad
 T_\lambda=\sqrt{a_\lambda}\,K\sqrt{a_\lambda}.
\]
In particular \(a_\infty=\psi_b(H_\infty)\). Subtraction gives
\[
 e=-a_\lambda K e-D_\lambda,\qquad
 (I+T_\lambda)v=-\sqrt{a_\lambda}\,K D_\lambda,\qquad
 v=\sqrt{a_\lambda}\,K e .
\]

We give the integrability details for \(L^2(\omega)\).
All \(a_\lambda\) are at most one. For \(y\) positive and large,
\(x\le y/2\), we have \(H_\lambda\ge c y^d\), by restricting to
\(|X|+|Y_\lambda|\le y/8\). Thus a common bound \(a^+\le1\)
for all \(a_\lambda\) can be chosen with
\[
              \int a^+(x,y)\mu(\dd x)\le C e^{-c y^d}
                                      \quad(y\ge0),
\]
using also the positive tail of \(X\). Since \(g\) has polynomial
growth and \(y+w>0\) wherever the kernel is positive,
\(\sqrt{a^+}\,K\sqrt{a^+}\) is Hilbert--Schmidt. Indeed if one
threshold is negative, its absolute value is bounded by the positive
one. Proposition~\ref{prop:field} and uniform moments give
\(H_\lambda\to H_\infty\) pointwise. Dominated convergence now gives
\(T_\lambda\to T_\infty\) in Hilbert--Schmidt norm.

For \(y\ge0\), \(|K e(x,y)|\le C(1+y)^{d-1}\), since
\(\int |e(z,w)|\mu(\dd z)\le C e^{-c|w|^d}\) by the two marginal
tail bounds. For \(y<0\) the restriction \(w>|y|\) gives instead
\(C e^{-c'|y|^d}\). These estimates show \(v\in L^2(\omega)\).
They hold also with \(D_\lambda\) in place of \(|e|\) and an extra
factor \(C e^{-c''\lambda^d}\). In fact the integral in \(z\) of
\(D_\lambda(z,w)\) is bounded by both \(C e^{-c|w|^d}\) and
the probability that the two outputs differ. Take the geometric
mean of these bounds. In particular the right side of the equation
for \(v\) is exponentially small in \(L^2(\omega)\).

We show that \(-1\) is absent from the spectrum of \(T_\infty\).
Put \(R=\partial_y H_\infty\). Differentiating the expectation,
\[
 R(x,y)=\E\big[g(y+Y_\infty)\ind_{\{y+Y_\infty>x+X\}}\big]
 \quad\text{for a.e. }(x,y).
\]
This differentiation and local absolute continuity follow by
integration in \(y\) and the moment bounds. The support in
Proposition~\ref{prop:support} implies \(R,H_\infty>0\) almost
everywhere. The conditional density of \(Y_\infty\) is
\(a_\infty R\), by its survival formula. Substitution gives
\(R=K(a_\infty R)\). Hence \(h=\sqrt{a_\infty}R>0\) satisfies
\(T_\infty h=h\). It belongs to \(L^2(\omega)\), by the same
positive and negative threshold bounds as for \(Ke\), now using
the law of \(Y_\infty\) directly.

If \(T_\infty f=-f\) for real \(f\), the integral
\[
 \frac12\iint T_\infty(s,t)h(s)h(t)
       \left(\frac{f(s)}{h(s)}+\frac{f(t)}{h(t)}\right)^2
                        \dd\omega(s)\dd\omega(t)
      =\|f\|_2^2+\langle f,T_\infty f\rangle
\]
vanishes, writing \(T_\infty(s,t)\) for the kernel. Almost every
pair of points has a common set of neighbors of positive measure.
Indeed one can use \(0<z<1\) and \(w\) sufficiently large in the
formula for \(K\). By Fubini the two values of \(f/h\) must agree
for almost every pair, as both are negatives of the value at an
intermediate point. Thus \(f/h\) is constant, and that constant
is zero. Compact self-adjointness proves invertibility of
\(I+T_\infty\). Norm convergence gives uniformly bounded inverses
of \(I+T_\lambda\) for large \(\lambda\).

We obtain \(\|v\|_2\le C e^{-c\lambda^d}\).
On \(|y|\le\lambda\) use \(e=-\sqrt{a_\lambda}v-D_\lambda\),
Cauchy--Schwarz and \eqref{eq:smallsource}. Outside this interval
use the two marginal tails directly. This proves
\eqref{eq:conditionalrate}.
\end{proof}

\subsection{Two comparable summands above pseudo-dimension one}

Let \(t=\lambda/2\) and use \(P\) from Theorem~\ref{thm:retention}.
Uniformly for \(t/2\le s\le3t/2\),
\begin{equation}\label{eq:preciseG}
                     G_\lambda(s)=P(s)+o(1).
\end{equation}
Indeed replacing \(Y_\lambda\) by \(Y_\infty\) has error at most
\(C(1+s)^{d-1}e^{-c\lambda^d}\) by
Lemma~\ref{lem:resolvent} and the derivative bound on the positive
power. Expand \((s+Y_\infty)^d\) through order \(\lfloor d\rfloor\)
on \(|Y_\infty|\le s/2\). The expected error is
\(O(s^{d-\lfloor d\rfloor-1})\), and the omitted tails are
exponentially small. In particular, by \eqref{eq:rawtail},
\[
 \Prob(Z>s,\ X>1)\sim\Prob(Z>s)\sim H(s),
 \qquad H(s)=\frac{P(s)^m}{m!}\exp\{-P(s)\}
\]
uniformly on the same interval. Uniformity follows by applying
the estimates along arbitrary sequences in that interval.

Write \(a=t/2,\ c=3t/2\). The contribution to \eqref{eq:retain}
from \(Z>c\) or \(Z'>c\) is at most
\(\exp\{-(2+\epsilon)t^d\}\) for some \(\epsilon>0\) and large
\(t\). To see this replace both variables by their positive parts.
Above \(4t\) integrate the uniform bound
\(\Prob(Z>s)\le\exp\{-(1+o(1))s^d\}\) from \eqref{eq:rawupper},
using independence and the moment bounds for the other part.
In the remaining square take boxes of side one. The lower corner
\((s_1,s_2)\) of any contributing box satisfies
\(s_1+s_2\ge 2t-2,\ \max(s_1,s_2)\ge 3t/2-1\).
By strict convexity,
\[
 s_1^d+s_2^d\ge
       \big((3/2)^d+(1/2)^d-o(1)\big)t^d .
\]
The two tail bounds, allowing probability one at a zero coordinate,
give the claim since all other factors are polynomial in \(t\).

Clip \(Z\) to \([a,c]\), calling the result \(V\). Let \(V_0=V\)
when \(X>1\) and \(V_0=a\) otherwise. Use primes for the second
half. Up to the preceding negligible upper error, the expectation
in \eqref{eq:retain} lies between
\[
 \E\min\{1,(V_0+V'_0-2t)_+^d\}
 \qquad\text{and}\qquad
 \E(V+V'-2t)_+^d .
\]
For the lower bound, a positive summand requires both original
messages \(X,X'\) above one. For either bound the integrand is
increasing in each variable and vanishes when either equals \(a\).
Consequently either expectation changes by a factor \(1+o(1)\)
if its two independent variables are replaced by ones supported on
\([a,c]\) with survival \(H(s)\) on \([a,c)\). Indeed for a fixed
second variable integrate the survival against the nonnegative
Stieltjes measure of the integrand in the first variable, then
repeat for the second. Here \(H\) is decreasing for large \(s\).
The atoms at \(c\) contribute at most
\(O(t^d H(c)H(a))\), negligible by the same strict convexity.

On the interior the density of this comparison law is
\(H(s)P'(s)(1-m/P(s))\). Put
\[
  g_t=d t^{d-1},\qquad h_t=d(d-1)t^{d-2}.
\]
In its double integral set
\[
 s_1=t+\frac{v}{2g_t}+\frac{w}{\sqrt{h_t}},\qquad
 s_2=t+\frac{v}{2g_t}-\frac{w}{\sqrt{h_t}},
                \qquad v>0,\quad w\in\R .
\]
The Jacobian is \(1/(g_t\sqrt{h_t})\). For fixed \(v,w\),
\(P(s_1)+P(s_2)-2P(t)\to v+w^2\), by Taylor expansion.
Indeed \(P'(t)\sim g_t\), \(P''(t)\sim h_t\), and
\(P'''(s)=O(t^{d-3})\) throughout \([a,c]\).
On this whole interval \(P''(s)\ge c_1h_t\) for some \(c_1>0\).
Thus the exponent difference is at least \(c_2(v+w^2)\),
by the tangent bound at \(t\) with a quadratic remainder.
The other factors \(P(s_i)/P(t)\) and \(P'(s_i)/g_t\) are bounded
and tend to one at fixed \(v,w\). Since \(g_t\to\infty\), both
powers in the two bounds give the same scaled limit \(v^d\)
after multiplication by \(g_t^d\), with this same dominating
polynomial. Dominated convergence proves
\[
 2u_\lambda\sim H(t)^2\frac{g_t^{1-d}}{\sqrt{h_t}}
          \int_0^\infty v^d e^{-v}\dd v\int_{\R} e^{-w^2}\dd w
      =H(t)^2 g_t^{1-d}\Gamma(1+d)\sqrt{\pi/h_t}.
\]
This gives \eqref{eq:sharp}.

\begin{proof}[Conclusion of Theorem~\ref{thm:retention}]
Invert \(u=u_\lambda\) to find
\(\lambda=\excess_{b,d}'(D-u)\). For \(0<d\le1\) first
\(\lambda^d\sim L\), then
\(\lambda^d=L+\gamma\log L+\log A+o(1)\). Taking the power
\(1/d\) gives the right side of \eqref{eq:farsmall} without the
term \(1\) in parentheses. For \(d>1\) write
\(Q(t)=2P(t)-\nu\log t-\log B\).
Since \(Q(t)\sim 2t^d\) and \(Q'(t)\sim2dt^{d-1}\), the large
inverse \(t_L\) exists. By \eqref{eq:sharp},
\(Q(\lambda/2)=L+o(1)\), first giving
\(\lambda/2\sim t_L\) and then
\(\lambda=2t_L+o(t_L^{1-d})\) by the mean value theorem.

Integrate from zero to \(u\) and divide by \(u\). This replaces
each expression in \(L\) by its average at \(L+V\), with \(V\)
a mean-one exponential variable. For every fixed \(p>0\),
\(\E(L+V)^p=L^p+pL^{p-1}+O_p(L^{p-2})\) by Taylor expansion
up to \(V=L/2\) and the exponential tail beyond. The same argument
for \(L^{p-1}\log L\) changes it by \(O_p(L^{p-2}\log L)\).
The remainder estimates are uniform for arguments at least \(L\).
This proves \eqref{eq:farsmall}. For \(d>1\), the increment
\((t_{L+V}-t_L)t_L^{d-1}\) tends pointwise to \(V/(2d)\) and
is bounded by \(C V\) since \(Q'(s)\ge c t_L^{d-1}\) for
\(s\ge t_L\). Dominated convergence gives
\eqref{eq:inversesharp}. Finally
\(Q(t)=2t^d+2d\mu_*t^{d-1}+o(t^{d-1})\) gives
\(t_L=(L/2)^{1/d}-\mu_*+o(1)\). This proves \eqref{eq:farbig}
and hence \eqref{eq:far}.
\end{proof}

\section{The two coefficients in pseudo-dimension one}\label{sec:num}

When \(d=1\) write \(S(x)=\Prob(X>x)=p_b(G(x))\).
Then \(G'(x)=S(-x)\), and
\[
 \Zc=\int S(-x)\mu(\dd x),\qquad
 \beta\Zc=\int_{\R} S(-x)^2
       \left(1+\frac{b-1}{G(x)}\right)\mu(\dd x).
\]
For \(b=1\) one may take the logistic solution
\(G(x)=\log(1+e^x)\), giving \(\Zc=1/2\), \(\beta=2/3\).
Thus \(\kappa_{1,1}=8/(9J^2)\), recovering
\cite[Theorem B]{DA} in per-vertex units. If both cost and
disagreement are divided by the number of matched edges, the
curve becomes \(2\excess_{1,1}(t/2)\), with coefficient
\(\kappa_{1,1}/4=2/(9J^2)\).

For \(b=2\) put \(p(t)=(1+t)e^{-t}\) and \(f_0(t)=(2+t)e^{-t}\).
The identity \(f_0'=-p\) gives
\(f_0(G(x))+f_0(G(-x))=2\) by differentiation and the limits at
infinity. For \(t>0\) define \(y(t)>0\) by
\(f_0(y(t))=2-f_0(t)\). Changing variable \(t=G(x)\) gives
\begin{align}
 \Zc&=\int_0^\infty t e^{-t}p(y(t))\dd t,\label{eq:numeric}\\
 \beta\Zc&=\int_0^\infty p(t)p(y(t))^2\dd t
          =\int_0^\infty p(y)^3\dd y=\frac{26}{27} .\notag
\end{align}
Here \(p(y)\dd y=-p(t)\dd t\) along the decreasing correspondence.
In particular the tour coefficient equals \(26/(81\Zc^3J^2)\).
The value \(2.0\) in the tour column of \cite[Table~1]{AP} is a
numerical fit.
We apply to the tour column the consistency check used for matching in
\cite[\S14.2]{DA} and \cite[\S14]{KenE}. An optimizer at penalty
\(\lambda\) must satisfy
\(\varepsilon\le\lambda\delta\) by comparison with the reference tour.
This holds with any common divisor for the excess and change count.
The printed tour row \((0.20,0.379,0.104)\) would violate this test
if interpreted as exact optimizer data in such units, since
\(0.104>0.20\cdot0.379\). Our coefficient uses \eqref{eq:quota}
and the limiting response to the penalty.

\subsection{A regular integral for the tour constant}

There is a convenient way to evaluate \eqref{eq:numeric} without
inverting \(f_0\) near zero. Write \(T\) for the positive solution
of \(e^T=2+T\), so \(y(T)=T\). The map \(t\mapsto y(t)\) is a
decreasing involution. We have
\[
  y'(t)=-\frac{p(t)}{p(y(t))},\qquad
  \frac{\mathrm d}{\mathrm dt}p(y(t))
        =\frac{y(t)}{1+y(t)}p(t).
\]
Since \(t e^{-t}=-p'(t)\), changing variables by the involution
on \((0,T)\) gives
\[
 \int_0^T -p'(t)p(y(t))\dd t
     =\int_T^\infty p(t)\frac{\mathrm d}{\mathrm dt}p(y(t))\dd t .
\]
On \((T,\infty)\) integration by parts gives the same integral
plus \(p(T)^2\). It follows that
\begin{equation}\label{eq:regular}
 \Zc=p(T)^2+2\int_T^\infty p(t)^2\frac{y(t)}{1+y(t)}\dd t .
\end{equation}
In this expression the reflected argument stays in \([0,T]\).

For this calculation only, put
\[
 U=\frac{1}{1+t},\qquad R=\frac{1}{1+y(t)},\qquad
 W=\frac{p(t)}{p(y(t))},\qquad S=p(t)^2.
\]
Write \(L(t)\) for the right side of \eqref{eq:regular} with upper
limit \(t\). The five functions solve
\begin{align*}
 U'&=-U^2,& R'&=R^2W,& W'&=(U-1)W+(R-1)W^2,\\
 S'&=2(U-1)S,& L'&=2(1-R)S .
\end{align*}
At \(T\), \(U=R=1/(1+T)\), \(W=1\), and
\(L=S=((1+T)/(2+T))^2\). The first four coordinates lie in
\([0,1]\) for all \(t\ge T\), using \(t\ge y(t)\) for \(W\).
For \(a>0\) the tail past \(a\ge T\) is at most
\[
  2\int_a^\infty p(t)^2\dd t
       =e^{-2a}\big(a^2+3a+\tfrac52\big).
\]

\subsection{Integer interval certificates}

The accompanying program \emph{certify.py} gives the following
outward bounds, with the endpoints rounded further here for display.
\begin{align*}
 0.6458012854677750154393 &< J < 0.6458012854677750154395,\\
 0.7565679114464702374122 &< \Zc < 0.7565679114464702374124
                  \qquad (b=2).
\end{align*}
We describe the proof of the enclosures, including how an initial
value for \eqref{eq:ode} is certified. All decimal inputs are rational.

Each integration uses Taylor polynomials of degree \(44\), with
interval endpoints rounded outward on \(2^{-224}\mathbb Z\).
For a system \(x'=F_0(x)\) and a step of size \(1/N_0\), the
coefficients in the rescaled step variable satisfy
\[
  a_{j+1}=\frac{[z^j]F_0(\sum_{l=0}^j a_l z^l)}{N_0(j+1)} .
\]
The interval for the next state is the sum of the coefficient
intervals enlarged in both directions by the remainder bound.

For \(\Zc\) we integrate from \(T\) to \(T+28\) with
\(N_0=128\). The code brackets \(T\) to width \(10^{-60}\) by
evaluating \(e^t-2-t\) at rational endpoints. For all exponential
evaluations the partial sum through degree \(132\) gives a lower
bound. For the upper bound we add the next term divided by
\(1-t/134\), using \(0\le t<134\). The omitted integral is
bounded by the tail estimate at \(29<T+28\).

At any point of this trajectory the absolute unscaled Taylor
coefficients for \(U,R,W,S\) are bounded term by term by those of
\[
 H(z)=(1-8z)^{-1/2},\qquad H'=4H^3,\qquad H(0)=1 .
\]
Indeed each right side has degree at most three with sum of absolute
coefficients at most four. As \(H\) has nonnegative coefficients and
constant term one, \(H^j\) for \(0\le j\le3\) is bounded
coefficientwise by \(H^3\). Induction in the Taylor recursion proves
the bound, also for the positive orders of \(L\), whose derivative
is independent of \(L\). Thus order \(j\) is bounded by \(8^j\).
Taylor's theorem gives the per-step error \((8/128)^{45}\).

For \(J\) we implement the shooting comparison of
\cite[\S14.1]{DA} in the coordinates
\[
 A=P+Q,\qquad B=Q-P,\qquad U=h+k-1,\qquad V=k-h .
\]
With \(I(v)=\int_0^v P Q\), the system becomes
\begin{align*}
 A'&=V,& B'&=1+U,& U'&=AV-B,& V'&=AU,& I'&=(A^2-B^2)/4 .
\end{align*}
We use \(N_0=256\), end time \(v_*=19/2\) and trial initial values
\[
 b_- = 0.7323228047901131746573218,\qquad
 b_+ = 0.7323228047901131746573220 .
\]
At the start of every step the program verifies \(|A|,|B|\le11\),
\(|U|,|V|\le2\), and \(k>1/2\). In the box of radius one around
these four starting values the four derivatives have absolute
value at most \(48\). The step therefore stays in the box and
\(k=(1+U+V)/2\) stays positive. At every point in this box the
absolute unscaled Taylor coefficients of order \(j\) for the four
coordinates are bounded by \(12\cdot13^j\). The quadratic product
in the recursion at order \(j\) costs at most
\(144(j+1)13^j\) and the linear term at most \(12\cdot13^j\).
After division by \(j+1\) these sum to at most \(12\cdot13^{j+1}\).
The bound also covers the positive orders of \(I\), using the
factor \(1/4\) in its equation. The per-step error is therefore
at most \(12(13/256)^{45}\).

Here are convenient outer bounds at \(v_*\), with subscripts denoting
the two trials.
\[
\begin{array}{c|cc}
 & b_- & b_+\\ \hline
 k&[0.9978,0.9979]&[1.0020,1.0021]\\
 k'&[-0.0220,-0.0219]&[0.0203,0.0204]\\
 10^{23}P&[6.0,6.1]&[6.0,6.1]
\end{array}
\]
Both trials have \(Q>0\) since \(k>0\). The first integral
\(hk=PQ\) gives \(P'=-PQ/k\), so \(P\) remains positive.
Comparison in \eqref{eq:coop} now brackets the admissible initial
value. An initial value at most \(b_-\) would give
\(k'/Q=z(P+Q)-1<0\) at \(v_*\), and one at least \(b_+\)
would give \(k=zQ>1\). Finally
\[
  I_-(v_*)\le J\le I_+(v_*)+P_+(v_*) ,
\]
since \(PQ=hk\le h=-P'\) on the admissible trajectory.
Substitution of the certified intervals into \eqref{eq:constant}
gives the two coefficients in Theorem~\ref{thm:main}.

\section{Expansions of the cubic coefficient}
\subsection{Large pseudo-dimension at fixed degree}\label{sec:high}

\begin{proof}[Proof of Theorem~\ref{thm:high}]
Fix \(b\) and write \(s=1/d\) in this subsection. We work on a
probability space independent of \(d\). Since
\(\Prob(X>x)=p_b(G(x))\), the variable \(G(X)\) has law
\[
  \nu(\dd u)=\frac{u^{b-1}e^{-u}}{\Gamma(b)}\dd u,\quad u>0.
\]
Write \(\widehat\nu(\dd u)=u\nu(\dd u)/b\), the gamma law of
shape \(b+1\) and rate one. Let \(x(u)=G^{-1}(u)\),
\(z(u)=(x(u)-1/2)/s\), and put
\[
  \ell(u)=\log(u/\sqrt b),\qquad t=z(u)+z(w),\qquad
  V(u,w)=(x(u)+x(w))_+^{1/s}=(1+st)_+^{1/s}.
\]
The kernel \(V\) satisfies the exact identity
\begin{equation}\label{eq:rows}
   \int V(u,w)\nu(\dd w)=u .
\end{equation}
Thus the kernel \(K_s(u,w)=b V(u,w)/(uw)\) has row integral
one against \(\widehat\nu\). At \(s=0\) the limiting kernel will be
one, because \(e^{\ell(u)+\ell(w)}=uw/b\). We will use the same
normalization to control all the correction terms.

\smallskip
\noindent\emph{Uniform truncation.}
Set \(H=(\log(1/s))^2\),
\(I=[e^{-H},H]\) and \(I^*=[e^{-8H},8H]\).
We first show that \(|z(u)|\le C H\) on \(I^*\).
Monotonicity and \eqref{eq:rows} give
\[
   (2x(u))_+^{1/s}\le u/p_b(u)\le u e^u,
   \qquad z(u)\le u e^{2su}.
\]
The second bound follows from \(\log u+u\le2u\).
For any measurable \(B\subset(0,\infty)\), monotonicity in the
first argument and symmetry also give
\begin{equation}\label{eq:rowtail}
   p_b(u)\int_B V(u,w)\nu(\dd w)
           \le\int_B w\nu(\dd w).
\end{equation}
Take \(M=C_b(2+u+|\log u|)\) with \(C_b\) large.
Since \(\int w e^{w/2}\nu(\dd w)=b2^{b+1}\),
\(\int_M^\infty w\nu(\dd w)\le b2^{b+1}e^{-M/2}\le u p_b(u)/2\).
Thus \(V(u,M)\ge u/2\), and
\(z(u)+z(M)\ge ((u/2)^s-1)/s\ge\log(u/2)\).
For \(u\in I^*\), \(M=O(H)\), so the upper bound on \(z(M)\)
gives the required lower bound.

For \(u,w\in I^*\) we now have \(1+st\ge1/2\) and
\[
 V(u,w)=e^{z(u)+z(w)}\big(1+O(sH^2)\big).
\]
On \(1\le w\le2\), the same argument bounds \(|z(w)|\) by a
constant. Integrating over this interval in \eqref{eq:rows}
gives \(e^{z(u)}\le C u\) on \(I^*\), whence \(V(u,w)\le Cuw\)
on \((I^*)^2\).

We shall also need the row integral
\[
  R_s(u)=s\,r(x(u))=\int V(u,w)^{1-s}\nu(\dd w).
\]
In both rows, with integrands \(V\) and \(V^{1-s}\), one may
discard \(w\notin I\) at cost \(O(u e^{-cH})\), uniformly on
\(u\in I\), for some \(c>0\). Indeed on \(I^*\setminus I\)
both integrands are bounded by \(2Cuw\), since \(V^{1-s}=V/(1+st)\)
there. Outside \(I^*\) use \(V^{1-s}\le1+V\) and
\eqref{eq:rowtail}. The integrals of \(1+w\) on the complement
of \(I^*\) are \(O(e^{-4H})\), whereas \(u p_b(u)\ge e^{-2H}\)
on \(I\). In particular,
\begin{align}
 1 &=\int_I K_s(u,w)\widehat\nu(\dd w)+O(e^{-cH}),\label{eq:hkrow}\\
 \frac{R_s(u)}{u}
   &=\int_I \frac{K_s(u,w)}{1+st}\widehat\nu(\dd w)
       +O(e^{-cH}).\label{eq:hkresponse}
\end{align}

\smallskip
\noindent\emph{Determination of the message at each order.}
Put \(h_s(u)=z(u)-\ell(u)\) and
\(\phi_s(t)=s^{-1}\log(1+st)-t\). On \(I^2\),
\[
 K_s(u,w)=\exp\{h_s(u)+h_s(w)+\phi_s(t)\}.
\]
Here \(\phi_s(t)=O(sH^2)\). With
\(m_s=\int_I e^{h_s(w)}\widehat\nu(\dd w)\),
\eqref{eq:hkrow} gives \(e^{h_s(u)}m_s=1+O(sH^2)\).
Integration on \(I\) yields \(m_s^2=1+O(sH^2)\), so
\(\|h_s\|_{\infty,I}=O(sH^2)\).

For a fixed integer \(n\ge1\) form the polynomial approximation
\[
 h_s^{[n]}(u)=\sum_{j=1}^n s^j c_j(\ell(u)).
\]
To determine \(c_j\), replace \(h_s\) in the kernel, including
in \(t\), by this approximation. Its coefficient of \(s^j\) is
\[
 c_j(\ell(u))+c_j(\ell(w))+P_j(\ell(u),\ell(w)),
\]
where \(P_j\) uses only earlier coefficients since \(\phi_s\)
starts at order one. The power series of the logarithm and
exponential make \(P_j\) a polynomial. Let \(Y,Y'\) be independent
with the law of \(\ell(u)\) for \(u\sim\widehat\nu\). Set
\begin{equation}\label{eq:hkrecur}
 c_j(l)=-\E P_j(l,Y)+\tfrac12\E P_j(Y,Y').
\end{equation}
Then every positive-order coefficient through order \(n\) has
row integral zero over the full \(\widehat\nu\).

We justify the approximation in the moving interval \(I\).
On \(I^2\) the substituted kernel has Taylor remainder bounded by
\(C_n s^{n+1}(1+H)^{C_n}\). Indeed, the polynomials in the two
logarithms are bounded there by fixed powers of \(1+H\),
\(s(1+H)^k\to0\) for each fixed \(k\), and \(|st|\le1/2\)
for small \(s\). Expanding the logarithm through degree \(n+1\)
before division by \(s\), then the exponential through degree \(n\),
gives the bound. Passing from full polynomial integrals to \(I\)
costs \(O_n(e^{-c' H})\) for some \(c'>0\), by the gamma density.
Thus the substituted row differs from the true row by at most
\(C_n s^{n+1}(1+H)^{C_n}\).

To pass from rows to messages, let \(e=h_s-h_s^{[n]}\).
Both functions in this difference tend to zero uniformly on \(I\).
Along the segment between them, the derivative of the kernel with
respect to the sum of the two corrections is \(K/(1+st)=1+o(1)\)
uniformly, with \(K,t\) evaluated at the intermediate corrections.
The row difference is therefore
\[
  \widehat\nu(I)e(u)+\int_I e(w)\widehat\nu(\dd w)
                    +o(1)\|e\|_{\infty,I}.
\]
The first two terms define an operator with inverse of bounded
norm. Indeed, integrating them over \(I\) gives
\(2\widehat\nu(I)\int_I e\dd\widehat\nu\), and
\(\widehat\nu(I)\to1\). Absorbing the last term proves
\[
 \|h_s-h_s^{[n]}\|_{\infty,I}
          \le C_n s^{n+1}(1+H)^{C_n}.
\]

\smallskip
\noindent\emph{The coefficient.}
Write \(D_s=R_s/u\). Substitution in \eqref{eq:hkresponse}
now gives an expansion of \(D_s\) on \(I\) with polynomial
coefficients in \(\ell(u)\) and the same form of remainder.
Outside \(I\), Jensen's inequality gives \(R_s(u)\le u^{1-s}\).
Consequently in the two integrals
\begin{align}
 Z_s&=\Zc/d=\int uD_s(u)\nu(\dd u), \label{eq:scaledZ}\\
 B_s&=\beta\Zc/d^2
       =\int u(u+b-1)D_s(u)^2\nu(\dd u) \notag
\end{align}
the discarded tails are exponentially small in \(H\).
Taking one extra order before integration absorbs every logarithmic
loss into the next power of \(s\). Both integrals therefore admit
expansions with remainder \(O_{b,n}(s^{n+1})\) after order \(n\).
The moments in \eqref{eq:hkrecur} and \eqref{eq:scaledZ} are
obtained by differentiating gamma functions.

For the first two corrections let \(m=\E Y=L_b/2\),
\(v=\operatorname{Var}Y=v_b\), and write \(l=\ell(u)\).
Since \(P_1(l,l')=-(l+l')^2/2\), \eqref{eq:hkrecur} gives
\[
  c_1(l)=l^2/2+ml-m^2/2,\qquad
  [s]K_s=-(l-m)(l'-m),
\]
where \(l'=\ell(w)\) and the bracket denotes the coefficient of \(s\).
The positive-order coefficients of \(K_s\) integrate to zero.
The coefficient of \(s^2\) in \eqref{eq:hkresponse} is therefore
\[
 \E\big[(l+Y)^2-c_1(l)-c_1(Y)+(l-m)(Y-m)(l+Y)\big]
     =\tfrac12\big((l+m)^2+v\big)+v(l-m).
\]
The coefficient of \(s\) is \(-(l+m)\).
Under \(\widehat\nu\) the variable \(l-m\) has first two moments
\(0,v\). Under the probability measure
\((u+b-1)\widehat\nu(\dd u)/(2b)\), they are \(1/(2b),v\).
The latter identities follow by differentiating
\(\Gamma(x+1)=x\Gamma(x)\) once and twice. Hence
\begin{align*}
 Z_s/b&=1-L_b s+(L_b^2/2+v)s^2+O_b(s^3),\\
 B_s/(2b^2)&=1-(2L_b+1/b)s\\
 &\quad+\big(2L_b^2+2L_b/b+(3+1/b)v\big)s^2+O_b(s^3).
\end{align*}
Finally \(d\kappa_{b,d}=B_s/(3J^2 Z_s^3)\), which gives
\eqref{eq:high} and the expansion to all orders.
\end{proof}

The companion program \emph{expansion.py} checks the coefficient
arithmetic by formal series. To implement the second averaging
measure in the proof, put \(X_0=\log u-\Psi(b+1)\) for
\(u\sim\widehat\nu\). Integration by parts in the gamma density
gives, for every polynomial \(f\),
\[
 \E\left[\frac{u+b-1}{2b}f(X_0)\right]
     =\E f(X_0)+\frac{1}{2b}\E f'(X_0).
\]
Thus the check can keep the centered moments symbolic.

\subsection{The coefficient at large prescribed degree}

We now keep the pseudo-dimension fixed and let the degree grow,
again after the graph and small-quota limits. Two cancellations
occur. The first inverse power of the degree disappears for every
\(d\). At \(d=1\) all inverse powers disappear, and the first
correction comes from pairs of unusually small gamma variables.

\begin{theorem}\label{thm:degree}
For each fixed \(d>0\) the quantity
\(R_{b,d}=\tfrac32 dJ^2 b^{1-1/d}\kappa_{b,d}\) has an asymptotic
expansion to all orders in \(1/b\), beginning with
\begin{equation}\label{eq:degree}
 R_{b,d}=1+\frac{(1-d)(d^2-2d+3)}{6d^4b^2}+O_d(b^{-3}).
\end{equation}
For \(d=1\) the sharper formula is
\begin{equation}\label{eq:degreeone}
 R_{b,1}=1-\frac{(e/4)^b}{\sqrt{\pi}\,b^{3/2}}\big(1+O(b^{-1})\big).
\end{equation}
\end{theorem}

\begin{proof}
Write \(a=1/d,\ \epsilon=b^{-1/2}\) in this proof.
Let \(U=G(X)/b\), of gamma shape \(b\) and rate \(b\), and
put \(Y=b^{-a}X=y(U)\), temporarily reusing \(Y\) for the
rescaled uncharged message. Use primes for independent copies.
Then
\begin{align}
 \E[(y(u)+Y')_+^d]&=u, \label{eq:degreerow}\\
 \rho(u)&=\E[(y(u)+Y')^{d-1}\ind_{\{y(u)+Y'>0\}}].\notag
\end{align}
For nonpositive arguments the second integrand is defined to be
zero even if \(d\le1\). In \eqref{eq:z} we have
\(r(X)=d b^{1-a}\rho(U)\). Therefore
\begin{equation}\label{eq:degreeR}
 R_{b,d}=
 \frac{\tfrac12\E[\rho(U)^2(1+(1-\epsilon^2)/U)]}
      {(\E\rho(U))^3}.
\end{equation}

\smallskip
\noindent\emph{Concentration and the singular kernel.}
By symmetry and \eqref{eq:degreerow},
\(1=\E(Y+Y')_+^d\le2\E[U\ind_{\{Y>0\}}]\).
Thus \(\Prob(Y>0)\ge1/8\) by Cauchy--Schwarz, since
\(\E U^2\le2\). Testing \eqref{eq:degreerow} on \(Y'>0\)
gives \(Y_+^d\le8U\). If \(y(u)<-v\), \(v>0\), then
\[
 u\le 8\E[U\ind_{\{U>v^d/8\}}]\le C e^{-cv^d},
\]
using the uniform gamma exponential moment at \(1/2\).
This bounds all moments of \(Y\) uniformly as \(b\to\infty\),
since \(\E U^{-1}\le2\) for \(b\ge2\).

For \(1/2\le u\le2\) the values \(y(u)\) are thus bounded.
The inverse \(y\) is Lipschitz on this interval with a constant
independent of \(b\). Indeed the derivative of
\(z\mapsto\E(z+Y')_+^d\) is bounded below on the corresponding
interval of \(z\). The \(d\)-th positive moment there is at least
\(1/2\), and the bounds on higher moments show that a positive
amount comes from a fixed compact subinterval of \((0,\infty)\).
On that interval the derivative of the power is bounded below.
Gamma concentration and the moment bounds now imply
\(\E|Y-y(1)|^p=O_p(\epsilon^p)\) for every fixed \(p\ge1\).
In particular \eqref{eq:degreerow} at \(u=1\) gives \(y(1)\to1/2\)
by subsequences. Once \(y(1)\) is near \(1/2\), restrict \(Y'\)
to distance at most \(1/4\) from it, using higher moments on the
complement. The power is Lipschitz on the resulting sum interval,
so \(y(1)=1/2+O(\epsilon)\).

Set \(T=(U-1)/\epsilon\) and use the central interval
\(|T|\le\log b\). Its complement has probability \(p_b^*\)
smaller than any fixed inverse power of \(b\), by the gamma
Chernoff bound
\(\exp\{-b(u-1-\log u)\}\) on the appropriate tail at \(u\).
The same bound, integrated in the two tails, gives bounded moments
of \(T\) of every fixed order. On the central interval
\(y(u)=1/2+O(\epsilon\log b)\). For \(d\ge1\), truncating both
inputs to this interval in \eqref{eq:degreerow} and
\eqref{eq:degreeR} gives errors smaller than every inverse power,
by the moment bounds, including those of \(U^{-1}\) for large \(b\).

For \(0<d<1\) the density of \(Y\) has supremum \(B_b<\infty\)
by Lemma~\ref{lem:base}. The gamma density of \(U\) has maximum
\(O(\sqrt b)\) by Stirling's formula. Changing variables via
\eqref{eq:degreerow} and splitting at \(0<z+Y'\le t\) gives
\[
 B_b\le C\sqrt b\,\big(B_b t^d+t^{d-1}\big).
\]
Take \(t=c b^{-1/(2d)}\) with \(c\) small to absorb the first
term. Thus \(B_b=O(b^{1/(2d)})\) and \(\rho\) is polynomially
bounded in \(b\), uniformly in its argument. The contribution
to \(\rho\) with the other input outside the central interval is
at most \(C B_b t^d+p_b^* t^{d-1}\) for any \(t>0\). Taking
\(t=(p_b^*)^{1/2}\) proves the same truncation assertion also in
this case.

\smallskip
\noindent\emph{Expansion of the normalized rows.}
Write \(z(t)=d(y(1+\epsilon t)-1/2)\), and let
\(\mathcal M_\epsilon\) denote expectation over \(T\). Its moments
are exact polynomials. With \(M_j=\mathcal M_\epsilon T^j\),
integration by parts in the gamma density gives
\[
 M_0=1,\quad M_1=0,\qquad M_{j+1}=j(M_{j-1}+\epsilon M_j)
        \quad(j\ge1).
\]
In particular \(\mathcal M_0\) on polynomials is Gaussian expectation.
For \(s=0,1\) use the formal power series
\[
 H_s(w)=\sum_{k\ge0}\frac{w^k}{k!}
             \prod_{i=0}^{k-1}(1-a(s+i)).
\]
They are Taylor series for \((1+aw)^{d-s}\).
The formal row equation is
\begin{equation}\label{eq:formaldegree}
 \mathcal M_\epsilon H_0(z(t)+z(T))=1+\epsilon t .
\end{equation}
Start with zero and construct \(\sum_{j\ge1}\epsilon^j z_j(t)\).
If the coefficient of the discrepancy (left minus right) at the
next order \(j\) is \(P(t)\), put
\(z_j(t)=-P(t)+\mathcal M_0 P/2\).
Indeed this adds \(z_j+\mathcal M_0 z_j\) to that coefficient.

To justify the formal calculation, fix the order \(k\).
On \(|t|\le\log b\) the polynomial through that order has residual
\(O(\epsilon^{k+1}(1+\log b)^{C_k})\) in the true row equation
with the other input restricted to the central interval. This
follows from Taylor's formula there and the negligible tails of
polynomial moments. The true solution has negligible residual
by the preceding estimates. If \(D(t)\) denotes their difference,
subtract the rows and use the derivative
\(1+O(\epsilon(1+\log b)^{C_k})\) of \(H_0\) on the range in
question. After restoring the zeroth mass of the truncated measure
to one by normalization, this gives
\[
 \|D+\overline D\|_\infty
 \le C\epsilon^{k+1}(1+\log b)^{C_k}
       +C\epsilon(1+\log b)^{C_k}\|D\|_\infty
\]
on the central interval, with \(\overline D\) its conditional mean.
Taking expectations and then subtracting half the resulting mean
shows \(\|D\|_\infty\le(3/2)\|D+\overline D\|_\infty\).
Absorption justifies the row expansion, and then that for
\(\rho(1+\epsilon t)\) using \(H_1\) and for \eqref{eq:degreeR}
using the geometric series of \(1/(1+\epsilon t)\).
Taking extra orders absorbs all logarithmic losses. The moment
recursion gives \(M_j(-\epsilon)=(-1)^j M_j(\epsilon)\).
Consequently the construction is invariant under
\((t,\epsilon)\mapsto(-t,-\epsilon)\) and the expectations in
\eqref{eq:degreeR} contain only even powers.

For the first terms \(z_1=t,\ z_2=(a-1)t^2/2\).
The recurrence through order four gives, with \(N_0\) denoting
the numerator in \eqref{eq:degreeR},
\begin{align*}
 \E\rho(U)&=1+(a^2-a)\epsilon^2+
  (a/6-13a^3/6+2a^4)\epsilon^4+O_d(\epsilon^6),\\
 N_0&=1+3(a^2-a)\epsilon^2+
 (a/3+7a^2/2-40a^3/3+19a^4/2)\epsilon^4+O_d(\epsilon^6).
\end{align*}
The accompanying \emph{degree.py} checks these polynomial
operations. Division cancels the second order and gives
\(a(a-1)(3a^2-2a+1)/6\) at order four, proving
\eqref{eq:degree}.

\smallskip
\noindent\emph{The exponential correction at \(d=1\).}
Now \(\rho(u)=\Prob(y(u)+Y'>0)\).
Put \(H(u)=\E\min\{u,U\}\), so \(H'(u)=\Prob(U>u)\).
The function \(B(x)=\E(x+Y)_+\) has derivative
\(B'(x)=\Prob(U>B(-x))\).
It follows by differentiation and the limits at infinity that
\(H(B(x))+H(B(-x))=1\). Thus
\[
   1-\rho(u)=\Prob(H(u)+H(U')\le1)=:p(u).
\]
Put \(P=\E p(U)\), \(Q=\E[(1-1/b)p(U)/U]\) and
\(S=\E[(1+(1-1/b)/U)p(U)^2]\).
Weighting the law of \(U\) by \((1-1/b)/U\) changes its shape
from \(b\) to \(b-1\) without changing its rate. Since the weight
has mean one, \eqref{eq:degreeR} gives exactly
\[
 R_{b,1}-1=\frac{2P-Q+S/2-3P^2+P^3}{(1-P)^3}.
\]

Let \(c_0=2\log 2-1\). Up to errors \(O(e^{-(c_0+c)b})\)
for some \(c>0\), we claim
\[
 P=\Prob(\Gamma(2b,b)\le1),\qquad
 Q=\Prob(\Gamma(2b-1,b)\le1),\qquad S=0 ,
\]
where the gamma parameters are shape and rate.
For \(u\le4/5\) the difference \(u-H(u)\) is uniformly
\(O(e^{-c_1 b})\) by the gamma lower tail. If one of a qualifying
pair exceeds \(4/5\), monotonicity forces the other to be below
\(0.21\) for large \(b\). This has exponential rate at least
\(0.21-1-\log(0.21)>c_0\), with the same rate under the one-unit
shape change. Otherwise replacing \(H\) by the identity affects
only a band of width \(O(e^{-c_1b})\) at one for the sum, where
either gamma density is \(O(\sqrt b\,e^{-c_0 b})\) by Stirling's
formula. This proves the first two estimates. For the last,
use a third independent copy \(U''\). On the central part the
two tests imply \(2U+U'+U''\le2+O(e^{-c_1 b})\).
Applying Markov's inequality to the exponential of \(-b/2\)
times this sum gives exponential rate
\(\log2+2\log(3/2)-1>c_0\), also with the changed first shape.
The same tail exclusion covers the rest.

Write \(w=e^{-b}b^{2b}/(2b)!\). By the Poisson tail identity
the first of the two gamma probabilities equals
\[
 w\sum_{j\ge0}2^{-j}\prod_{i=1}^j(1+i/(2b))^{-1}.
\]
The second exceeds it by \(2w\).
The sum is \(2-2/b+O(b^{-2})\). Indeed the linear correction
in each product is \(-j(j+1)/(4b)\), with error
\(O(j^4/b^2)\) by Taylor's formula on the nonnegative axis.
Thus \(R_{b,1}-1=-2w/b+O(w/b^2)\). Stirling's formula gives
\eqref{eq:degreeone}.
\end{proof}

\section{The high-dimensional Euclidean profile}\label{sec:geo}

We now replace independent lengths by actual distances. Let \(h\)
be the ambient dimension and \(v_h\) the volume of its Euclidean
unit ball. Take \(N\) independent uniform points in the unit cube
with Euclidean distance \(\rho\), or on the flat unit torus with
shortest Euclidean distance. Consider simple factors of degree \(b\),
with an optional connectivity requirement for \(b\ge2\),
on this one sample. Use a positive power \(p_h\)
of distance and set
\[
 U_e=Nv_h\rho_e^h,\qquad
 r_h=p_h/h,\qquad
 F_r(u)=\frac{u^r-1}{r}\quad(r>0),\qquad F_0(u)=\log u .
\]
Writing \(O\) for an optimum, define
\[
 E_{N,h}^{\rm geo}(\delta)
   =\min_{|P\setminus O|\ge\delta N}
      \frac{\sum_{e\in P} F_{r_h}(U_e)-\sum_{e\in O}F_{r_h}(U_e)}{N}.
\]
At \(p_h=1\) this is the excess Euclidean length per vertex multiplied
by \(h(Nv_h)^{1/h}\). As before, \(D=b/2\).

\begin{theorem}\label{thm:geo}
Fix any integer \(b\ge1\), and suppose \(r_h\to r\) with
\(0\le r<\infty\). Let \(h,N\to\infty\), with \(bN\) even, subject to
\begin{equation}\label{eq:size}
 h^{3/2}N^{-1/h}\to0\quad\text{in the cube},\qquad
 h^{1/2}N^{-1/h}\to0\quad\text{on the torus}.
\end{equation}
For every finite \(s\ge1\), the normalized optimal cost for
\(F_{r_h}\) converges in \(L^s\) to the minimum \(C_r(a_r)\) on
the volume-labeled Poisson tree defined below. Also
\[
 \left\|\sup_{0\le\delta\le D}
     |E_{N,h}^{\rm geo}(\delta)-E_b^{(r)}(\delta)|\right\|_{L^s}
        \longrightarrow0 .
\]
These limits hold uniformly in the choice of reference optimum and
agree for ordinary and connected factors when \(b\ge2\).
The finite stability of Theorem~\ref{thm:shape}, the uniform
distance and inverse-price limits of Theorem~\ref{thm:inverse}
and the joint pattern limits of Theorem~\ref{thm:patterns} hold
in probability, the last with intervals in the volume variable.

For \(r>0\), \(E_b^{(r)}=\excess_{b,1/r}/r\). In particular,
without subtracting the per-edge baseline, the optimal sum of
\(U_e^{r_h}\) divided by \(N\) converges to
\(D+r C_r(a_r)=C(a)\) at pseudo-dimension \(1/r\).
For \(r=0\), \(E_b^{(0)}=E_b^{\log}\) is continuous and strictly
convex on \([0,D]\), continuously differentiable on \((0,D)\), and
\begin{equation}\label{eq:geocubic}
 E_b^{\log}(\delta)\sim \frac{2}{3bJ^2}\delta^3
 \quad(\delta\downarrow0),\qquad
 \lim_{d\to\infty}d\,\kappa_{b,d}=\frac{2}{3bJ^2}.
\end{equation}
At the other endpoint, with \(m_\infty=\E e^{Z_\infty}\)
from the logarithmic recursion forbidding all reference edges,
\begin{equation}\label{eq:farlog}
 E_b^{\log}(D)-E_b^{\log}(D-u)
 =u\left(\log(1/u)+1+\log(m_\infty^2/2)\right)+o(u).
\end{equation}
\end{theorem}

For comparison with \cite[eqs.~(1.3)--(1.5)]{High}, the constant
\(C(a)\) just stated agrees with their \(F_b(r)\) for every
\(r>0\). Indeed the clipped messages at bound \(A\) there are the
ones used in Lemma~\ref{lem:base}, with \(d=1/r\).
The tail bound and uniqueness imply convergence as \(A\to\infty\),
with all moments, so their edge term tends to \eqref{eq:optconstant}.
Their other term is \(A\E(b-P)_+\) for a Poisson variable of mean
\(\E(A+X_A)_+^d\), where \(X_A\) is the clipped message.
This mean is at least \(c A^d\) by Lemma~\ref{lem:tail} and its
positive mass bound. The term thus vanishes.

The result applies to the iterated limit with sample size first,
in the sense of a limit superior of the displayed error followed
by the high-dimensional limit. Indeed a positive iterated upper
limit would give a sequence of arbitrarily large sizes at each of
a sequence of increasing dimensions violating the joint result.
The cubic equivalent concerns the limiting profile.

D'Achille, Goldman, Grotto, Mattesini and Trevisan
\cite[Theorems~1.1, 1.4, 1.5 and 7.1]{High} proved the comparison
of unconstrained one-sample optimal costs on tori at fixed
\(0<r<1\), and expansions for small powers through second order
under their hypotheses. The corresponding two-sample assignment
problem has a different completion mechanism. Their earlier work
\cite{Two} treats every fixed positive ratio on Euclidean tori
for that problem. Here the geometric sample consists of a single
cloud. We obtain the constrained curve in the one-sample problem.
Even for the original optimum this extends the fixed-ratio
comparison to \(r\ge1\) and to connected factors of degree above
two, both discussed in \cite[\S11, p.~62]{High}.

We use the logarithmic tree and the local geometric comparison
of \cite[Lemma~2.2 and Proposition~8.3]{High}, with details for
our joint limit. For the global step we take up their suggestion
of moving defects via already matched vertices. We need to avoid
an entire forbidden factor selected from the same sample. The
completion estimate in Section~\ref{sec:georepair} does so uniformly
over forbidden graphs of bounded degree.

\subsection{The logarithmic tree}

Use the Poisson tree with volume labels of intensity \(\dd u\) on
\((0,\infty)\) and edge costs \(x=\log u\), of intensity
\(g(x)\dd x=e^x\dd x\) on \(\R\). In a sum over edges the expected
incident negative part, even without selection, is
\(\int_{-\infty}^0(-x)e^x\dd x=1\).
Define \(C,D(p_0)\) and \(E_b^{\log}\) by the tree formulas of
Section~\ref{sec:finite} with these costs, using \(p_0\) for a
fractional rule. Here the symbol \(D\) without an
argument still denotes \(b/2\).

For the unperturbed recursion \(G(x)=m e^x\), \(m=\E e^X\).
The variable \(G(X)\) has the gamma distribution of shape \(b\)
and rate one, by Poisson counting. Thus \(m=\sqrt b\), and this
description constructs the law. The conditional-copy proof of
Lemma~\ref{lem:base} applies with \(r=G\). Indeed its count identities
use \(z(x)=\int e^{x+y}e(y)\dd y\) and its integral bound is again
\(\int p_b(G(x))G'(x)\dd x=b\).
The law is endogenous, meaning that the root message is a function
of the lengths. The gap insertion and comparison of
Lemmas~\ref{lem:insert}--\ref{lem:unique} apply unchanged, with
integrability at the negative end supplied by the preceding integral.
For insertion, sample the independent branch with volume label
uniform on \((0,R)\). Its log cost then has density
\(e^x/R\) on \(x<\log R\), and the likelihood ratio in
Lemma~\ref{lem:insert} is the number of volume labels below \(R\)
divided by \(R\).
The constants and kernel are
\begin{equation}\label{eq:logconstants}
 \Zc=b,\qquad K(x,\dd y)=\pi(\dd y)=e^y\mu(\dd y)/\sqrt b,
 \qquad \beta=2b .
\end{equation}
Indeed under \(\pi\), \(G(X)\) has gamma shape \(b+1\).

For clarity we verify the modifications of the charged argument on
this unbounded cost space. In the fixed point construction of
Lemma~\ref{lem:triple}, clip both ends of the two updated coordinates
to \([-M,M]\), including at infinite price. Candidate costs below
\(-R\) have incidence at most \(e^{-R}\), and for bounded messages
costs above \(2M\) are immaterial to the clipped statistics except
for the original ranks. For those ranks the omitted probability
tends to zero by their almost sure finite determination from the
original point process and the fixed \(X\)-marginal. This proves
the continuity needed for the capped fixed point. With \(m_1=\E e^Y\)
at such a fixed point, on the interior both survivals lie between
\(p_b(m_1e^x)\) and \(p_{2b}(m_1 e^x)\). Consequently
\[
 m_1\le e^{-M}+\int_0^\infty p_{2b}(m_1 t)\dd t
      =e^{-M}+2b/m_1,\qquad
 m_1\ge\Prob(Y>0)\ge p_b(m_1).
\]
Thus \(m_1\) is bounded above and away from zero. These inequalities
give all positive exponential moments of \(Y,Z\) uniformly, and
negative tails \(O(e^{-bt})\) at \(-t\). To pass to the limit one
may omit candidates of cost above \(R\) below a fixed score ceiling
\(s_0\) at probability cost at most
\(\int_R^\infty e^t\Prob(Y>t-s_0)\dd t=o(1)\). For any real-valued
uncapped solution \(m_1\) is finite, since otherwise infinitely
many raw scores would lie below each threshold even after removing
the \(b\) old points. The order argument of
Proposition~\ref{prop:field} uses only stationarity and the change
in one rank. It therefore applies before imposing moment bounds.
Its classification at zero uses in addition only the positivity
of the intensities on bounded open score intervals, valid here too.
At positive price the order is automatic. The same uniform bounds
as above apply to every \emph{ordered} uncapped solution, including
the one at zero price. At zero the additional laws
\(Y=X-c,\ Z=X+c\) for \(c>0\) have
\(\E e^Y=e^{-c}\sqrt b\) and \(\E e^Z=e^c\sqrt b\).

For the ordered laws the rest of the proof of
Proposition~\ref{prop:field} applies. In particular
the conditional laws for the distinguished, upper and lower points
are as in Section~\ref{sec:scale} with the exponential intensity.
The support and recovery events there have positive probability
because the density is everywhere positive and the tests excluding
upper points have finite intensity. For instance, in the recovery
of \(\lambda-Z\) take all lower points with log costs in
\((0,1)\) and bounded paired marks, and use a sufficiently large
parent type as before. The nonreference threshold
identity \eqref{eq:recoverY} has floor \(X_1+X_2\) here, since
the joining cost runs through all of \(\R\). At zero price the
two-sided comparison holds for every pair. All rank and selected-edge
costs are integrable, since selection implies \(x<Y+Y'\) and the
positive exponential moments are finite. In particular the factor
forbidding all old edges gives a finite value at \(D\).
The compactness and convexity argument after \eqref{eq:var}
uses cutoffs \([-R,R]\), with omitted mass below \(-R\) at most
\(e^{-R}\) and negative cost omitted at most \((1+R)e^{-R}\).
It gives continuity, and the argument of Section~\ref{sec:prices}
gives strict convexity and a unique length-measurable binary factor
realizing each quota. For every such factor, the expected incident
sum of \(U^\sigma\) is finite at every \(\sigma>0\), by the same
threshold test and exponential moments.

\subsection{Perturbation on the logarithmic tree}

The convention in \eqref{eq:q} now uses \(g(t)=e^t\) for all
real \(t\). With the notation of Sections~\ref{sec:scale}
and~\ref{sec:ode} one obtains the exact formulas
\begin{align}
 q&=b\,\E_{\pi\otimes\pi}(e^{A+A'}-1)_+,\label{eq:qlog}\\
 U_s(x,u)&=G(x)\E_\pi(e^{A-su}-1)_+,\notag\\
 L_s(x,u)&=(b-1)\E_\pi(1-e^{-(W+\lambda-su)_+}).\notag
\end{align}
The two copies in the first line have independent tilted type laws.
For the second line, for example, factor \(e^{x+X}\) out of the
upper gap integral and use the formula for \(\pi\).

We have \(q\to0\) as before. Take \(s=q+\sqrt\lambda\). The proof
of Lemma~\ref{lem:slack} gives
\[
 \E_\pi\min(A_+,1)^3=O(s^3).
\]
In detail, use \(x\in[1,2]\) for every opposite type \(y\), since
there is no lower endpoint to the joining cost. The same
set \(D\) of good marks used in that proof has probability bounded
away from zero by the two-good-halves test. For \(x\) in this interval
the distinguished child is good with probability bounded below,
the near upper point has intensity at least \(cu\), and the forbidden
upper set has intensity at most \(e^2\E e^Y\). The joining density
is at least \(e^y\) on the insertion interval. Integrating
\eqref{eq:gapslack} therefore gives the claimed bound with tilted
weight \(e^y/\sqrt b\).

The unscaled \(A_+\) has bounded moments of all orders under \(\pi\).
In fact \(\sup_\lambda \E_\pi e^{r_0 A_+}<\infty\) for each
\(1<r_0<b+1\), since the relevant expectation under \(\mu\)
is bounded using \(e^{r_0Y-(r_0-1)X}\), Hölder's inequality and the
negative tail bound for \(X\). Hence the truncated third moment
gives \(\E_\pi(A_+/s)^{5/2}=O(1)\), by the factorization in
Lemma~\ref{lem:mom}. Taking \(r_0=19/10\) gives
\[
 \sup_{\lambda\ \mathrm{small}}
  \E_\pi\big[(A_+/s)^{11/10}e^{A_+}\big]<\infty ,
\]
since \((11/10)/(5/2)+10/19<1\). For the upper points in
\eqref{eq:W}, the corresponding sum of scaled positive
\(11/10\)-powers is bounded in expectation by
\[
 \E_\pi[G(X)]\,\E_\pi[(A_+/s)^{11/10}(e^{A_+}-1)].
\]
The distinguished child has law \(\pi\) in type. Thus
\(\E_\pi(W_+/s)^{11/10}=O(1)\), and both signed variables scaled
by \(s\) are tight by \(A+W\ge0\).

These estimates justify the rate limits of Lemma~\ref{lem:rates}
directly in \eqref{eq:qlog}. For instance
\(s^{-1}(e^{A-su}-1)_+\) on bounded \(u\)-sets is bounded by
\(C(1+A_+/s)e^{A_+}\), which is uniformly integrable by the
strict Hölder inequality just used. For \(q/s\) use the two terms
from \((A_++A'_+)e^{A_++A'_+}/s\), with independent factors.
The lower rate uses \(1-e^{-x}\le x\) for \(x\ge0\).
Thus the rates have the \(O(s)\) integral bounds, and on convergence
of the scaled marks to the product limits in that lemma the limits
are exactly \eqref{eq:rates} and \eqref{eq:rateq}. Since \(K\)
is now constant in type, the two conditional comparison equations
\eqref{eq:Fs}--\eqref{eq:Is} give those product limits by the same
weak convergence argument as in Lemma~\ref{lem:ident}. Its remaining
proof and Section~\ref{sec:cubic} apply without a change. Substitution
of \eqref{eq:logconstants} in \eqref{eq:constant} gives the first
assertion in \eqref{eq:geocubic}.

The second assertion in \eqref{eq:geocubic} follows independently
from Theorem~\ref{thm:high}. This comparison uses the two coefficient
formulas and requires no interchange of the small-quota and
high-dimensional limits.

For \eqref{eq:farlog}, integrating the old-edge and charged
tests against \(e^x\dd x\) gives
\[
 e^\lambda(b-q(\lambda))=
 \E\exp\big(\min\{\lambda+X+X',Z+Z'\}\big)
 \longrightarrow (\E e^{Z_\infty})^2.
\]
Indeed the first entry tends to \(+\infty\) in probability, the
second converges in law by continuity at infinite price, and the
exponentials are uniformly integrable by the positive exponential
moments. The original log-cost space has no finite lower endpoint.
This is why retaining an extremely cheap edge contributes at order
\(e^{-\lambda}\). Inverting \(u=(b-q(\lambda))/2\) gives price
\(\log(1/u)+\log(m_\infty^2/2)+o(1)\), and integration proves
\eqref{eq:farlog}.

\section{Geometric completion with forbidden edges}\label{sec:georepair}

The cost of joining the last few path ends directly can dominate
the entire construction. If a fraction \(w\) of the vertices
is left, edges with volume labels of order \(1/w\) already give a
bound of order \(w^{1-r}\) per vertex for the power cost. This
bound ceases to tend to zero at \(r=1\), as discussed in
\cite[\S11, p.~62]{High}. We use existing edges to move the
unsatisfied incidences. First we work up to volume \(e^h\), with a
bounded number of moves per augmentation. The remaining endpoints
are so sparse that we can afford many moves for a single pair.
We carry them along a tree in a grid, using a local edge at each
step. The construction is uniform in the forbidden graph.

We retain \eqref{eq:size} and write \(G_t=\{e:U_e\le t\}\).
Constants may depend on the fixed degree, the fixed bound on
forbidden degrees and the desired moment exponent in the edge cost.
They are independent of the sample size and dimension. In particular
\(N^{-1}e^{Ch}\to0\) for every fixed \(C\).

\subsection{Expansion for sparse induced subgraphs}

We need two properties of the geometric graph. A large set spanning
few edges must have many neighbors. A much smaller set, even if
chosen after seeing the graph, cannot span many edges per vertex
once a few exceptional vertices are set aside. The two sizes are
separated by \(N\), so the assertions are compatible.

\begin{lemma}\label{lem:fourier}
For sufficiently large \(h\) the Fourier transform of uniform
probability measure on a Euclidean ball centered at zero in
\(\R^h\) is bounded below by \(-e^{-h/60}\), uniformly in the
radius and frequency.
\end{lemma}
\begin{proof}
After scaling and rotation the transform is
\[
 f(t)=\frac{\int_{-1}^1 e^{itx}W(x)\dd x}{\int_{-1}^1 W(x)\dd x},
 \qquad W(x)=(1-x^2)^m,\qquad m=(h-1)/2 .
\]
It is real and even. Integrating the derivative of
\((1-x^2)W(x)\) by parts gives
\(tf''+(h+1)f'+tf=0\). Thus \(y=t^{(h+1)/2}f(t)\) satisfies
\[
 y''=\left(\frac{h^2-1}{4t^2}-1\right)y .
\]
Near zero both \(y\) and \(y'\) are positive. They stay positive
through \(t=h/3\), since \(y''\ge0\) while \(y\ge0\) on this
interval.

Take \(k=\lfloor h/36\rfloor\). Differentiating successively gives
\(W^{(k)}=(1-x^2)^{m-k}P_k(x)\) with \(P_k\) of degree \(k\)
and leading coefficient \((-1)^k\prod_{j=0}^{k-1}(2m-j)\).
Indeed \(P_0=1\) and
\(P_{j+1}=(1-x^2)P_j'-2(m-j)xP_j\).
Integrating by parts \(k\) times, with no boundary terms, gives
\[
 \int_{-1}^1 (1-x^2)^{m-k}P_k(x)^2\dd x
   =\int_{-1}^1 P_k W^{(k)}\dd x
   \le k!h^k\int_{-1}^1 W\dd x.
\]
The integrals of \((1-x^2)^{m-k}\) and \(W\) on this interval
are both of order \(h^{-1/2}\), by an upper Gaussian bound and
restriction to \(|x|\le h^{-1/2}\) for a lower bound.
Cauchy--Schwarz followed by \(k\) integrations by parts in \(f\)
therefore gives, for \(t\ge h/3\),
\[
 |f(t)|\le C t^{-k}\sqrt{k!h^k}
 \le C(3\sqrt{k/h})^k\le C\,2^{-k}\le e^{-h/60}
\]
for all sufficiently large \(h\).
\end{proof}

For a graph on the sample write \(e_t(S)\) for the number of its
\(G_t\)-edges within \(S\), and \(N_t(S)\) for all neighbors of
vertices of \(S\), allowing vertices of \(S\) themselves.

\begin{lemma}\label{lem:pack}
Fix an integer \(M\ge2\) and put \(K=5M+20\). There are constants
\(0<a<1/1000\), \(T>1\) and \(C<\infty\) such that, except on an
event of probability at most \(C e^{Ch}/N\), both of the following
hold simultaneously at every dyadic \(T\le t\le e^h\).
\begin{enumerate}
\item If \(|S|\ge Nt^{-M-1}\), then
\[
 e_t(S)\ge t^{1-10a}|S| \quad\text{or}\quad
 |N_t(S)|\ge t^a|S|.
\]
\item There is \(D_t\) of size at most \(Nt^{-M-2}\) such that
\(e_t(W)\le t^{1-20a}|W|\) for every \(W\) disjoint from \(D_t\)
with \(|W|\le t^K\).
\end{enumerate}
\end{lemma}
\begin{proof}
We prove the first assertion for every fixed \(0<a<1/1000\).
Below, \(T\) may be increased after \(a\) is chosen. Put
\[
 v=t/N,\qquad R=(v/v_h)^{1/h},\qquad \theta=t^{-a}.
\]
Here \(R=o(1)\) on the torus and \(hR=o(1)\) in the cube, uniformly
over the indicated scales. In the latter case embed the cube in
a torus of side \(1+2R\). This does not create extra pairs at
distance at most \(R\). Write \(\Omega\) for the sampling domain,
of volume one, and use ordinary volume on the ambient torus.
In both cases the ball has volume \(v\). Denote averaging on this
ball by \(P\). For any measurable \(A\subset\Omega\),
Parseval and Lemma~\ref{lem:fourier} give
\begin{equation}\label{eq:posgeo}
 \int_A P\ind_A\ \ge\ \|P\ind_A\|_2^2-e^{-h/60}(1+e^{-h/60})|A|.
\end{equation}
Indeed each eigenvalue \(z\) belongs to \([-e^{-h/60},1]\), and
\(z^2-z\le e^{-h/60}(1+e^{-h/60})\). The norm here uses the
whole ambient torus.

Call a location good if its ball has at least \(\theta v\) volume
in \(\Omega\). All locations on the unit torus are good. For the
cube, if a location has \(j\) coordinates within \(R\) of a face,
at least \(2^{-j}\) of its ball lies in the cube, by reflection.
For a uniform location \(j\) has binomial law of mean \(2hR=o(1)\).
The probability of \(j>a\log_2 t\) is at most \(t^{-M-5}\) for
large \(h\), uniformly in \(t\), by the binomial upper bound
\((2ehR/l)^l\) at \(l=\lfloor a\log_2 t\rfloor+1\).
With failure probability at most \(\exp(-cNt^{-M-2})\), fewer
than \(Nt^{-M-2}\) sample locations are bad.

Fix \(s\) with \(sN\) an integer and \(t^{-M-1}\le s\le1\).
Suppose a set \(S\) of \(sN\) vertices violates both alternatives.
Remove bad locations and vertices of induced degree greater than
\(t\theta^9\). At least \(sN/2\) vertices remain, since the second
removal loses at most \(2\theta sN\). Write \(I\) for the remaining
set of indices. Its maximum induced degree is at most \(t\theta^9\).

First we use a small number of indices to locate the neighborhood.
Start with \(D=\varnothing\). As long as possible choose a point
of \(I\) whose ball adds at least \(\theta v/2\) volume in
\(\Omega\setminus D\), adding the intersection of its ball with
\(\Omega\) to \(D\). At every step all sample locations in \(D\)
belong to \(S\cup N_t(S)\). There are at most \(2sN/\theta\) of
them. Except with probability \(\exp(-c sN)\), the construction
stops with
\begin{equation}\label{eq:seeds1}
 |D|\le 16s/\theta,\qquad
 \#\{\text{recorded centers}\}\le 32sN/(t\theta^2).
\end{equation}
To see this, take the first crossing of the volume bound if it
occurs. The set of centers then has at most
\(1+32sN/(t\theta^2)\) elements. For any fixed index set of this
size or smaller, condition only on its locations. Its union of balls
in the domain is determined. If the volume exceeds \(16s/\theta\),
the conditional mean of the count of other points in the union is
at least \(8sN/\theta\), since fewer than \(N/2\) centers are used.
The lower-tail bound is \(\exp(-c_1 sN/\theta)\).
The number of candidate index sets is at most
\(\exp\{C_M sN\log(t)/(t\theta^2)\}\), using
\(\sum_{i\le k}\binom Ni\le(eN/k)^k\) for \(1\le k\le N/2\).
Here \(sN/t\to\infty\) uniformly. Increasing \(T\) gives the claim,
including the bound on the number of centers by volume decrease
of the complement. If the volume threshold exceeds one there is
no crossing and the same conclusion holds deterministically.

By goodness and the stopping rule, all points of \(I\) lie in
\[
 A_0=\{x\in\Omega:P\ind_D(x)\ge\theta/2\},
 \qquad |A_0|\le 2|D|/\theta\le 32s/\theta^2 .
\]
For any measurable \(A\subset A_0\) of volume \(w\ge s/16\),
self-adjointness and Cauchy--Schwarz give
\[
 \|P\ind_A\|_2^2\ge
 \frac{(\int_D P\ind_A)^2}{|D|}
 \ge \frac{\theta^2 w^2}{4|D|}\ge c_2\theta^3 w .
\]
In this use \(D\) has positive volume. As \(t\le e^h\) and
\(3a<1/60\), \eqref{eq:posgeo} implies that
\[
 H_A=\{x\in A:P\ind_A(x)\ge c_3\theta^3\}
 \quad\text{has volume at least }c_3\theta^3 w
\]
for an absolute \(c_3>0\), using \(0\le P\ind_A\le1\).

We now shrink \(A\), starting at \(A_0\), by a second encoding
in the spirit of the Kleitman--Winston method \cite{Sam}.
While \(w\ge s/16\), if \(H_A\) contains a point of \(I\), record
the smallest such index and discard its ball from \(A\).
Otherwise discard \(H_A\). The second operation loses no index in
\(I\). The first removes at least \(c_3\theta^3 v\) in volume and
at most \(1+t\theta^9\) points of \(I\). Both operations have a
positive lower bound on the volume removed until stopping.
Thus we record at most \(C sN/(t\theta^5)\) additional indices.
For large \(T\) the total number of indices of \(I\) lost is at most
\(sN/8\), since \((1+t\theta^9)/(t\theta^5)\to0\).

The final set of volume below \(s/16\) is determined by just the two
unordered index sets and their locations. The first determines \(D\)
by union. To replay the second procedure, substitute the second list
for \(I\). Whenever the original test found a point, its smallest
eligible index is on the list, and when it found none the list has
none either. Induction recovers the entire sequence. For arbitrary
proposed lists outside the stated size or volume conditions we
may return the empty set. All tests are measurable by integration
and finite recursion. Conditional on the locations of a fixed pair of
lists, the number of other sample points in the resulting set is
dominated by a binomial variable of mean \(sN/16\). At least \(sN/4\)
would have to lie there, even after excluding both lists. This has
probability at most \(\exp(-c_4sN)\), whereas the number of pairs
is at most \(\exp\{C_M sN\log(t)/(t\theta^5)\}\). Increasing \(T\)
again and summing the bounds over integer values of \(sN\) proves
the first assertion with failure probability \(O(\exp(-cNt^{-M-2}))\).

For the second assertion put \(J_0=K+M+8\). Choose a fixed integer
\(m\) sufficiently large in terms of \(J_0\), and then choose \(a\)
as above with \(40ma<1\). Let \(W_{2m}\) count closed walks of length
\(2m\) with specified starting time, allowing repeated edges.
We claim
\begin{equation}\label{eq:return}
 \E W_{2m}\le C_m N t^{2m-J_0},\qquad
 \operatorname{Var}(W_{2m})\le C_m N t^{4m}.
\end{equation}
For each equality pattern of the vertices in a walk let \(q\) be
the number of distinct vertices and \(j=2m-q+1\). A spanning tree
bound gives a contribution at most \(N^q v^{q-1}=Nt^{2m-j}\)
by integrating the points one at a time. This suffices if
\(j\ge J_0\).

For \(j<J_0\), split the closed walk at repetitions into simple
cycles, permitting a traversal of an edge and its reverse as a cycle
of length two. There are at most \(j\) cycles, since their union is
connected and \(l\) cycles of total length \(2m\) have at most
\(2m-l+1\) vertices in such a union. One cycle has length
\(q_0\ge 2m/J_0\). Keep a path of \(q_0-1\) of its edges in the
spanning tree and impose also the closing edge. The spanning tree
bound acquires an additional factor at most
\[
 \Prob\big(\|V_1+\cdots+V_{q_0-1}\|\le1\big),
\]
where the \(V_i\) are independent uniform unit-ball vectors.
In the cube this is an upper bound by dropping restrictions that the
path stays in the cube. On the torus the increments lift without
wraparound since \(2mR=o(1)\).

The density of a uniform unit-ball vector is bounded above by
\(C\sqrt h\) times that of a centered Gaussian of covariance
\(h^{-1}\mathrm{Id}\), by evaluating the Gaussian at the boundary
and using Stirling's formula. For the sum of \(l=q_0-1\) such
Gaussians, volume times maximum density bounds the probability by
\(v_h(h/(2\pi l))^{h/2}\). The required factor is therefore at most
\[
 (C\sqrt h)^l(C'/\sqrt l)^h\le e^{-J_0 h}\le t^{-J_0},
\]
choosing \(m\) large first and then \(h\) large, with
\(2m/J_0-1\le l\le2m\). This proves the mean bound. Walks on disjoint
index sets are independent. Two intersecting walks have connected
union, to which the spanning tree bound applies with at most \(4m\)
vertices. Summing over their finitely many patterns proves the
variance bound.

Except with probability \(C_m t^{2(K+M+4)}/N\), by Chebyshev and
\eqref{eq:return} we have
\(W_{2m}\le Nt^{2m-K-M-4}\), for sufficiently large \(T\).
Discard vertices starting at least \(t^{2m-K-1}\) closed walks
each. Their number is at most \(Nt^{-M-3}\). On any nonempty set
\(W\) of at most \(t^K\) remaining vertices, the trace of the
\(2m\)-th power of its induced adjacency matrix is at most
\(t^{2m-1}\). This trace is at least the \(2m\)-th power of the
average degree, by the Rayleigh quotient of the constant vector.
The average degree is therefore at most \(t^{1-1/(2m)}\), which
proves the second assertion. Summing over \(O(h)\) dyadic scales
gives the stated exceptional probability.
\end{proof}

\subsection{Short augmentations}

Recall the copies used in Section~\ref{sec:finite}. We work either
with ordinary matchings or with tours on a fixed number \(l\) of
copies of each point. For a matching take \(l=1\) and require \(N\) even. All base edges
must be simple after projection, and all additions must avoid a
given base graph \(B\) of bounded maximum degree. In particular
links between copies of the same point are excluded. At each copy
the target degree is \(b_0=1\) or \(2\), respectively. The deficit
is \(k=b_0lN/2-|H|\), the number of edges still needed.

\begin{lemma}\label{lem:geomove}
On the event of Lemma~\ref{lem:pack}, at scale \(t\), a matching
or a path forest of deficit \(k\) can be changed into one of the
same kind of deficit at most \(C Nt^{-M}\), using \(O(k)\)
additions from \(G_t\) and \(O(k)\) deletions. All projection and
forbidden-edge requirements are respected. All constants may
depend on \(M,l\) and the bound on forbidden degrees.
\end{lemma}
\begin{proof}
Put \(A=\lceil t^M\rceil\). In the tour case we temporarily permit
cycles of length at least \(A\) on the copies. A cycle costs one
deletion to open later. This relaxation will let us combine two
local modifications whose supports are far apart along an old path,
even if they use the same path.

Fix a current graph \(H\) with \(k>Nt^{-M}\), and put
\[
 L=\left\lceil 4(M+1)/a\right\rceil,\qquad F=\lfloor t^{a/2}\rfloor .
\]
We will increase the number of edges by one using at most \(2L+1\)
additions and \(2L\) deletions. Suppose no such increase is possible.
A vertex of degree below \(b_0\) is called free. Let \(S_0\) contain
one free copy per base point having one, omitting the exceptional
base points \(D_t\). Then \(|S_0|\ge k/l-|D_t|\ge Nt^{-M}/(2l)\)
for sufficiently large \(T\). For \(i\le L\) we will keep a set
\(S_i\) of distinct free positions, one per represented base point
outside \(D_t\). Each position \(u\) comes with a witness consisting
of \(i\) moves from \(H\), ending with \(u\) free. These witnesses
represent separate possibilities. Include the starting position and
all vertices touched by moves in the support of a witness, of size
at most \(1+3i\).

Here is one move. At the free copy \(u\), consider an adjacent base
point in \(G_t\). Exclude the base points already touched by this
witness, the forbidden neighbors, and all current neighbors of the
base point of \(u\) in the projected graph. In the path case also
exclude the opposite end of the same path. At most \(C_L\) base
points are excluded. Take a copy \(v\) of the proposed point.
If \(v\) is free we can join it to \(u\) and increase the edge
count, contrary to the supposition. If it is full, add \(uv\)
and remove an edge \(vw\). In a matching it is the unique edge.
On the same path cut toward \(u\). On another path or on a cycle
either cut works. These choices create no new cycle and leave
\(w\) free. As \(v\) was untouched, \(vw\) was an edge of \(H\).
In particular any base point of \(w\) can arise from at most
\(b_0 l\) distinct base points of \(v\).

We require at most \(F\) children per witness in the next set, each
child extending its parent's witness by one move. Under this rule
each base point occurs in the supports of at most \(C_l F^i\)
witnesses at stage \(i\). Indeed the initial multiplicity is at
most one. Old occurrences have at most \(F\) continuations each.
New occurrences as \(w\) have multiplicity at most one since base
points in the new set are distinct. As \(v\) they have multiplicity
at most \(b_0 l\), since the corresponding points of \(w\) are its
distinct neighbors in the projection of \(H\). This proves the
bound by summation for \(F\ge2\).

Consider any subset \(S\subset S_i\), identified with its base
points. We claim
\begin{equation}\label{eq:geothin}
 e_t(S)<t^{1-10a}|S|\qquad(S\ne\varnothing).
\end{equation}
Enlarge each support to include all copies of its base points.
If two enlarged supports have graph distance greater than \(A\)
in \(H\), their witnesses can be performed together. The edits
involve disjoint base points, so both terminal positions are free.
An edge between these positions, if in \(G_t\) and allowed by \(B\),
could be added as well. There is no previous edge between these
base points. No cycle of length less than \(A\) can result. In fact
a new short cycle using both supports would have to travel from
one to the other along edges of \(H\) at least once, since only
the final joining edge crosses directly. A short cycle using just
one support would already occur after its own witness alone.
Thus any edge counted in \(e_t(S)\) outside \(B\) must come from
two enlarged supports within distance \(A\) in \(H\).

Partition each path or cycle of \(H\) into consecutive blocks of
\(A\) vertices, allowing the last one to be shorter, also using
single blocks for short components. For each block take it together
with the two preceding and two following blocks in the same
component, cyclically on cycles. Two vertices at distance at most
\(A\) lie together in at least one of these unions. For each union
list the positions of \(S\) whose enlarged supports meet it.
The sum of the list sizes is at most \(5l(1+3L)|S|\), while every
individual list has size at most
\[
 5A C_l F^i\le t^K
\]
by \(i\le L\), \(K=5M+20\) and a sufficiently large choice of \(T\).
The second part of Lemma~\ref{lem:pack} bounds the number of edges
in these lists by \(5l(1+3L)t^{1-20a}|S|\) in total. Adding the
\(O(|S|)\) possible edges of \(B\) proves \eqref{eq:geothin}.

For \(i<L\), suppose \(|S_i|\ge |S_0|\). Each subset \(S\)
of at least half its size has \(|S|\ge Nt^{-M-1}\). The first
part of Lemma~\ref{lem:pack} and \eqref{eq:geothin} yield at least
\(t^a|S|\) distinct neighboring points. Excluding at most
\(C_L|S|\) of them as in the move, choosing one move for each
remaining neighbor, and omitting exceptional terminal points leaves
at least
\[
 \frac{(t^a-C_L)|S|}{b_0 l}-|D_t|> F|S_i|
\]
distinct possible terminal base points for the witnesses of \(S\).
Choose a maximal family of moves with distinct terminal base points
outside \(D_t\) and at most \(F\) children per parent. Fewer than
half the parents can have fewer than \(F\) children. Otherwise
all the possible terminal points of these parents would already
be used, contradicting the last inequality. Thus
\(|S_{i+1}|\ge F|S_i|/2\ge t^{a/3}|S_i|\) for large \(T\).
Iteration gives \(|S_L|>N\), a contradiction.

Repeat the resulting augmentation until the deficit is at most
\(Nt^{-M}\). In the tour case the cycles are disjoint and each
has length at least \(A\). Break each by deleting an edge, at
most \(lN/A\) deletions. If the initial deficit was already at most
\(Nt^{-M}\), no move was needed. This proves the lemma.
\end{proof}

\subsection{Routing the last free ends}

In the next lemma the initial edges have \(U_e\le e^h\). Direct
links between the last few free ends could be arbitrarily expensive.
Instead each step moves an end into the next cell by deleting one
short edge. We need a supply of distinct edges for these steps,
including in the vicinity of cells containing few or no points.

\begin{lemma}\label{lem:grid}
Fix \(\sigma\ge1\). There are a constant \(C_\sigma>0\) and a
nonnegative sample variable \(Z_{N,h}\) with
\(\|Z_{N,h}\|_{L^p}\to0\) for every fixed \(1\le p<\infty\)
such that the following holds simultaneously for all \(H,B\)
as in Lemma~\ref{lem:geomove} with \(H\subset G_{e^h}\)
after projection. From deficit \(k\) one can reach a complete
matching or one tour with simple projection and no new forbidden
base edges. The sum of the number of deletions and the total
\(U_e^\sigma\) of the additions, divided by \(N\), is bounded by
\begin{equation}\label{eq:gridbound}
 e^{C_\sigma h}(k/N)^{1-1/h}+Z_{N,h}.
\end{equation}
\end{lemma}
\begin{proof}
The case \(k=0\) for matching needs no additions. Use representatives
in the unit cube also on the torus. Put
\(\rho_0=\sqrt h\,N^{-1/h}\) and choose a power of two \(m\)
such that \(4\le N^{1/h}/m<8\). Subdivide into \(m^h\) cells of side
\(1/m\). Their diameters are at most \(8\rho_0\) and the old
edges have length at most \(C\rho_0\), by Stirling's formula for
\(v_h\). Length estimates use the original metric, including across
the seam on the torus.

Regard each missing incidence as a separate end, two at a singleton
in the path case. Initially each end is tagged with its own cell.
In each cell join ends greedily, on different paths for a tour,
respecting simplicity after projection and avoiding \(B\).
After this there are at most \(c_0\) ends per cell, where \(c_0\)
depends only on \(l\) and the forbidden degree bound. Indeed, given
one end, at most two belong to its own path, and the excluded base
points consist of its own point and boundedly many neighbors in
\(B\) or the current projection, with at most \(2l\) ends each.
The same bound holds for any set of tags processed together.
All edges now present have length at most \(C\rho_0\).
Call the resulting graph \(H_1\).

We allocate \(q_h=C_1(h+1)\) spare full vertices to each cell.
Here \(C_1\) is a sufficiently large fixed integer, specified by the
uses below. They will be centers of moves, and any two will have
distance greater than two in the graph \(H_1\).
For a cell \(x\) let \(j(x)\) be the least \(j\ge0\) such that
its dyadic ancestor of side \(2^j/m\) contains at least
\(D(h+1)2^{jh}\) sample points, counting base points. Choose the
fixed integer \(D\) larger than \(c_0+64C_1\). The top cell
qualifies for large \(h\) because \(N/m^h\ge4^h\). Each required
center can be taken in the indicated ancestor.

Here is a proof of this allocation. In an ancestor that qualifies
there are at least \(64q_h2^{jh}\) full copies, by the bound on
ends per cell. Satisfy requests in order of increasing \(j(x)\),
assigning a disjoint packet of 64 full copies for each center
requested. Earlier packets intersecting the current ancestor lie
inside it and were requested by its descendant cells, by nesting.
The count therefore suffices for all packets. Choose one vertex
independently and uniformly from each packet. For any conflicting
pair from distinct packets at graph distance at most two in
\(H_1\), the event of selecting both has probability \(64^{-2}\).
Each event shares a packet with at most \(2\cdot64\cdot4\) others,
as the maximum degree in \(H_1\) is two. The symmetric Lovász
local lemma applies since \(513e/64^2<1\). This gives the
simultaneous choice. In particular the incident edges of any unused
center will still be its edges in \(H_1\). Only a used center
deletes an edge. An unused center cannot be the other end of such
an edge and, being full, cannot be an end used for joining.

Take a tree in the face-adjacency graph of cells spanning all the
cells still tagged, allowing extra cells. If \(s_0\ge1\) cells are
tagged, the tree can be taken with at most
\begin{equation}\label{eq:gridtree}
 C h m\,s_0^{1-1/h}
\end{equation}
vertices. To see this, at level \(j\) of the dyadic subdivision
from the top, with \(2^{jh}\) cells, use one representative base
cell for each region containing a tag. Join the representative to its
parent's by a grid path of length at most \(2hm\,2^{-j}\).
Sum over \(1\le j\le\log_2 m\), with at most
\(\min(s_0,2^{jh})\) paths at level \(j\), splitting at
\((\log_2 s_0)/h\). The geometric sums give \eqref{eq:gridtree}
on taking a spanning tree of the union. For a single marked cell use a
single vertex. The degree of this tree is at most \(2h\). If there
are no tags, the matching is complete.

Root this tree at a cell and process it from the leaves up. At each
cell combine the local ends and all ends passed to it by its
children, joining greedily as before. At most \(c_0\) remain.
For each remaining end \(u\) use a fresh center \(v\) allocated to
the parent cell. Add \(uv\), cut \(vw\) as in
Lemma~\ref{lem:geomove}, and tag the resulting free incidence at
\(w\) with the parent cell. There are at most a fixed number of
unusable centers for any \(u\). We exclude all copies of its own point,
its forbidden neighbors and its current projected neighbors.
Choosing a center on the same path causes no difficulty because we
cut toward \(u\). This operation moves just one missing incidence.
Even if \(w\) already had a free incidence, its earlier tag is
retained. Each parent receives at most \(2hc_0\) moves, so a
sufficiently large \(C_1\) permits these choices and leaves any
fixed number of unused centers required at the root.

For a matching the remaining root ends are even in number. To join
any pair, split a fresh matched edge at a root center and join its
two ends to the pair, choosing the edge away from the pair and
their forbidden neighbors. Bounded degree and disjointness of the
center stars exclude only a fixed number of choices. For a tour we
are left with at most \(c_0\) paths. Split them into \(q\) paths
by cutting edges at fresh root centers, for a sufficiently large
fixed \(q>c_0\). Choose the split edges so that all their projected
endpoints are distinct and avoid the base points of the original
root ends. This is possible with a fixed number of spare centers
since each base point has \(l\) copies and the stars are disjoint.

Orient the \(q\) paths arbitrarily. Join two paths in an auxiliary
undirected graph if both possible end-to-start links avoid loops,
\(B\) and the current projected edges, and neither link joins two
of the original root ends. For a given end the number of excluded
starts is bounded independently of \(q\), by the same degree bounds
and the bound \(c_0\). The reverse condition has the same bound.
Thus the minimum degree is at least \(q/2\) for \(q\) large.
Dirac's theorem gives a cycle, whose orientation specifies the
links. Every link uses at least one newly split end whose base
point occurs just once among all the ends. This precludes any
repeated projected edge. The choices of \(c_0,q,C_1,D\) in this
order require only fixed constants.

An end tagged with \(x\) is either in that cell or at distance at
most \(C\rho_0\) from a center in its chosen ancestor, since the
edge cut at a center belongs to \(H_1\). A link made using cells
\(x,y\), equal or face-adjacent, therefore has length at most
\(C\rho_0(2^{j(x)}+2^{j(y)})\). Since
\(v_h^{1/h}\sqrt h\le5\) for large \(h\), its volume to the power
\(\sigma\) is at most
\(e^{C'_\sigma h}(2^{\sigma h j(x)}+2^{\sigma h j(y)})\).
There are \(O(k)\) initial within-cell joins and \(O(h+1)\)
operations per tree vertex. The number of tagged cells
\(s_0\le2k\), so \eqref{eq:gridtree} bounds all contributions with
the scale multipliers replaced by one, including the deletions, by
the first term in \eqref{eq:gridbound} after normalization and
enlargement of \(C_\sigma\).

For the extra terms we may take
\[
 Z_{N,h}=\frac{e^{C_\sigma h}}{N}\sum_x
       \ind_{\{j(x)>0\}}2^{\sigma h j(x)}
\]
over all base cells. For \(j\ge1\) the event \(j(x)\ge j\) requires
the ancestor at level \(j-1\) up from the cell to fail the count
test. Its count has binomial mean at least \(4^h2^{(j-1)h}\), so
the probability is at most \(\exp(-c4^h2^{(j-1)h})\).
Minkowski's inequality and \(m^h\le N\) give
\[
 \|Z_{N,h}\|_{L^p}\le e^{C_\sigma h}\sum_{j\ge1}
    2^{\sigma hj}\exp(-c4^h2^{(j-1)h}/p)=o(1).
\]
This argument is simultaneous in the locations of the residual ends.
\end{proof}

\begin{proposition}\label{prop:uniformgeo}
For every fixed \(\sigma\ge1\) there is a nonnegative variable
\(R_{N,h}\) tending to zero in each finite \(L^p\) such that,
simultaneously for all partial solutions \(H\) and forbidden graphs
\(B\) as in Lemma~\ref{lem:grid}, the total number of deletions plus
the sum of \(U_e^\sigma\) over all additions, divided by \(N\), can
be bounded by
\begin{equation}\label{eq:uniformgeo}
 C(k/N)^{1/2}+R_{N,h}.
\end{equation}
\end{proposition}
\begin{proof}
Choose \(M>2\sigma+2C_\sigma+4\), using the grid constant, and use
Lemma~\ref{lem:geomove} at successive dyadic scales from the smallest
one at least \(T\) through the largest at most \(e^h\). We may skip
a scale if the deficit is already at most \(C Nt^{-M}\), with
the constant in that lemma. In this way the deficits never increase.
Writing \(u=k/N\), the total normalized bound before the grid step is
at most
\[
 C u+C\sum_{t\ {\rm dyadic},\,t\ge T}
          \min\{u,t^{-M}\}t^\sigma\le C' u^{1/2}.
\]
For \(0<u<1\) split the sum at \(u^{-1/M}\).
All projected edges still have \(U_e\le e^h\). The remaining
deficit is \(O(Ne^{-Mh})\), so Lemma~\ref{lem:grid} adds at most
\(O(e^{-h})+Z_{N,h}\) for large \(h\). On the exceptional event
of Lemma~\ref{lem:pack} use the grid directly. We may thus add
to \(R_{N,h}\) a term \(C e^{C_\sigma h}\) times the indicator of
this event, tending to zero in each finite \(L^p\) by
\eqref{eq:size} and the probability bound in that lemma.
\end{proof}

\section{Transfer to geometric hard quotas}\label{sec:geotransfer}

We finish the proof of Theorem~\ref{thm:geo}. The change in density
of short edges has already been absorbed into the volume variable
\(U\). We first make precise the convergence of its local statistics
in the joint regime \eqref{eq:size}.

\subsection{Convergence of the labeled neighborhoods}

For fixed \(L>0\) and a fixed graph radius, the rooted neighborhoods
in \(\{e:U_e\le L\}\) converge to the tree with volume intensity
\(\dd u\), restricted to \((0,L]\). Their empirical laws converge
in probability. We include a proof following
\cite[Lemma~2.2]{High}, with the dependence on \(N,h\) displayed.

Put \(R=(L/(Nv_h))^{1/h}\). All queries needed lie in a Euclidean
ball of radius \(QR\) for a fixed integer \(Q\) larger than the graph
radius plus two. In the torus these balls lift isometrically for large
\(h\), since \(R=o(1)\). In the cube the probability that the root
is within \(QR\) of the boundary is at most \(2hQR=o(1)\).
The ball has volume \(LQ^h/N\). Its binomial point count can be coupled
to a Poisson count of mean \(LQ^h\) with error
\(O((LQ^h)^2/N+LQ^h/N)=o(1)\), by the Bernoulli--Poisson coupling
for each point and adjustment of the mean for the root. In either
model the conditional positions are uniform in the ball. For two
uniform roots the larger balls are disjoint except at probability
\(O(N^{-1}+L(2Q)^h/N)=o(1)\). Apply the same coupling to their union
and split the Poisson points to obtain independent root samples,
each consisting of the root and a fresh Poisson process of intensity
\(N\). The size hypotheses imply \(A^h/N\to0\) for every fixed
\(A>0\), so the preceding errors vanish even for large fixed radii.

We compare this latter exploration to an ideal one on the tree.
At each newly queried vertex propose a full ball of radius \(R\)
of fresh Poisson points, retaining those outside already queried
balls and keeping the old points in the intersection. This samples
the correct conditional Poisson law by independent increments.
Before any rejection or extra adjacency, the fresh lists are exactly
the offspring lists of the ideal tree, with independent uniform
directions on the sphere. Known tree neighbors, including the
parent of each queried vertex, are retained without resampling.
The ideal exploration to the fixed depth has tight size, since its
offspring law is Poisson of fixed mean \(L\). With probability tending
to one every increment has length at least \(0.95R\), by first
bounding the list size and then using the volume ratio \(0.95^h\).

Condition on the ideal shape and radial lengths. For nonadjacent
vertices the displacement is a sum of at least two independent
uniformly directed increments, with signs fixed by the path.
With probability \(1-O(e^{-ch})\) the first two have sum of length
at least \(1.2R\), by the spherical cap bound at cosine \(-0.1\).
Conditional on its length \(s\), the direction of this sum is uniform
and independent of the remaining vector. To lie within \(R\) of the
negative of that vector for \(s\ge1.2R\) requires a cosine at least
\(\sqrt{1-R^2/s^2}\) along a fixed direction, by minimizing over
the length of the remaining vector. This again costs \(O(e^{-ch})\),
using the spherical density proportional to
\((1-z^2)^{(h-3)/2}\). A union bound for bounded exploration sizes
and then removal of the bound exclude all unintended adjacencies.
A rejected new point would be adjacent to an earlier center other
than its parent, so the same estimate excludes rejections. This
proves local convergence and its two-root version, giving empirical
convergence in probability by the second moment.

The following estimates control the two tails. Conditional on a
vertex location \(x_i\) we have \(\Prob(U_{ij}\le t\mid x_i)\le t/N\)
by ball volume in either domain. For
\(W_i=\sum_{j\ne i}(-\log U_{ij})_+\) this gives
\begin{equation}\label{eq:geoneg}
 \E e^{\gamma W_i}\le \exp\{\gamma/(1-\gamma)\},\qquad 0<\gamma<1 ,
\end{equation}
by conditional independence and integration of the exponential tail
of each positive summand. The cutoff degrees also have bounded moments
of every fixed order by binomial domination. Thus the empirical mean
of the incident negative log costs restricted to \(U<e^{-A}\)
converges in probability to \((1+A)e^{-A}\) for each fixed \(A>0\),
by truncating first and using \eqref{eq:geoneg}. These estimates
also give convergence of the empirical mean cutoff degrees.

\subsection{The limiting optimization problem}

For positive \(r\), the volume tree with costs \(u^r\) is exactly
the tree of Section~\ref{sec:tree} at \(d=1/r\). The transformation
to \(F_r\) subtracts the same constant per edge and divides by \(r\).
Hence the invariant constrained excess for \(F_r\) is
\(\excess_{b,1/r}/r\). For \(r=0\) the invariant problem is the
logarithmic one just solved. In both cases write \(a_r\) for the
unconstrained factor and \(C_r\) for half the mean incident cost
with \(F_r\). At each quota the optimum is a binary function of
the volume tree by Section~\ref{sec:prices} and its logarithmic
extension. The reference factor uniquely minimizes the invariant
fractional problem.

Take any sequence satisfying \eqref{eq:size}. By passing to a
subsequence we may assume almost sure convergence of all the preceding
empirical estimates on a countable determining family of neighborhoods,
including the negative tails for integer \(A\), and almost sure
vanishing of \(R_{N,h}\) in Proposition~\ref{prop:uniformgeo}
for a fixed \(\sigma>\max(1,r)\). This is possible from every
subsequence.
We now work deterministically on this event.

For all \(u>0\) and all sufficiently large \(h\),
\[
 \log u\le F_{r_h}(u),\qquad
 F_{r_h}(u)_+\le u^\sigma/\sigma .
\]
The first inequality follows from the tangent line to the exponential.
For the second use \(r_h\le\sigma\) and monotonicity of the secant
slope \((u^t-1)/t\) in \(t>0\). The normalized positive cost of a
completion of deficit \(o(N)\) is \(o(1)\) by
Proposition~\ref{prop:uniformgeo}. Deletion of any \(o(N)\) edges
can raise the normalized cost by at most \(o(1)\). Indeed the part
with \(U\ge e^{-A}\) costs at most \(A\) per deletion, and the
remaining negative mass is negligible as \(A\to\infty\) by the
empirical estimate following \eqref{eq:geoneg}.

For bounded normalized costs the positive costs per vertex are
bounded as well, by the bound on the negative parts. Hence selected
edges with \(U>e^A\) have normalized count \(O(1/A)\).
The marked compactness argument of Section~\ref{sec:finite} applies
to the volume neighborhoods. In particular degrees and joint
disagreement fractions pass to invariant subsequential limits.
On \([e^{-A},e^A]\), \(F_{r_h}\to F_r\) uniformly. Truncating on
these intervals, retaining the lower bound on the omitted positive
cost and then removing the negative tail, shows that the limiting
cost is at most the lower limit of the finite costs.

For the upper bound, approximate any of the binary tree optimizers
by symmetric binary local edge rules with increasing finite volume
cutoffs and radii, in expected incident error weighted by
\(1+|F_r(U)|\). This follows from the partition construction of
\eqref{eq:approx}, also truncating near volume zero and rounding
conditional probabilities at \(1/2\), which increases the pointwise
absolute error against a binary value by at most a factor of two.
Apply each fixed rule on the sample. The initial edge count and
cost per vertex converge to the corresponding tree statistics.
Delete all edges incident to vertices of degree larger than \(b\).
If \(s_i\) is the degree there, the deletion count is at most
\((b+1)\sum_i(s_i-b)_+\), by \(s_i\le(b+1)(s_i-b)\) when \(s_i>b\).
This is \(o(N)\) in the iterated approximation, taking the sequence
limit first and then improving the rule. For fixed rule cutoff all short-cycle counts are negligible
by local convergence. Use Lemma~\ref{lem:copies}, whose deletions
are negligible in the same iterated sense as in
Proposition~\ref{prop:transfer}. The matching and forest so obtained
use only labels in the fixed cutoff and hence at most \(e^h\)
eventually. Apply Proposition~\ref{prop:uniformgeo} first to the
tour on copies when present, then to the matching when present,
with the forbidden sets specified after Lemma~\ref{lem:copies}.
Both deficits as fractions of \(N\) vanish in the iterated limit.
For each part the positive cost of additions and the number of
deletions are \(o(N)\) in that limit. For the cost of deletions,
it suffices to count deleted initial edges since positive additions
are charged in full and newly added negative edges can be omitted
from an upper bound. The negative-tail estimate above applies.
The result is a feasible solution with normalized cost at most the
tree value up to a vanishing error.

Using the construction first with \(a_r\) and no forbidden edges
proves convergence of the optimum cost to \(C_r(a_r)\) by the
matching lower bound. Every subsequential marked limit of \(O\)
is \(a_r\) by uniqueness. Consequently the normalized overlap
of any fixed approximating rule with \(O\) converges to its
corresponding tree overlap, using uniform integrability of cutoff
degrees. Now approximate the binary optimizer at quota \(\delta\).
Before splitting into parts delete any excess old edges beyond
\(bN/2-\lceil\delta N\rceil\), again \(o(N)\) in the iterated
approximation. Include \(B=O\) in the forbidden graph for both
completion steps. No new old edge is added, so this works at \(\delta=D\)
as well. For the lower bound take a joint empirical limit of the old
and constrained optima and project the latter onto the volume tree as
in Section~\ref{sec:finite}. The resulting fractional rule meets the
quota and gives the claimed bound.

The subsequence argument permits arbitrary choices of \(O\). As
before, convergence at a countable dense set and the endpoints,
monotonicity and continuity give uniform convergence, hence convergence
in probability along the initial sequence. The same argument for two near minimizers as in
Section~\ref{sec:prices} gives the stability statement along the
chosen subsequence and consequently in probability. The proof of
Theorem~\ref{thm:inverse} now gives the price assertions, using
\eqref{eq:farlog} and its derivative calculation in the logarithmic
case. For the joint assertions, apply the same compactness argument
to the tuple of near minimizers, giving \eqref{eq:patterns} with
volume labels. For \(r>0\) positivity follows by the increasing
change of lengths \(u\mapsto u^r\) before the affine normalization.
For \(r=0\) the proof of Proposition~\ref{prop:support} applies
with log costs. All specified cost intervals have positive intensity,
the forbidden low-score sets have finite intensity by the exponential
moment estimates, and the constraint \(x+X_i+z>0\) on the joining
cost is dropped. The edge tests in the proof of
Theorem~\ref{thm:patterns} then allow any real joining cost, in
particular the logarithm of any positive volume. This proves the
positivity and metric statements as well.

Finally start from the empty configuration and apply
Proposition~\ref{prop:uniformgeo} to a tour on copies and a
matching as appropriate, avoiding \(O\) throughout. With the sum
of their error bounds denoted by \(R'_{N,h}\), the normalized
absolute optimal cost and all constrained excesses are bounded by
\[
 C(1+R'_{N,h})+N^{-1}\sum_i W_i .
\]
Indeed the positive cost of all additions is bounded as above, and
the negative part of any solution is bounded by the sum of the
incident negative log costs. By \eqref{eq:geoneg}, Jensen's
inequality and Proposition~\ref{prop:uniformgeo}, the displayed
bound has uniformly bounded moments of every fixed order along
the sequence. This proves the asserted \(L^s\) convergence.

\section{Belief propagation for the reference solution}\label{sec:bp}

There is a direct iterative way to identify the edges relative to
which the quotas are measured. Salez and Shah \cite{SS} proved
asymptotic correctness of belief propagation for random assignment.
Khandwawala \cite{Khan} proved convergence of the degree recursion
modulo shifts in pseudo-dimension one. Kleptsyn and Triestino
\cite[Theorems~3 and~5]{KT} state endogeny for \(d>1\) and
attraction up to alternating shifts for \(d\ge1\) in their class
of input laws. We give the quantile argument below independently,
including \(0<d<1\). Murthy's project description
\cite{Mur} reports endogeny for the \(k\)-min recursion and identifies
transfer to finite factors as a remaining step. We prove the
following version for all positive pseudo-dimensions. The
connectivity requirement is allowed even though no connectivity
information is sent in an update.

Start with messages \(m^{(0)}_{u\to v}=0\) on all oriented edges in
either independent model of Section~1. Iterate
\[
 m^{(j+1)}_{u\to v}=\ord_b
    \{w_{uz}-m^{(j)}_{z\to u}: z\sim u,\ z\ne v\}.
\]
Let \(B_j(u)\) be the \(b\) neighbors of smallest score
\(w_{uz}-m^{(j)}_{z\to u}\) at \(u\), using any fixed tie order.
Write \(O(u)\) for the neighbors of \(u\) in \(O\).

\begin{theorem}\label{thm:bp}
Under \eqref{eq:law}, almost surely, simultaneously for all
choices of the optimum,
\begin{equation}\label{eq:bp}
 \lim_{j\to\infty}\limsup_{n\to\infty}
 \frac1N\sum_u\sum_{v\in B_j(u)\triangle O(u)}(1+w_{uv})=0 .
\end{equation}
\end{theorem}

The proposals are directed and can disagree across an edge.
Keeping mutual proposals gives a partial factor with vanishing
relative deficit in these limits. The theorem concerns the
proposals before any repair. Its order of limits allows each
iteration count to be fixed during passage to the tree.

\subsection{Convergence of the distributional iteration}

Let \(\nu\) be the gamma law of shape \(b\) used in
Section~\ref{sec:high}. For any input law of all finite absolute
moments, write \(y(u)\), \(u>0\), for its increasing quantile
using \(u\sim\nu\). Thus \(y(u)\) has the input law when \(u\)
has law \(\nu\). The output of one tree update has quantile
\[
 Ty(u)=G_y^{-1}(u),\qquad
 G_y(s)=\int (s+y(v))_+^d\,\nu(\dd v).
\]
The inverse is unique at positive arguments, by strict increase
where \(G_y>0\). Indeed the output survival function is
\(p_b(G_y(s))\). The output again has all finite moments.
At the positive end use any bounded interval of positive input
mass, giving \(G_y(s)\ge c s^d\) for large \(s\). At the negative
end use \(1-p_b(G_y(-s))\le G_y(-s)\) and the input moments.
The fixed quantile is \(x(u)=G^{-1}(u)\) from
Lemma~\ref{lem:base}.

\begin{lemma}\label{lem:bp-iterate}
For an initial \(y_0\) as above, let \(y_{j+1}=Ty_j\).
There is a real constant \(c\) such that
\[
 \sup_{u>0}|y_j(u)-x(u)-(-1)^j c|\ \longrightarrow\ 0.
\]
\end{lemma}
\begin{proof}
First, for a family with uniformly bounded absolute moments of every
order, as \(u\to\infty\),
\begin{equation}\label{eq:quantile-tail}
 Ty(u)=u^{1/d}-\int y\,\mathrm d\nu+o(1)
\end{equation}
uniformly. For \(s\to\infty\), Taylor expansion on \(|y|\le s/2\)
and the moment bounds outside give
\(G_y(s)=s^d+d s^{d-1}\int y\dd\nu+O(s^{d-2})\), also when
\(0<d<1\). Evaluate at \(s=u^{1/d}-\int y\dd\nu\pm\epsilon\)
to obtain \eqref{eq:quantile-tail}.

Put \(h_j=y_j-x\). If \(h=y-x\) tends to \(L\) at \(+\infty\)
in the \(u\) variable, then \(Ty-x\) tends to \(-L\) at zero.
Indeed in the test at \(s=x(u)-L\pm\epsilon\) as \(u\downarrow0\),
only arbitrarily large \(v\) can give a positive integrand.
On that tail compare \(y(v)\) with \(x(v)+L\pm\epsilon/2\).
The comparison is uniform for any family with uniform convergence
to bounded tail constants and a uniform upper bound on \(y(v)\)
for \(v\) bounded above. By \eqref{eq:quantile-tail}, \(h_1\)
has a finite right limit. Thus \(h_2\) extends continuously to
both endpoints of the compactified interval \([0,\infty]\).

The transform is order reversing and \(T(y+c)=Ty-c\).
Hence \(\inf h_{j+1}\ge-\sup h_j\) and
\(\sup h_{j+1}\le-\inf h_j\), so \(h_j\), \(j\ge2\), are uniformly
bounded. The family from \(j=4\) on is precompact in the uniform
norm. At the right endpoint this follows from
\eqref{eq:quantile-tail} with a uniform error, and at the left
from its reflected comparison just proved. On a compact interior
interval the inverse functions are uniformly equicontinuous.
Indeed their values lie in a fixed compact interval, and on this
interval the difference quotients of \(G_{y_j}\) are bounded
below by a positive constant. To see this, restrict \(v\) to an
interval where \(x(v)\) is so large that every \(s+y_j(v)\) in
question lies in a fixed compact subinterval of \((0,\infty)\).
The mean value theorem there suffices.

For any continuous bounded shift \(h\) with nonzero oscillation and
\(y=x+h\) increasing, set \(m=\inf h,\ M=\sup h\). The shift of
\(Ty\) takes values in \([-M,-m]\) and tends at its right endpoint
to \(-\int h\dd\nu\), strictly inside this interval.
At every \(0<u<\infty\), it follows that
\[
                 m<T^2y(u)-x(u)<M .
\]
In fact the comparison of the two integrals at \(x(u)+m\) and
\(x(u)+M\) is strict on a positive-measure tail of \(v\), where
the arguments of the powers are positive and the first updated
shift is interior. The inequalities are also strict at \(u=0\)
by reflection, and at \(+\infty\) by averaging the first updated
shift. Compactness now gives a strict decrease of oscillation
after two steps.

The oscillations of \(h_j\) decrease to a limit. A positive limit
would yield a uniformly convergent subsequence with a nonconstant
limit shift, contradicting this strict decrease since \(T\) is
nonexpansive in uniform distance by the same order and translation
properties. Thus the oscillations vanish. The intervals
\([\inf h_{2j},\sup h_{2j}]\) are nested, so they shrink to a single
\(c\), and the odd shifts converge uniformly to \(-c\).
\end{proof}

\subsection{Recovery on the tree}

Take \(y_0=0\). Let \(X_j\) be the inward tree message after \(j\)
steps and \(X\) the endogenous message on that tree. We claim
\begin{equation}\label{eq:bp-coupling}
 X_j-(-1)^j c\ \longrightarrow\ X
              \quad\text{in }L^2 .
\end{equation}
Fix \(k<j-1\). At depth \(k\) the inward messages have law
\(y_{j-k}(\nu)\), meaning the image of \(\nu\) by this quantile.
They are independent across the subtrees and independent of the
first \(k\) levels of edge lengths. Couple each with its fixed
quantile using a common gamma variable on that branch. This can
be done on the same tree by applying \(G_{y_{j-k-1}}\) to the
message there. The boundary errors after subtracting
\((-1)^{j-k}c\) are at most the uniform error of
Lemma~\ref{lem:bp-iterate}. The update reverses a common shift
and is 1-Lipschitz in the supremum norm. At the root the same
error therefore bounds the difference between \(X_j-(-1)^jc\)
and the message with the coupled fixed boundary. Conditional on
the first \(k\) levels \(\mathcal H_k\), the latter message and
\(X\) have the same marginal law, by the recursive construction.
Their \(L^2\) distance is at most
\(2\|X-\E(X\mid\mathcal H_k)\|_2\) by the triangle inequality.
First let \(j\to\infty\), then \(k\to\infty\). Endogeny and
martingale convergence prove \eqref{eq:bp-coupling}.

The common shift at the children does not change their rankings.
The tree proposals thus converge to the reference neighbors in
probability on bounded length ranges, using absence of ties.
They also converge in expected incident error weighted by
\(1+\xi\). Indeed the laws of \(X_j\) have uniformly bounded
moments of all orders by Lemma~\ref{lem:bp-iterate}. For a point
of length \(t\) to be chosen, either its incoming message is above
\(t/2\) or at most \(b-1\) other scores are at most \(t/2\).
The latter probability is at most \(C e^{-c_0t^d}\) for large \(t\)
by Poisson counting, uniformly in \(j\). Integrating these bounds
against \((1+t)g(t)\dd t\) controls the tail uniformly. This also
applies to the fixed law.

\subsection{Truncation of the finite iterations}

We finish the proof of Theorem~\ref{thm:bp}. It is important to
exclude messages arriving along very long edges before applying
local convergence. We give empirical bounds which allow arbitrary
dependence between a large incoming message and the edge along which
it is used.

Let \(\langle f\rangle_n=N^{-1}\sum_u f(u)\),
\(D_u(t)=\#\{v:w_{uv}\le t\}\) and
\(J_u^j=\max_{v\sim u}|m^{(j)}_{u\to v}|\).
For any fixed \(A>0\), almost surely for all sufficiently large
\(n\) and \(1\le t\le A(\log n)^{1/d}\),
\begin{equation}\label{eq:bpdeg}
 \langle D(t)^2\rangle_n\le C_A t^{2d},
 \qquad \langle\ind_{\{D(t)\le b\}}\rangle_n
                    \le C_A e^{-c_A t^d}.
\end{equation}
To verify this, take integer thresholds through
\(1+A(\log n)^{1/d}\). Their degrees are binomial with means
comparable to \(t^d\) by \eqref{eq:law}. The expectation bounds
follow. Cap the degrees at \(\lceil\log^2 n\rceil\), a change
with summable probability even over all vertices and thresholds.
In the edge exposure martingale the increment for either capped
average is bounded by \(C\log^2 n/n\), and the conditional
variance by its square times \(C_A\log n/n\) since only a present
edge changes the value. Martingale Bernstein gives a summable
bound for deviations greater than \(n^{-1/4}\), including the
union over thresholds. This error is absorbed by decreasing \(c_A\).
Floor and ceiling comparisons give \eqref{eq:bpdeg}.

For a large fixed \(C_0\), every vertex has \(b+1\) incident lengths
below \(L_n=C_0(\log n)^{1/d}\) eventually almost surely, by the
binomial tail and a union bound. Hence
\(\max_u J_u^j\le j L_n\) and all edges proposed at time \(j\)
have length at most \((2j+1)L_n\), by induction using the \(b+1\)
short options and nonnegativity.

For each fixed \(j\) we claim
\begin{equation}\label{eq:bptail}
 \left\langle\ind_{\{J^j>t\}}\right\rangle_n
       \le C_j e^{-c_j t^d}\qquad(t\ge1)
\end{equation}
eventually almost surely. It holds at zero iterations.
At the next update a value above \(t\) requires either
\(D_u(t/2)\le b\) or a neighbor within \(t/2\) with \(J_v^j>t/2\).
A value below \(-t\) requires \(J_v^j>t+w_{uv}\) at some neighbor.
For any set \(S\) of vertices the fraction with a neighbor in \(S\)
within \(z\) is at most
\[
 \langle D(z)\ind_S\rangle_n\le
         \langle D(z)^2\rangle_n^{1/2}(|S|/N)^{1/2}.
\]
Apply this inequality to the first neighbor event, and for the
second put \(2^i t<J_v^j\le 2^{i+1}t\) for \(i\ge0\), using
\(z=2^{i+1}t\). All nonempty ranges lie within the bounds of
\eqref{eq:bpdeg} with \(A\) depending on \(j\). The resulting
sum of terms bounded by
\(C_j(2^i t)^d\exp(-c_j(2^i t)^d/2)\) has a stretched exponential
bound in \(t\). The range \(1\le t\le2\) is covered by increasing
constants. This proves \eqref{eq:bptail}.

At any fixed step, including an omitted-neighbor update, the fraction
of vertices where an edge longer than \(R\) can enter the first
\(b\) scores is at most \(C_j e^{-c_jR^d}\), with adjusted constants.
Indeed require \(b+1\) options within \(R/4\) and incoming absolute
messages on these options at most \(R/4\). Their failure has the
indicated bound by \eqref{eq:bpdeg}--\eqref{eq:bptail} for
\(R\le(2j+3)L_n\), and larger \(R\) need no test. A competitive
long edge must then have \(J_v^j\ge w_{uv}/2>R/2\).
The same dyadic sum applies with twice the neighbor radius.
These estimates give uniform integrability of the incident proposal
cost for fixed \(j\), by integration in \(R\).

Run the finite recursion using only edges of length at most \(R\),
with a default message of zero for a short list and all available
neighbors proposed if fewer than \(b\) are present. Differences
from the full proposals can only propagate from a vertex failing
the preceding short-option or long-edge tests at one of the
steps through distance at most \(j+1\) in the cutoff graph. The
neighborhood bound above, iterated at most \(j+1\) times, gives
a fraction at most \(C_j e^{-c_j'R^d}\) for fixed \(R\ge4\)
and all sufficiently large \(n\). Thus the weighted proposal
error of truncation vanishes as \(R\to\infty\) after the size limit,
using the length bound \(R\) on the truncated list and the full-list
tail bound just proved.

For fixed integer \(R,j\) the truncated decisions are local, with
null discontinuity sets on the tree. At a vertex, conditional on
the numbers of children and the descendant data, the child lengths
have a joint density and the inward messages omit those very
lengths. This precludes score ties. The use of scaled rather than
latent cutoffs is justified by \(w_n(t)\to t\) uniformly on
bounded ranges and monotonicity. Proposition~\ref{prop:transfer}
identifies the joint limit with the optimum. Its incident cost
is uniformly integrable under the empirical laws since the total
normalized cost converges to the corresponding tree cost and each
bounded length truncation converges. Thus the empirical weighted
disagreement of the truncated decisions with the optimum converges
to its tree expectation, simultaneously in the optimum.

On the tree at fixed \(j\) the same truncation tends to the full
iteration. At any queried vertex a list is too short with probability
at most \(p_{b+1}(R^d)\). The chance that an omitted point can be
among the best \(b\) decays faster than every inverse power of \(R\)
by the preceding tree tail bound. The expected number of vertices
at depth \(i\le j+1\) using lengths at most \(R\) along the ancestral
line is \(R^{di}\), and the inward tests at such a vertex depend
only on its descendants. A union bound and the incident cost tail
bound therefore suffice, even with the weight \(1+R\) on the
truncated list. Let \(R\to\infty\) and then \(j\to\infty\) using
the tree recovery to obtain \eqref{eq:bp}.

\section*{Acknowledgment}
I asked for an investigation of open problems with a documented
history and for a comparison with the strongest results on the
same questions. For this paper I requested a separate review of
the recursive equations, the passage between finite quotas and
limiting prices, stability, and the scope of the matching and tour
results. After the comparison with earlier results I asked that
the paper focus on positive quotas, precise second terms and
the dependence on both degree and pseudo-dimension.
Astra, an AI assistant from OpenAI, selected the
Aldous--Percus problem, developed the arguments, reviewed the
literature and prepared the manuscript and verification programs.
Separate passes with Astra supplied the regular integral and
coefficient expansion, examined the zero-price fixed laws, and
developed the completion arguments for general degrees and all
finite limiting power ratios.


\begin{thebibliography}{99}

\bibitem{Aldous}
D. J. Aldous, The \(\zeta(2)\) limit in the random assignment problem,
\emph{Random Structures Algorithms} \textbf{18} (2001), 381--418.

\bibitem{AB}
D. J. Aldous and A. Bandyopadhyay,
\href{https://doi.org/10.1214/105051605000000142}{A survey of max-type recursive distributional equations},
\emph{Ann. Appl. Probab.} \textbf{15} (2005), 1047--1110.

\bibitem{ABL}
D. J. Aldous, C. Bordenave and M. Lelarge,
\href{https://doi.org/10.1137/070709037}{Dynamic programming optimization over random data: the scaling
exponent for near-optimal solutions},
\emph{SIAM J. Comput.} \textbf{38} (2009), 2382--2410.

\bibitem{AP}
D. Aldous and A. G. Percus,
\href{https://doi.org/10.1073/pnas.1635191100}{Scaling and universality
in continuous length combinatorial optimization},
\emph{Proc. Natl. Acad. Sci. USA} \textbf{100} (2003), 11211--11215.

\bibitem{High}
M. D'Achille, M. Goldman, F. Grotto, F. Mattesini and D. Trevisan,
The mean-field limit of high-dimensional random Euclidean combinatorial
optimization, \hex{2612.01782v1} (2026).

\bibitem{Two}
M. D'Achille, M. Goldman, F. Grotto, F. Mattesini and D. Trevisan,
The mean-field limit of high-dimensional Euclidean matching,
\hex{2611.00982v2} (2026).

\bibitem{DA}
I. D'Ambrosio, Cubic scaling and the exact leading coefficient
for near-optimal random matchings,
\href{https://doi.org/10.5281/zenodo.25431799}{Zenodo 25431799},
\hex{2612.04577v1} (2026).

\bibitem{KenA}
J. Kenter, Cubic scaling and the square-root transition in random
assignment, \hex{2612.05077v1} (2026).

\bibitem{KenE}
J. Kenter, Cubic scaling and the square-root transition in random
assignment, extended edition (2026),
\href{https://doi.org/10.5281/zenodo.25464436}{doi:10.5281/zenodo.25464436}.

\bibitem{Ken}
J. Kenter, Cubic scaling and the logarithmic transition in the random
asymmetric traveling salesman problem, \hex{2612.06148v1} (2026).

\bibitem{Khan}
M. Khandwawala, Solutions to recursive distributional equations
for the mean-field TSP and related problems, \arxiv{1405.1316} (2014).

\bibitem{KT}
V. Kleptsyn and M. Triestino,
Cut-off method for endogeny of recursive tree processes,
\arxiv{1610.06946} (2016).

\bibitem{Lar}
J. Larsson, The minimum perfect matching in pseudo-dimension \(0<q<1\),
\emph{Combin. Probab. Comput.} \textbf{30} (2021), 374--397.

\bibitem{Light}
T. Light, Gaussian fluctuations of the mean-field traveling salesman
and minimum matching costs, \hex{2612.10128v1} (2026).

\bibitem{Mur}
J. Murthy, \href{https://cni.iisc.ac.in/highlights/janakymurthy2025/}{Endogeny for the \(k\)-min recursive distributional equation},
project description, Centre for Networked Intelligence, Indian
Institute of Science.

\bibitem{PPR}
A. Pagnani, G. Parisi and M. Ratiéville,
\href{https://doi.org/10.1103/PhysRevE.68.046706}{Near-optimal configurations in mean-field disordered systems},
\emph{Phys. Rev. E} \textbf{68} (2003), 046706.

\bibitem{PW}
G. Parisi and J. Wästlund, Mean field matching and TSP in
pseudo-dimension 1, \arxiv{1801.00034} (2018).

\bibitem{Salez}
J. Salez, The Mézard--Parisi equation for matchings in
pseudo-dimension \(d>1\), \emph{Electron. Commun. Probab.}
\textbf{20} (2015), 1--7.

\bibitem{SS}
J. Salez and D. Shah,
\href{https://arxiv.org/abs/0902.0585}{Belief propagation: an asymptotically optimal algorithm for the
random assignment problem},
\emph{Math. Oper. Res.} \textbf{34} (2009), 468--480.

\bibitem{Sam}
W. Samotij, Counting independent sets in graphs, \arxiv{1412.0940}
(2014).

\bibitem{Vine}
E. Vine, Random tours in every positive pseudo-dimension,
\href{https://doi.org/10.5281/zenodo.25580049}{Zenodo 25580049}
(2026).

\bibitem{W10}
J. Wästlund, The mean field traveling salesman and related problems,
\emph{Acta Math.} \textbf{204} (2010), 91--150.

\bibitem{W12}
J. Wästlund, Replica symmetry of the minimum matching,
\emph{Ann. of Math.} (2) \textbf{175} (2012), 1061--1091.

\end{thebibliography}
\end{document}